\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage[left=26mm,right=26mm,top=25mm,bottom=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array,calc}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu and Chuyu Liu},pdfsubject={CC BY 4.0}}
\hypersetup{pdftitle={Geometric Readout of Marked Integral Quotients on Mixed-Characteristic Curves: Exact Three-Layer Classification and All-Height Capacity},pdfkeywords={Common realization, mixed characteristic, bounded poles, marked integral quotients, geometric readout, torsion filtration}}
\newtheorem{theorem}{Theorem}[section]\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\makeatletter
\def\ps@licensed{\let\@oddhead\@empty\let\@evenhead\@empty
\def\@oddfoot{\normalfont\rlap{\footnotesize\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother

\providecommand{\mathscr}[1]{\mathsf{#1}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks[2]
\title{Geometric Readout of Marked Integral Quotients on\ Mixed-Characteristic Curves:\ Exact Three-Layer Classification and All-Height Capacity}
\author{Chunqing Liu \and Chuyu Liu}
\date{}
\begin{document}
\maketitle\thispagestyle{licensed}
\begin{abstract}
We determine the full geometrically readable elementary module on a specified three-layer moving-root source over $\mathbf Z_2$. For $n$ independent labels, its dimension is $2^{6n}-5^n+2^{2n}-1$ and its codimension in all even two-torsion is $5^n-4^n$; its width nevertheless equals the full algebraic width. We classify its marked quotients and finite diagrams, with sharp raw-arm counts. For the same family at arbitrary height $r$, with $q=2^{r-1}$, a product obstruction and a simultaneous protected-curve construction give $\Theta(nq)$ readable divided cotangent directions, out of $n(3q^2/16+q/4)$ algebraic directions. We determine the exact capacities of a specified high-row and scalar pole-displacement operation at every layer. A concrete readable submodule then has asymptotically full dimension and width despite a vanishing proportion of readable primitive directions. Separately, we prove a differential freeness criterion through the first affected layer of a nonspecial moving divisor, actual nonlinear product loss delayed to any prescribed height, and a sharp cotangent obstruction when the special presentation is fixed. The full higher-height readable module and its complete marked category are not determined.
\end{abstract}
\clearpage\tableofcontents\clearpage
\section{Introduction and the common marked source}
We ask which integral coefficients can be recovered by equations of bounded-pole roots of unity on a single curve. The question is not whether a chosen coefficient defines a function. It is whether the same finite system of permitted root equations, with its actual relative pole divisors, uniquely forces that function over every coefficient ring. A positive answer permits the coefficient to be used in a joint marked quotient. A negative answer may persist even when all tangent tests at one torsion layer are compatible.

For the individual root model we use the integral and moving-divisor theorems of Liu--Liu \cite{LLRoots}. The fixed-height realization theorem \cite{LLMarked} concerns kernels in one top slice. The multilayer theorem \cite{LLMulti} realizes a specified readable module, identifies all lifts in the two-layer main source, and supplies integral joining and geometric arithmetic operations. In particular, the two-layer counterexamples of that paper do not arise here as new examples. The question left open by its higher-height construction is how large the class of genuinely readable coefficients can be, when private bounded roots and their word equations may vary but the marked basic functor is held fixed.

We answer this question exactly at height three, including its nonlinear and mixed-label parts. At arbitrary height we prove a product obstruction, matching orders of growth for primitive readings, and a complete theorem for the high-row operation in every layer. The nearly full module dimension and width, in contrast with the vanishing proportion of readable cotangent directions, are consequences of those actual constructions. Two additional results address the more general differential test and the restricted case of fixed special divisors; they are logically distinct from the main classification.

The elementary filtration, module generation, and ideal lifting used below belong to classical module theory (compare \cite{StacksExt,Wat,Chains,HWW}). The moment calculations use classical distinct-slot multisymmetric products \cite[Theorem 2.1 and Corollary 2.3]{Vacc} and the power-sum identities familiar from Witt-vector calculus \cite{Witt}. We do not claim a new general theory of those operations. The main issue is to satisfy all actual pole restrictions and word equations, simultaneously, while keeping the common integral source. The proof distinguishes moment functionals on a genuine representing algebra from formal evaluations that need not descend to it.

Put \(R=\mathbf Z_2\), \(k=\mathbf F_2\). A pointed curve is smooth and proper over \(R\), with geometrically integral fibres and a section \(y\). A label of bound \(D\) is a section \(U\) of \(\mathcal O(D)\) satisfying \(U(y)=1\), \(U^2=1\); \(D\) is an effective horizontal relative Cartier divisor away from \(y\). The functor is taken on all commutative \(R\)-algebras. Additional labels and multiplicative word equalities are allowed, and a bound on a word is a bound on a named label for that product. No auxiliary operation is an extra polynomial equation on coefficients. For a finite augmented root algebra \(A=R\oplus N\), write
\[
 S_j=J_j(A)=A/(2A+A[2^j]),\quad D_j=2^jN,\quad
 E_j=D_j\cap A[2],\quad E=E_1 .
\]
Here \(A[2^j]\) is the additive annihilator of \(2^j\); \(S_j\) has its quotient multiplication, not the multiplication inherited from \(2^jA/2^{j+1}A\). Put \(\pi_j:S_j\to S_{j+1}\) and \(\mathfrak m_j=\ker(S_j\to k)\). For \(e=2^jz\in E_j\) let \(\operatorname{in}_j(e)=[z]_j\).
\[
 0\to E_{j+1}\to E_j\xrightarrow{\operatorname{in}_j}\ker\pi_j\to0,\qquad
 E^2=0,\quad A\text{-action on } E_j\text{ factors through }S_j. \tag{1}
\]
Indeed multiplication by \(2^j\) identifies the augmented additive quotient with \(D_j/D_{j+1}\). If the next class of \(z\) vanishes, write \(z=2z'+c\) with \(2^{j+1}c=0\), and then \(2^jc\in E_j\) lifts the first class. Both \(2A\) and \(A[2^j]\) annihilate \(E_j\).

\subsection{The designated moving source}
For an integer \(r\ge2\) set
\[
 q=2^{r-1},\quad L=2q,\quad m=q+1,\quad P=2m+4.
\]
Use the pointed smooth proper completion of
\begin{equation}\label{eq:source}
 w^m=u^P+u^6+u,\quad x=(0,0),\ y=\infty,\quad
 T=u^{-1},\quad \rho=w/u^2 .
\end{equation}
The basic bound is the actual isolated horizontal component
\(\mathcal D=(u^{L}-2w^q)_x+\ell\), with the auxiliary point \(\ell\) prescribed by \cite[Appendix R, (R.14)]{LLMulti}. In a uniformizer at \(x\), \(u=\xi^m\) and \(w=\xi g(\xi^m)\) with \(g(0)=1\). Testing the moving component amounts to multiplication by \(1-2\rho^q\) followed by the ordinary pole bound \(Lm\); the added simple point leaves the special section space unchanged and supplies nonspeciality. All subsequent covers are pointed finite flat pullbacks preserving the basic and designated short output spaces over every test algebra; we call such spaces protected. In particular the actual coefficient algebra is not changed by using a larger genus. Necessity results below allow any such pullback on a pointed smooth proper curve and arbitrary finite private bounds and word lists, provided forgetting all private labels is an isomorphism of functors on every test algebra.

Use \(A_n\) for \(n\ge1\) independent copies of the basic label on the same curve (a tensor product over \(R\)); \(N\) denotes its augmentation ideal. The established moving-source theorem \cite[Appendices C, M, R]{LLMulti} gives \(2^{r+1}N=0\). For one copy set
\[
 B_j=\{w^i/u^l:0\le i<m,\ 1\le l\le2^{r-j},\ Pi<ml\},
 \] \[G_1=B_1,\quad G_j=\{T^a\rho^i\in B_j:a\ge2\ \text{or}\ T^a\rho^i=T\}\quad(j\ge2).
\]
Put \(G_{r+1}=\varnothing\). The algebra \(S_j\) is freely truncated on \(d_j=n|G_j|\) variables \(a_{j,f,i}\), that is, a polynomial algebra in commuting variables whose individual squares are zero. The basic root of copy \(i\) specializes to \(1+\sum_{f\in G_j}a_{j,f,i}f^{2^j}\). The transition carries the coordinate of \(g^2\) to that of \(g\in G_{j+1}\), and the other coordinates to zero. The simple-pole readout construction of that paper provides a fixed short normalized section \(G_{\rm sh}\) with a unit simple principal coefficient, a true reading of \(2X_{1,i}\), and protected transfer, multiplication and addition gates for its \(A_n\)-linear combinations. We will use those proved operations also for any newly constructed elementary signal. The same fixed tower admits arbitrarily many independent copies and outputs of the fixed bound types. Further details on the initial module and on the elementary arithmetic are given in Appendix~\ref{app:elementary} and \cite[Appendices C, R]{LLMulti}.

\begin{definition}
An elementary reading is a genuine output \(1+eG_{\rm sh}\), \(e\in E\), in a uniquely solved private presentation of the fixed basic functor. The raw neutral arms have the same augmented integral algebra \(A_n\) and all reduce to the same public short output \(1\) modulo two. A matching difference is taken on corresponding labels over the identified \(A_n\); it belongs coefficientwise to \(E\) if the two outputs agree modulo two. For a module \(M\le_{S_1}E\), let \(\mu(M)=\dim_k M/\mathfrak m_1M\), and \(\delta(M)=\max_{K\le M}\mu(K)\).
\end{definition}

The matching assertion follows also for arbitrary permitted output bounds by embedding in a common large free pole space with a split jet injection. Choose the half-difference \(b\) in normalized augmentation jets using the split injection. If \(W-W'=2b\), then \(0=W^2-W'^2=4b(W'+b)\), and \(W'+b\) is a unit along the formal normalized jet. Thus the coefficient difference is two-killed. A formal expression for \(e\), or mere special-fibre compatibility, is not a construction of a reading.

\section{The full elementary module and actual geometric classification}
\begin{theorem}[Carried elementary algebra]\label{th:elementary}
For the original moving family, put \(t_j=d_j-d_{j+1}\), \(d_{r+1}=0\), and
\[
 h_j=\begin{cases}\lceil d_j/2\rceil&t_j\ge2,\\
 \lfloor d_j/2\rfloor+1&t_j=1.\end{cases}
\]
The module \(E\) is generated by elements if and only if their divided first cotangents span the cotangent kernel of \(S_1\to S_2\).
\[
 \mu(E)=d_1-d_2,\quad \dim E=2^{d_1}-1,\quad
 \delta(E)=\sum_{j=1}^r
  \left\{\binom{d_j}{h_j}-\binom{d_{j+1}}{h_j}\right\}.
\]
There are actual augmented coordinates \(Z_\alpha\) of heights \(h(\alpha)\in\{1,\ldots,r\}\), such that, for nonempty squarefree supports \(B\), \(h(B)=\min_{\alpha\in B}h(\alpha)\) and
\[
 2N=\bigoplus_{B\ne\varnothing}(\mathbf Z/2^{h(B)})(2Z_B),
 \qquad E=\bigoplus_{B\ne\varnothing}k\,2^{h(B)}Z_B .
\]
The multiplication matrices come from the actual squares \(Z_\alpha^2=2Q_\alpha\) of the integral source, not a choice of multiplication in the associated graded object.
\end{theorem}
Appendix~\ref{app:elementary} constructs the coordinates by the divided-square recursion, uses the full special algebra to control carries, and proves the width via a support-order antichain and a matching threshold submodule. This is an algebraic theorem; it does not assert geometric readability of all its generators.

\begin{theorem}[Exact three-layer geometric readability]\label{th:maximal}
Fix the source \eqref{eq:source} at \(r=3\), \(m=5\). For each basic copy name its first-layer coordinates \((t_i,s_i,v_i,z_i,w_i,y_i)\) according to
\((T,T^2,T^3,T\rho,T^4,T^2\rho)\).
Put
\begin{equation}\label{eq:ideal}
 I_n=(t_i,z_i,y_i,v_is_i,v_iw_i:1\le i\le n)\subset S_1,
 \qquad M_n=\operatorname{in}_1^{-1}(I_n)\subset E .
\end{equation}
Every elementary reading and every matching difference agreeing modulo two has its coefficient (respectively all coefficients) in \(M_n\), under the all-test-ring uniqueness and fixed-basic-source hypotheses above. This upper bound permits different private special divisors and equations. Conversely every finite collection of elements of \(M_n\) is genuinely readable on one fixed protected tower, independent of \(n\), output width and number of arms.

The exact invariants are
\[
 \dim M_n=2^{6n}-5^n+2^{2n}-1,\quad
 \mu(M_n)=5n,\quad \dim(E/M_n)=5^n-4^n,
\]
\[
 \delta(M_n)=\delta(E)=\binom{6n}{3n}
 +\binom{2n}{h}-\binom n h+\binom n{\lceil n/2\rceil},
 \qquad h=2\ (n=1),\quad h=n\ (n\ge2).
\]
\end{theorem}

\begin{proof}[Proof, with the geometric arguments below]
The three-layer upper bound requires more than killing a linear coefficient in each separate label. In Appendix~\ref{app:absolute}, the true slot moments on a large free section algebra have one extra digit available because \(I\cap2A'=2I\) for its quotient to the original nonspecial source. Corrected fourth moments and a local square identity make the divided correction a bounded tangent to *every* private label. It is additive on all words and is zero on the basic label. Uniqueness over the dual numbers forces the correction to vanish. Appendix~\ref{app:tensor} proves the tensor version, retaining the cross contractions even when the dependent private equations mix several labels. It removes every first coefficient in the complementary squarefree supports of \(I_n\) that includes a \(v_i\). This proves necessity without any equality-of-special-divisors assumption.

For sufficiency the original trace supplies \(t_i\) and its squares give the deeper readings \(4X_{2,i},8X_{3,i}\). The sevenfold construction (Appendix~\ref{app:seven}) gives \(z_i\). The weighted principal-part construction (Appendix~\ref{app:weight}) gives \(y_i\) even though its relevant correction is not the square of a normalized bounded function. Two further orbit products of lengths 25 and 35 (Appendix~\ref{app:quadratic}) have divided initial terms \(t_iw_i+s_iv_i\) and \(v_iw_i\) modulo cubic terms. The three primitive and two quadratic signals generate exactly \(I_n\) modulo its augmentation product: \(t_iw_i\) is already in that product, and every complementary term of degree at least three within one block is in the augmentation product. The inherited deeper readings generate \(E_2\). Subtracting lifts of the first initials and then using (1) at higher layers proves that the five actual readings per basic copy generate \(M_n\). All finite sums and products by lifted coefficients are implemented by the protected elementary gates. No replacement by just their leading terms occurs in these word equations.

The quotient \(S_1/I_n\) has basis \(1,s_i,w_i,s_iw_i,v_i\) in each block, so has dimension \(5^n\), whereas \(S_2\) has dimension \(4^n\). All first initials excluded are precisely complementary monomials containing at least one \(v_i\). The dimension formulas follow from (1) and Theorem~\ref{th:elementary}. Minimal monomial generators of \(I_n\) are independent modulo its augmentation product; their lifts already generate \(M_n\), giving minimality. Every support of size at least \(3n\) belongs to \(I_n\) (complementary supports have size at most \(2n\)). The threshold module attaining \(\delta(E)\) in Appendix~\ref{app:elementary} therefore lies in \(M_n\), as do all its deeper-height components. This yields equality of widths.
\end{proof}

For \(n=1\), the dimensions are \(62\) and \(63\) for \(M_1\) and \(E\), respectively; the minimal generator numbers are five and four, while both widths equal 22. With \(n>1\) the defect is not a direct sum of one-variable defects: the forbidden coefficients include \(v_1s_2,v_1v_2\). In particular a complete marked quotient cannot be inferred from separate linear tests. A smaller construction using just the original trace and the sevenfold seed gives \(2^{6n}-2^{4n}+2^{2n}-1\) dimensions (51 when \(n=1\)); the present theorem determines the exact class, not just that enlargement.

\section{Integral joins, markings and exact diagram lifting}
Use common short-output algebra
\[
 C_0=A_n[Y_1,\ldots,Y_b]/(2Y_\nu,Y_\nu^2:1\le\nu\le b),\qquad
 Y_\nu\longleftrightarrow 1+Y_\nu G_{\rm sh},\quad b\ge1.
\]
A joint is the integral pushout of a nonempty finite collection of raw neutral arms, with the common source held fixed. Distinct objects are considered with their common marking.

\begin{theorem}[Complete marked neutral category]\label{th:category}
At height three the objects are precisely
\[
 (A_n/K,\eta+K^b),\qquad K\le_{S_1} M_n,\quad \eta\in M_n^b,
\]
as marked \(C_0\)-quotients. An arrow to \((A_n/K',\eta'+(K')^b)\) exists exactly when \(K\subseteq K'\), \(\eta-\eta'\in(K')^b\), and it is unique. A nonempty finite join has, for any anchor \(v_0\),
\[
 K_{\rm join}=\sum_v K_v+\sum_{v,\nu}S_1(\eta_{v,\nu}-\eta_{v_0,\nu}),
 \qquad \eta_{\rm join}=\eta_{v_0}\pmod{K_{\rm join}^b}.
\]
The minimum number of raw arms for a given object is \(1+\lceil\mu(K)/b\rceil\), with sharp worst value \(1+\lceil\delta(M_n)/b\rceil\). For \(n=b=1\) the worst value is 23, and the kernel \(M_1\) itself needs six arms.
\end{theorem}

\begin{proof}
The established fixed-source category theorem \cite[Theorem 1]{LLMulti} applies to a geometrically readable module; here Theorem~\ref{th:maximal} determines that module including necessity for arbitrary allowed private presentations. Every anchor plus a minimal set of module generators in groups of \(b\) yields the desired joint, since matching outputs imposes exactly their coefficient differences. Each extra arm imposes at most \(b\) generators, proving optimality. The full finite menu \(M_n^b\) realizes all marked objects and comparisons at once. An arrow is a quotient of the already fixed \(A_n\), which proves its criterion and the formula for pushouts.
\end{proof}

The following exact marking boundary, inherited from \cite[Theorem 4]{LLMulti}, is important when the marks are specified intrinsically in \(A_n/K\):
\[
 0\longrightarrow E/K\longrightarrow E(A_n/K)\xrightarrow{\partial}
 K\cap4N\longrightarrow0,\qquad \partial(\bar z)=2z\quad(z\in2N).
\]
Here \(E(X)=2N_X\cap X[2]\). A proposed short output must have zero boundary and its class in \(E/K\) must lie in \(M_n/K\). This criterion includes new two-torsion created by the quotient. A non-elementary absolute marking is not obtained merely by translating its differences.

\begin{theorem}[Exact layer lifting]\label{th:lift}
At height three set \(F_1=M_n,F_2=E_2,F_3=E_3,F_4=0\). Their initial modules are \(I_n,\ker\pi_2,\ker\pi_3\). For prescribed layer ideals, canonical marked arrows and declared finite joins there is a finite necessary and sufficient test on these modules. Starting at \(K_{v,4}=0\), at \(j=3,2,1\) for every retained choice form
\[
 P_{v,j}=\{x\in F_j:\operatorname{in}_j(x)\in L_{v,j}\}/K_{v,j+1},
 \qquad R_{v,j}=F_{j+1}/K_{v,j+1}.
\]
A nonsurjective projection to the prescribed \(L_{v,j}\) rejects that choice. Otherwise choose any \(k\)-linear section \(s^0_v\). Retain all corrections \(h_v:L_{v,j}\to R_{v,j}\) satisfying
\[
 h_v(xl)-xh_v(l)=xs^0_v(l)-s^0_v(xl)
\]
for a basis of \(l\) and all \(6n\) acting variables, together with the induced section compatibility on arrows. Lift section images to \(K_{v,j}\). Finally impose the marking condition and all \emph{integral} join equations of Theorem~\ref{th:category}. The system is nonempty exactly for realizable diagrams in this category.
\end{theorem}
\begin{proof}
The observed layer of \(K\) is \(L_j(K)=\operatorname{in}_j(K\cap D_j)\), by multiplying representatives by \(2^j\). In the stated initial modules the displayed projections are those of actual intersections. Their stable sections are exactly the possible lower intersections with the already chosen higher kernel. Linearity for the acting variables is equivalent to \(S_1\)-linearity, so the equations characterize those sections without choosing a greedy lift. Induced inclusions are equivalent to arrow compatibility. The final marks and joins then give the actual presentation by Theorem~\ref{th:category}. Conversely every actual kernel and its intersections supply the indicated sections. This instantiates \cite[Theorem 6]{LLMulti} on the now exact maximal module, rather than a column-generated subclass. The true carried action in Theorem~\ref{th:elementary} is necessary. For \(V\) vertices and \(d_M=\dim M_n\), the number of branches is at most \(2^{Vd_M^2/2}\) (sum of dimensions of the successive products is at most \(d_M^2/2\)); marks contribute at most \(2^{Vbd_M}\). No optimal complexity claim is made.
\end{proof}

\section{All heights: the product obstruction and the scale of readability}
Return to the original source \eqref{eq:source} for \(r\ge3\), \(q=2^{r-1}\). In one block put
\[
 \begin{split}
 G_1&=\{T^a\rho^i:a\ge1,\ i\ge0,\ a+2i\le q,\ ma>4i\},\\
 G_2&=\{T\}\cup\{T^a\rho^i:a\ge2,\ i\ge0,\ a+2i\le q/2\}.
 \end{split}
\]
Write \(\mathcal D=\{g^2:g\in G_2\}\),
\(\mathcal V=\{gh:g,h\in G_2\}\setminus\mathcal D\), and
\(\mathcal U=G_1\setminus(\mathcal D\cup\mathcal V)\). This local notation \(\mathcal D\) for the square set is used only in the product criterion (not for the pole divisor).

\begin{theorem}[Universal product obstruction in the fixed family]\label{th:prod}
In each block of \(S_1\) let \(I(r,n)\) be the ideal generated by \(a_{i,f}\) with \(f\in\mathcal U\), and by \(a_{i,v}a_{i,h}\) with \(v\in\mathcal V,\ h\in\mathcal D\cup\mathcal V,\ h\ne v\).
Every elementary reading and even matching difference in the fixed-source model has first initial in \(I(r,n)\). The number of independent forbidden coefficients in \(\ker\pi_1\) is
\[
 (2^{|G_2|}+|\mathcal V|)^n-2^{n|G_2|}.
\]
Here
\[
 |\mathcal U|=q-1,\quad |G_1|=1+q/4+q^2/4,\quad
 |G_2|=1+q^2/16,\quad |\mathcal V|=3q^2/16-3q/4+1 .
\]
\end{theorem}
The proof is in Appendix~\ref{app:allob}. The one-pair moment test uses the genuine functions \(H=g,G=h,B=gh,Z=\rho^{q/4}g,S=\rho^{q/4}h,C=\rho^{q/2}gh\). Its tensor extension uses injection moments with an arbitrary number of distinct deep coordinates, keeping multiplicities of overlapping injections before reduction. The complementary basis permits all deep square supports in a block or a single transverse nonsquare product, but not both. Among these complementary squarefree monomials, the ones lying in the transition kernel are exactly those using a transverse product in some block. The nonproduct functions are listed by the following ranges, including the empty final row at \(q=4\):
\[
\begin{array}{c|c}
 a&i\\\hline
 1&0\le i\le q/4\\
 2&1\le i\le q/2-1\\
 3&q/4\le i\le q/2-2
\end{array}
\]
All \(a\ge4\) factor by distributing the exponent into two positions within the two half-height capacities. This counts \(\mathcal U\); the other counts follow by summing the original root sets. In particular the number of readable first divided cotangent directions is at most \(n(q-1)\) rather than the algebraically available \(n(3q^2/16+q/4)\). The theorem is about the fixed source; it is not a bound on a generator number for every other curve.

\begin{theorem}[Simultaneous geometric lower bound]\label{th:cone}
Define
\[
 \begin{split}
 {\cal B}^+={}&\{T\rho^i:q/8<i\le q/4\}\\
 &{}\cup\{T^2\rho^i:q/4<i\le q/2-1\}\\
 &{}\cup\{T^3\rho^i:q/4\le i\le q/2-2\}.
 \end{split}
\]
All its divided first cotangents, together with the inherited \(T\) direction, are read on one protected tower, for all basic copies. If \(\gamma(r,n)\) denotes the maximal dimension of simultaneously readable divided first cotangents, then for \(q\ge8\)
\[
 n(5q/8-1)\le \gamma(r,n)\le n(q-1).
\]
For \(q=4\), Theorem~\ref{th:maximal} gives \(\gamma(3,n)=3n\). Hence \(\gamma(r,n)=\Theta(nq)\), uniformly in \(n\ge1\).
\end{theorem}

The positive theorem uses a globally square-root-saturated space of normalized functions, not a local span inferred from pole weights. Its precise cone is
\[
 {\cal C}^+=\operatorname{span}_k\{T^a\rho^i:
 1\le a\le2q,\ 0\le8i\le qa,\ 
 12i<qa\ \text{if }a=3,6\text{ or }a\ge12\}.
\]
The proof of its saturation uses the actual equation
\(T^{2q}(T^5+1)=\rho^{q+1}T^4+1\).
It separates the desired primitive functions over the polynomial ring in Frobenius. The integral correction-stage bounds, including joint bounds for two selected slots of one injection, suffice for every squarefree moment functional. Only singleton and pair blocks survive in the relevant binary evaluations. Thus the transformed negative factors have true upper rows killed by four, after testing the whole indicated integral quotient. A finite Frobenius-linear operator is realized by genuine arguments using power sums, with protected covers and an actual trace inverse. A triangular extraction on distinct leading orders yields the signals. Appendices~\ref{app:cone} and \ref{app:refine} give the full calculation and finite resource bounds.

\section{An exact boundary for high rows and displaced poles}
The partial gap at large height is not the same for every operation. We specify one operation sharply. At a smooth closed special point, use a parameter \(\nu\) and its unramified coefficient lift. Let \(W\) be any normalized root in a uniquely solved private presentation of the original basic functor, including arbitrary couplings. For a fixed \(R_0\ge1\) consider its high coefficients \(x_l=[\nu^{-l}](W-1)\), with \(2^{j+1}x_l=0\) for all \(l\ge R_0\). Ordinary \(j\)-th cotangent means \([x_l]_j\bmod\mathfrak m_j^2\). For a class \(2^j z\in E_j\), the divided cotangent is \([z]_j\bmod\mathfrak m_j^2\).

\begin{theorem}[All-layer high-row capacities]\label{th:row}
For each \(1\le j\le r\), the exact span, over \(k\) after taking residue-field components, of ordinary \(j\)-th cotangents of such rows across all admissible roots is, per basic block, the span of coordinates indexed by
\[
 \begin{array}{c|l}
 j &\text{coordinate set}\\\hline
 1 &{\cal B}^+\\
 2\le j\le r-2 &{\cal A}(Q),\ Q=2^{r-j}\\
 r-1 &\varnothing\\
 r &\{T\},
 \end{array}\]
\[{\cal A}(Q)=\{T^2\rho^i:Q/4<i\le Q/2-1\}
 \cup\{T^3\rho^i:Q/4\le i\le Q/2-2\}.
\]
The spaces are attained simultaneously on one protected tower, for any chosen positive high-row threshold, with outputs assigned to their corresponding layers.

The same spans are the exact divided-cotangent capacities of this scalar operation: the root \(W\) has ordinary pole order at most \(D\) at the test branch before displacement; \(Y=1+\Delta\) has \(E_j\)-valued increment in a free normalized section space with selected rows \(D+1,\ldots,H'\); impose the bound \(\nu^D(1-2^j\nu^{-\delta}u_0)\) on \(WY\) there, with ordinary unit \(u_0\), \(1\le\delta\le D\), and the sum bound elsewhere. The hypotheses include the full word and the actual section constraints, not just the formal multiplication of Laurent series.
\end{theorem}
For \(r\ge4\) the capacities per block are \(5q/8-2,\ Q/2-2,\ 0,\ 1\) in the indicated ranges; their sum is \(9q/8+3-2r\), a sum of separate projected dimensions. For \(r=3\) they are \(1,0,1\). The inherited nonlinear reading \(4X_2\) is outside the operation's scope. Multiplication of the bound equation by \(2\) forces the high-annihilator condition at threshold \(D+1-\delta\). The first- and higher-layer proofs (Appendices~\ref{app:high} and \ref{app:layers}) use the true corrected endpoint moment with its lifted extra digit; binary tests alone would miss the endpoint. For positive constructions only the cone slopes change to \(Q=2^{r-j}\); the original curve and its actual moving factor \(1-2\rho^q\) are unchanged.

For \(q\ge8\) the remaining primitive directions allowed by the general product obstruction but not yet read in the full category are precisely the following undetermined list among the named coordinate directions:
\[
 T\rho^i\ (1\le i\le q/8),\qquad
 T^2\rho^i\ (1\le i\le q/4).
\]
The scalar theorem does not decide whether arbitrary readings in other operations can attain them. It does not identify all \(E_j\)-valued signals or every nonlinear term at higher heights.

\section{Sparse cotangents but almost full dimension and width}
\begin{theorem}\label{th:asymp}
For \(q\ge8\), put \(d=n(1+q/4+q^2/4)\), \(c=n(5q/8-1)\). Let \(M_0\) be the actual submodule generated by the \(c\) independent readings of Theorem~\ref{th:cone}. Then \(\mu(M_0)=c\) and
\[
 \frac{\dim M_0}{\dim E}\ \ge\
 \frac{1-2^{-c}}{1-2^{-d}},\qquad \dim E=2^d-1.
\]
Put \(h=\lceil d/2\rceil\) and \(B=\binom d h-\binom{d-c}h\), with impossible binomials zero. A readable submodule of \(M_0\) needs at least \(B\) generators, and there are at least \(2^{\lfloor B^2/4\rfloor}\) distinct integral marked kernels. With \(d_1'=|G_1|,\ d_2'=|G_2|\),
\[
 \frac{1-2^{-c}}{1+(r-1)(d+1)2^{-n(d_1'-d_2')}}\ \le\
 \frac{\delta(M_0)}{\delta(E)}\le1.
\]
Both dimension and width ratios tend to one as \(q\to\infty\) uniformly for \(n\ge1\), and at fixed \(q\ge8\) as \(n\to\infty\), while the proportion of first cotangent directions can tend to zero.
\end{theorem}
\begin{proof}
The \(c\) actual initial readings have independent linear parts. Complete them to \(d\) lifted cotangent coordinates in \(S_1\). Every augmentation element squares to zero, so substitution defines an endomorphism with invertible linear part, hence an automorphism by nilpotence. The generated ideal \(I_0=\operatorname{in}_1(M_0)\) is thereby the ideal of the first \(c\) variables, of dimension \(2^d-2^{d-c}\). The generator number follows by independence of the linear parts. This handles the actual nonlinear corrections. The quotient
\[
 V=(I_0\cap\mathfrak m_1^h)/(I_0\cap\mathfrak m_1^{h+1})
\]
has dimension \(B\), with zero augmentation action. Its full preimage in \(M_0\) surjects onto \(V\), so needs at least \(B\) generators. The full inverse images of all subspaces of \(V\) are distinct actual readable kernels; graphs of maps between fixed complementary subspaces of dimensions \(\lfloor B/2\rfloor,\lceil B/2\rceil\) supply the claimed count. On any submodule of \(E\) the lifted generators of its successive initial ideals suffice. Each initial ideal in \(d_j\) truncated variables has at most \(\binom{d_j}{\lceil d_j/2\rceil}\) generators, by echelonization of supports, their minimal antichain, and the Boolean chain bound. Thus the upper bound is \(\sum_j\binom{d_j}{\lceil d_j/2\rceil}\). Finally
\[
 {\binom{d-c}h}/{\binom dh}\le(1-h/d)^c\le2^{-c},
 \qquad \binom dh\ge 2^d/(d+1).
\]
For \(j\ge2,\ d_j\le nd_2'\). Substitution gives the displayed ratios and limits, since \(d_1'-d_2'=3q^2/16+q/4\). These are dimension and width statements, not probabilities that a uniformly random vector of \(E\) is readable.
\end{proof}

\section{Two different obstructions beyond the main classification}
\subsection{The differential criterion and delayed nonlinear loss}
Take any one independent normalized root of an effective positive horizontal divisor \(D\) on a pointed smooth proper \(R\)-curve, with \(H^1(X_k,\mathcal O(\bar D))=0\). Set \(V=H^0(X,\mathcal O(D-y))\), \(W=H^0(X,\Omega^1(2D))\) and
\[
 {\cal V}_j=\operatorname{im}
 (\ker(d:V/2^jV\to W/2^jW)\to V/2V).
\]
Both section spaces are free and commute with base change. In Smith coordinates \(dv_i=2^{a_i}\omega_i\), this image has basis \(\bar v_i\) for \(a_i\ge j\).

\begin{theorem}[Differential freeness]\label{th:der}
\(J_j(A_D)\) is a quotient of the freely truncated algebra on the coordinates of \({\cal V}_j^\vee\). It is equal to that algebra for \(j=1,2\), and for \(j\ge2\) if \(D\) agrees modulo \(2^{j-1}\) with a fixed-multiplicity divisor on disjoint finite etale horizontal primes. In the equality cases its dimension is \(2^{\#\{i:a_i\ge j\}}\).
\end{theorem}
Appendix~\ref{app:derivative} proves not merely survival of tangent coordinates but independence of every squarefree product. It uses \(2dU=0\), the last-digit lifting calculation, and moments satisfying every multiplied root equation. Extra arbitrary coupled word equations are not asserted to preserve freeness.

\begin{theorem}[Arbitrarily delayed product loss]\label{th:delay}
For each \(r\ge3\), let \(q_*=2^r,\ c_*=2^{r-2}\), and use the different curve \(w^3=t^{2q_*}+t+1,\ x=\infty,\ y=(0,1)\).
With \(\eta=w^4/t^{2q_*}\), the actual divisor \(D=(t^{-2q_*}(1-c_*\eta+c_*^2\eta^2))_x\) is nonspecial of degree \(6q_*\), on a smooth proper geometrically integral curve of genus \(2q_*-1\). The layers through \(r-2\) are the full fixed-pole layers; the next two are
\[
 \begin{array}{c|c|l}
 r-1&k[u,v,z]/(u^2,v^2,z^2)&1+ut^{q_*/2}+vt^{q_*}+zt^{2q_*}\\
 r&k[a,b]/(a,b)^2&1+at^{q_*}+bt^{2q_*}.
 \end{array}
\]
Later layers are \(k\), and the transition has kernel \((u,vz)\). Both top tangent directions survive, but their product vanishes even though the derivative lift space has full possible dimension two.
\end{theorem}
Appendix~\ref{app:delay} proves the actual Cartier algebraization, semigroup gaps, both independent all-slot moments and the integral equation that removes the product. At \(r=3\) this is the degree-48 nonspecial example on a genus-fifteen curve; the degree-24 special moving example in \cite[Theorem 7.1]{LLRoots} is earlier and different; Theorem 7.2 there gives the mod-four fixed-special deformation result. The differential test does not predict all later product relations.

\subsection{Variation at fixed special divisors and fixed word equations}
For the original moving family let two uniquely solved presentations share the same curve, basic and private label lists, all word equations and the special divisor of each label; their integral lifts of the pole divisors may differ. Multiply two independent square roots on the function argument alone of the \(S_2\)-valued basic family. The resulting \(S_1\)-point is given by
\[
 \gamma(a_{1,f,i})=a_{2,f,i}\otimes1+1\otimes a_{2,f,i}
 +\sum_{gh=f}a_{2,g,i}\otimes a_{2,h,i}
 \quad(S_1\to S_2\otimes_k S_2)
\]
where unavailable coordinates mean zero.

\begin{theorem}[Fixed-special obstruction]\label{th:special}
For such presentations and any ideal of their corresponding label differences, \(K\subseteq E\) and \(\operatorname{in}_1(K)\subseteq\ker\gamma\). If the actual divisors agree modulo \(2^j\), the analogous assertion uses \(E_j\) and the map \(\gamma_j:S_j\to S_{j+1}\otimes_k S_{j+1}\) from the indicated multiplication, when the basic point factors through \(S_j\). At height three with one basic label,
\[
 \operatorname{rank}\gamma=9,\quad \ker\gamma=(z,y,vw,sv+tw),
 \qquad
 \operatorname{in}_1(K)\subseteq\ker\gamma\cap((z)+\mathfrak m_1^2).
\]
The final necessary target space has dimension 54. Its only possible nonzero cotangent direction is \(z\), and the bound on this cotangent direction is attained by varying an integral lift in the sevenfold construction.
\end{theorem}
Appendices~\ref{app:special} and \ref{app:sharp} prove this by the two-killed difference identity, a local displacement bound, and uniqueness of homogeneous tangents. The refinement uses the actual quotient \(A/A[4]\) and the divided-square quadratic map, whose nonzero independent values exclude the other three directions. We do not claim every subideal of the 54-dimensional space is attainable. The universal upper bound of Theorem~\ref{th:maximal} does not have the fixed-special hypotheses, and the weighted \(y\)-reading changes private special bounds. There is no contradiction.

\section{Scope and further questions}
The exact maximum module and marked diagrams are determined for the designated height-three fixed basic source in the neutral elementary class. No assertion identifies all integral algebras up to unmarked isomorphism or all admissible sources of unrelated shape. For higher heights the primitive gap, nonlinear saturation of the all-height product ideal, and the complete marked category beyond the stated operation are open. The asymptotic width bounds concern the constructed readable module, not an unknown exact maximum. The sharp raw-arm counts do not claim optimal geometric pole degree or optimal auxiliary label count. All constructions use finite effective bounds, but the protecting towers can be large. The original integral two-layer incompatibility and its leading-jet transport remain as in \cite[Theorem 3 and Proposition 1]{LLMulti}. We have not inferred a counterexample for arbitrary replacement of the basic marked data. The technical proofs below establish the new geometric and arithmetic assertions; the previously proved basic source and its transfer arithmetic are cited explicitly as inputs.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

When using a result from this paper, please cite the relevant theorem and the version of the paper used.

\clearpage\appendix
\section{The full elementary module and its width}\label{app:elementary}

\subsection{Input and notation}\label{proof-A-input-and-notation}

Let \(R=\mathbf Z_2\), \(k=\mathbf F_2\), and \(A=R\oplus N\) be the augmented coordinate algebra of \(n\ge1\) independent moving main labels of height \(r\ge2\) on the one curve of \cite[Appendix C]{LLMulti}. Write \[
 D_j=2^jN,\quad E_j=D_j[2],\quad E=E_1,\quad
 S_j=A/(2A+A[2^j]),\quad \pi_j:S_j\longrightarrow S_{j+1}.
\] The powers of two in this appendix multiply actual elements of \(A\). For \(x\in N\) write \([x]_j\) for its image in \(S_j\), and \(\mathfrak m_j\) for the augmentation ideal of \(S_j\).

The inherited inputs are the special-fibre theorem in the original single-label work, the moving-label exponent in \cite[Appendix R, (R.12)--(R.23)]{LLMulti} and the exact layer theorem in \cite[Appendix M]{LLMulti}. In particular \(2^{r+1}N=0\). The special algebra \(A/2A\) is a tensor product over \(k\) of free commutative truncated polynomial algebras with each variable of square zero. Therefore \[
                      x^2\in 2N\qquad(x\in N).                 \tag{A.1}
\] Indeed the augmentation ideal of the whole special algebra has square-zero elements by the characteristic-two Frobenius identity. Divisibility in the augmented summand follows from the direct sum over \(R\). This uses the full special algebra, since a calculation in \(S_1\) alone would only give divisibility modulo \(A[2]\).

Put \(q=2^{r-1}\), \(L=2q\), \(M=q+1\), \(P=2M+4\), \(T=u^{-1}\), \(\rho=w/u^2\). Here \(P\) is the exponent called \(N\) in the equation of the curve. For a single label set \[
 B_j=\{w^i/u^l:0\le i<M,\ 1\le l\le 2^{r-j},\ Pi<Ml\},
\]
\[ G_1=B_1,\quad G_j=\{T^a\rho^i\in B_j:a\ge2\text{ or }T^a\rho^i=T\}\quad(j\ge2),
\] and \(G_{r+1}=\varnothing\). Write \(d_j=n|G_j|\), \(d_{r+1}=0\). The algebra \(S_j\) is freely truncated on the \(d_j\) coordinates \(a_{j,f,i}\), indexed by a label \(i\) and a root \(f\in G_j\), with \(S_{r+1}=k\). The actual root in label \(i\) specializes to \(1+\sum_{f\in G_j}a_{j,f,i} f^{2^j}\). Consequently \[
       \pi_j(a_{j,f,i})=
       \begin{cases}
        a_{j+1,g,i}& f=g^2,\ g\in G_{j+1},\\
        0 & \text{otherwise}.
       \end{cases}                                             \tag{A.2}
\] The squares here need no reduction using the curve equation. The numerator exponents stay below \(M\). Distinct functions in each list have distinct pole orders, so comparison is coefficientwise.

Write \(H_j=G_j\setminus\{g^2:g\in G_{j+1}\}\), \(t_j=n|H_j|=d_j-d_{j+1}\). The \(H_j\) are nested decreasing. In fact \(G_{j+1}\subseteq G_j\). If \(f\in G_{j+1}\) equals \(g^2\) with \(g\in G_{j+1}\), the denominator bound for \(g\) halves and the good-root rule is unchanged between \(j+1\) and \(j+2\). Thus \(g\in G_{j+2}\). At the last height the assertion is vacuous. This proves \(H_{j+1}\subseteq H_j\).

Multiplication by \(2^j\) gives an additive \(A\)-module identification \(\mathfrak m_j\simeq D_j/D_{j+1}\). It induces \(E_j/E_{j+1}\simeq\ker\pi_j\). For the surjectivity in the second assertion, write a representative \(z=2y+c\) with \(2^{j+1}c=0\). Then \(2^jc\in E_j\) has the required initial class. The converse and the kernels follow immediately from these multiplications. Since \(E\subset 2N\) and \(2E=0\), both \(2A\) and \(A[2]\) annihilate \(E\). The action is therefore through \(S_1\), and \(E^2=0\).

\subsection{Generation from the first cotangent kernel}\label{proof-A-generation-from-the-first-cotangent-kernel}

For \(z\in N\) choose any \(Q\in N\) with \(2Q=z^2\), possible by (A.1). The map \[
       \Theta_j([z]_j)=[Q]_{j+1}
\] is well defined on \(\mathfrak m_j\). Two halves differ by two-torsion. Adding \(2y\) to \(z\) changes one choice of half by \(2zy+2y^2\). Adding \(c\) with \(2^jc=0\) changes it by \(zc+c^2/2\), which is killed by \(2^{j+1}\). Its addition error is the image of the product of the two summands, and the divided square of a product of augmentation elements is zero in \(S_{j+1}\) by (A.1). Hence it induces a linear map between cotangent spaces.

For \(f\in G_{j+1}\) one has \[
          \Theta_j(a_{j,f,i})\equiv a_{j+1,f,i}
                       \pmod{\mathfrak m_{j+1}^2}.             \tag{A.3}
\] One way to see (A.3), also given in \cite[Appendix M.1.2, propagation to cotangent spaces]{LLMulti}, is to embed the actual root increment into a sufficiently large free section space at precision \(2^{r+1}\). Include the independent integral lifts of \(f^{2^j}\) among its basis functions \(h_\nu\). Let the augmented coefficients be \(z_\nu\). They lift uniquely in \(N\) because \(2^{r+1}N=0\). The equation \((U_i-1)^2=-2(U_i-1)\) holds on the augmented coefficients at this precision and therefore exactly in \(N\) after using a free product space. Divide its diagonal coefficients by two. In \(S_{j+1}\) the ambiguity from any such division vanishes. Mixed products vanish in the cotangent quotient. The independent squares of the special basis functions now give (A.3). This comparison uses only the one actual label, and extends to its image in the independent-label algebra.

\textbf{Theorem 1.} Suppose \(e_\alpha\in E\) have the property that the cotangent classes of their divided initials \([e_\alpha/2]_1\) span the cotangent kernel of \(S_1\to S_2\). Then \[
                  E=\sum_\alpha A e_\alpha,\qquad
        \mu_{S_1}(E)=t_1=d_1-d_2.                              \tag{A.4}
\] Conversely a generating family of \(E\) has this cotangent property.

\textbf{Proof.} Each \(e\in E\) has the form \(2z\) with \(z\in N\) killed by four. Its divided initial in \(S_1\) is independent of the choice of \(z\). For each \(i,f\in H_1\) (with \(i\) ranging over labels) take a binary combination of the given elements whose divided initial has cotangent class \(a_{1,f,i}\). Denote it by \(2Z_{1,f,i}\). Recursively, whenever \(f\in H_{j+1}\), take \[
       2Z_{j+1,f,i}=Z_{j,f,i}^2,\qquad e_{j,f,i}=2^jZ_{j,f,i}.
\] Nesting supplies the needed previous direction. If \(2^{j+1}Z_{j,f,i}=0\), multiplying the displayed equation by \(2^{j+1}\) gives \(2^{j+2}Z_{j+1,f,i}=0\). Moreover \(e_{j+1,f,i}=Z_{j,f,i}e_{j,f,i}\). By (A.3) the divided initial of \(e_{j,f,i}\) has cotangent class \(a_{j,f,i}\), and it belongs to the actual kernel of \(\pi_j\).

By (A.2) this kernel is the ideal generated by the \(H_j\)-variables. Its intersection with \(\mathfrak m_j^2\) equals its product with \(\mathfrak m_j\), since every squarefree monomial in the intersection has a kernel variable and at least one other variable. The divided initials just constructed therefore generate the whole kernel ideal by nilpotence. Starting at \(E_r\) and lifting successively through \(E_j/E_{j+1}\) proves generation.

The map \(E\to\mathfrak m_1/\mathfrak m_1^2\) given by the divided initial has image exactly the cotangent kernel of dimension \(t_1\), by \(E/E_2=\ker\pi_1\). It sends \(se\) to the scalar augmentation of \(s\) times the image of \(e\). In particular it kills \(\mathfrak m_1E\). This proves the lower bound and the converse. Conversely the first \(t_1\) linear combinations already generate by the argument above. This proves (A.4). \(\square\)

The theorem can also be applied without any preselected readings by lifting each \(a_{1,f,i}\in\ker\pi_1\) to an element killed by four. In that case it describes the module without claiming a geometric way to produce those lifts.

\subsection{A basis and exact multiplication from actual square relations}\label{proof-A-a-basis-and-exact-multiplication-from-actual-square-relations}

Take the full set of \(Z_{j,f,i}\) of the proof. Denote its indices by \(\rho_0\) and put \(h(\rho_0)=j\) for \(Z_{\rho_0}=Z_{j,f,i}\). Different occurrences of a root at different heights give different indices. For each \(j\), the elements \([Z_{\rho_0}]_j\) with \(h(\rho_0)\ge j\) form a truncated coordinate system of \(S_j\). Indeed the assertion at \(r\) follows from their cotangent classes. Descending, the higher elements map to the already constructed basis of the next cotangent space under (A.2), and the height-\(j\) elements supply its kernel. A full cotangent basis generates by nilpotence, and the dimension \(2^{d_j}\) proves freedom with just the indicated square relations.

For a nonempty subset \(B\) let \(Z_B=\prod_{\rho_0\in B}Z_{\rho_0}\) and \(h(B)=\min_{\rho_0\in B}h(\rho_0)\). There are actual additive decompositions \[
 \boxed{\quad 2N=\bigoplus_{\varnothing\ne B}
      (\mathbf Z/2^{h(B)})(2 Z_B),\qquad
          E=\bigoplus_{\varnothing\ne B} k e_B,\quad
          e_B=2^{h(B)}Z_B.\quad}                              \tag{A.5}
\] Indeed the order bound on \(2Z_B\) follows from the shortest factor. For each \(j\), the classes of \(2^jZ_B\) for \(h(B)\ge j\) are the squarefree basis of \(D_j/D_{j+1}\). Descending proves spanning, and the product of the proposed cyclic orders equals \[
       2^{\sum_B h(B)}=2^{\sum_{j=1}^r(2^{d_j}-1)}=|2N|.
\] This proves the first decomposition. Taking the elements killed by two proves the second, in particular \(\dim E=2^{d_1}-1\).

For each \(\rho_0\) write \(2Q_{\rho_0}=Z_{\rho_0}^2\). By (A.5) there are unique coefficients modulo \(2^{h(B)}\) with \[
                Q_{\rho_0}\equiv\sum_{B\ne\varnothing}
                   c_{\rho_0,B}Z_B\pmod{A[2]}.                \tag{A.6}
\] These are defined by the actual squares in the basic algebra. Only their indicated residues are used. The action matrices on (A.5) can be obtained by inserting a factor, replacing any repeated factor \(Z_{\rho_0}^2\) by \(2\sum_B c_{\rho_0,B} Z_B\), and dropping terms with valuation above their shortest height. Each replacement gains at least one factor of two and hence terminates. The resulting coefficients of \(2Z_B\) are read modulo \(2^{h(B)}\). A product lying in \(E\) has each coefficient divisible by \(2^{h(B)-1}\), so these coefficients determine its exact binary coordinates. When \(f\in H_{j+1}\) the associated square has the exact single successor specified in §2. For the other squares (A.6) retains the actual carry coefficients, which cannot in general be inferred solely from a cotangent map.

For later use, suppose a word \(2^d Z_{\rho_1}\cdots Z_{\rho_m}\), \(d\ge1\), is expanded as above. A replacement removes two factors and inserts at least one. Thus a surviving squarefree term with valuation \(d'\) has support at least \(m-(d'-d)\). Combining coefficients can raise valuations and preserves this lower bound. In particular multiplication of \(e_B\) by any single coordinate only gives terms \(e_{B'}\) with \[
        h(B')\ge h(B),\qquad |B'|\ge |B|+1-(h(B')-h(B)).      \tag{A.7}
\]

\subsection{Sharp maximum number of module generators}\label{proof-A-sharp-maximum-number-of-module-generators}

For a finite module put \(\delta(E)=\max_{K\le_{S_1}E}\mu_{S_1}(K)\). Define \[
 \ell_j=
 \begin{cases}
   \lceil d_j/2\rceil & t_j\ge2,\\
   \lfloor d_j/2\rfloor+1 & t_j=1.
 \end{cases}
\] For the main labels, \[
 \boxed{\displaystyle\delta(E)=
 \sum_{j=1}^r\left\{\binom{d_j}{\ell_j}-
                         \binom{d_{j+1}}{\ell_j}\right\}.}    \tag{A.8}
\]

Here are details of the upper bound. For \(K\subset E\), lift minimal generators from the images of \(K\cap E_j\) in \(\ker\pi_j\). The lifted generators together generate \(K\), by reduction one height at a time. In \(S_j\) an initial ideal of such an image remains in the monomial ideal generated by the \(t_j\) height-\(j\) coordinates. Passing to the initial ideal cannot decrease the minimum number of generators. Explicitly, choose a monomial order and echelon bases in the squarefree basis. If a leading monomial can be multiplied by a variable without acquiring a repeated index, it stays leading after multiplication. Thus every nonminimal monomial of the initial ideal belongs to the initial space of the product of the original ideal with \(\mathfrak m_j\). Counting leading monomials gives the claimed inequality.

The minimal supports in the initial ideal form an antichain in \[
          (\mathcal B_{t_j}\setminus\{\varnothing\})
                           \times\mathcal B_{d_{j+1}},
\] where \(\mathcal B_d\) is the Boolean lattice. This poset has width equal to its rank-\(\ell_j\) count. A direct proof uses symmetric chains. The product of two chains decomposes into saturated chains of common centre by successively removing one bottom row and one outer column starting at the end of that row. Iterating this construction gives a symmetric chain decomposition of a Boolean lattice. Removing the empty element of the first factor leaves centres \(t_j/2\) and \((t_j+1)/2\) when \(t_j\ge2\), or a singleton at rank one when \(t_j=1\). Multiplying with the second factor gives, for \(t_j\ge2\), centres \(d_j/2\) and \((d_j+1)/2\). Each resulting integer interval crosses \(\lceil d_j/2\rceil\). In the singleton case they all cross \(\lfloor d_j/2\rfloor+1\). That rank itself is an antichain. Counting it proves the upper bound in (A.8).

For the lower bound the thresholds strictly decrease. Here are the dimension details. For each \(2\le l\le q\) the indices \(0\le i\le\lfloor(l-2)/2\rfloor\) satisfy \(M(l-2i)-4i\ge 2M-2(q-2)>0\). Together with \(T\) they give \(|G_1|\ge 1+q^2/4\). For \(q=2\) this gives \(|G_1|\ge2|G_2|=2\). For \(q\ge4\), \[
       1+q^2/4\ \ge\ 2(1+q^2/16)=2|G_2|.
\] The same calculation for \(2^{r-j}\) in place of \(q\) and the \cite{LLMulti} formula \(|G_j|=1+\lfloor(2^{r-j})^2/4\rfloor\) for \(j\ge2\) show \(d_j\ge2d_{j+1}\) for all \(j<r\). For \(n\ge2\) every \(t_j\ge2\) and \(d_{j+1}\ge2\), which suffices for strict decrease. For \(n=1\), the last counts are \(2,1\) with thresholds \(2,1\). If \(r\ge3\) the preceding count is at least five and its threshold at least three. Further counts are at least double their successors, all of which are at least five.

Let \(K\) be the binary span of all \(e_B\) with \(|B|\ge\ell_{h(B)}\). The estimate (A.7) and the strict decrease by at least one per height show that every coordinate multiple of such an element has support strictly above the threshold of each resulting height. Thus \(K\) is a submodule, and no threshold element contributes to \(\mathfrak m_1 K\). Conversely every above-threshold support can have one element removed while retaining a shortest factor and staying in \(K\). Multiplying the smaller support by the removed coordinate recovers the original basis element. Consequently the threshold elements form a basis of \(K/\mathfrak m_1 K\), proving (A.8).

For \(n=1,r=3\) one obtains \(d=(6,2,1)\), \(t=(4,1,1)\), \(\ell=(3,2,1)\), \(\dim E=63\), \(\mu(E)=4\) and \(\delta(E)=22\). The old readable submodule has dimension \(35\) at this height. Statements (A.4)--(A.8) concern the full module. Any conclusion on the sharp geometric number of raw arms for this larger module additionally requires that all the generating directions be readable in the allowed presentation.

\section{The differential freeness theorem}\label{app:derivative}

\subsection{Statement}\label{proof-B-statement}

Let \(X/\mathbf Z_2\) be a smooth proper relative curve with geometrically integral fibres, \(y\) a section, \(C=X_{\mathbf F_2}\), and \(D\) an effective horizontal Cartier divisor of positive degree away from \(y\). Suppose \[
                     H^1(C,\mathcal O_C(\bar D))=0.             \tag{B.1}
\] Use one normalized label \(U\) of bound \(D\), with \(U^2=1\), and its actual augmented algebra \(A_D=R\oplus N\). Write \(R=\mathbf Z_2,\ k=\mathbf F_2,\ R_j=R/2^j,\ X_j=X_{R_j}\), and \(S_j=A_D/(2A_D+A_D[2^j])\). Let \[
 V=H^0(X,\mathcal O_X(D-y)),\qquad
 W=H^0(X,\Omega^1_{X/R}(2D)),\qquad d:V\longrightarrow W.
\] The source is the summand of sections vanishing at the base point, by splitting off constants. Both modules are finite free and commute with base change, by (B.1) and the vanishing for \(\Omega^1(2D)\) on the special fibre. A section with denominator \(a\) has derivative with denominator at most \(a^2\). Set \[
 \mathcal V_j=\operatorname{im}\left(\ker(d:V/2^jV\longrightarrow W/2^jW)
                  \longrightarrow V/2V\right).
\] These are precisely the normalized special sections having a \(D\)-bounded lift of derivative zero modulo \(2^j\).

Choose Smith bases \(dv_i=2^{a_i}\omega_i\), \(a_i\ge0\). There are no zero columns since \(d\) is injective on normalized sections in characteristic zero. Then \(\mathcal V_j\) has basis \(\bar v_i\) for \(a_i\ge j\). Write \(U-1=\sum_i z_i v_i\).

\textbf{Differential criterion.} For every \(j\ge1\), \(S_j\) is a quotient of the freely truncated algebra on the coordinates \([z_i]_j\) with \(a_i\ge j\). This quotient is an isomorphism in each of the following cases.

\begin{itemize}
\tightlist
\item
  \(j=1\) or \(j=2\).
\item
  More generally, \(j\ge2\) and \(D\) agrees modulo \(2^{j-1}\) with a divisor \(D_0\) supported on disjoint finite étale horizontal primes with fixed multiplicities.
\end{itemize}

In these cases \(\dim_k S_j=2^{\dim_k\mathcal V_j}\), including all products. The case \(j=2\) requires no additional hypothesis, since every divisor on \(C\) has such a fixed lift. Lift each closed point over its unramified extension by smoothness. Its Galois conjugates have distinct reductions, and their union descends to a finite étale divisor. Retain the multiplicities. For \(D=0\) the normalized increments vanish and the assertion is immediate.

\textbf{Universal upper bound.} Differentiating \(U^2=1\) and multiplying by \(U\) gives \(2\,dU=0\) on the complement of \(D\). The identity holds in the differential section space, since a relative Cartier denominator remains a nonzerodivisor after base change. Hence \(2^{a_i+1}z_i=0\). All \(a_i<j\) coordinates disappear in \(S_j\). The special algebra is freely truncated on the original section coordinates, because the squares of independent special functions are independent. In particular the remaining coordinates have individual square zero. This proves the upper bound.

\subsection{A lifting calculation on the punctured curve}\label{proof-B-a-lifting-calculation-on-the-punctured-curve}

Let \(Z=\operatorname{supp}\bar D\) and \(O_j=X_j\setminus Z\). This is a nilpotent thickening of an affine punctured curve, hence affine. Functions on \(O_1\) lift to all finite precisions there. Normalize a lift of a function vanishing at \(y\) by subtracting its value at that point.

If \(s\) on \(O_m\) has \(ds=0\bmod 2^m\), its special reduction is a \(2^m\)-th power in \(k(C)\). In a local parameter \(t\) at \(y\), every positive coefficient with exponent not divisible by \(2^m\) vanishes modulo two. A rational function with only even powers in that Laurent expansion is a square. Indeed \(k(C)\) has degree two over its subfield of squares, by comparing degrees over \(k(t)\) and \(k(t^2)\). The parameter \(t\) has odd valuation and the basis \(1,t\) over that subfield separates the even and odd parts. Iterating proves the assertion. Valuations give regularity on \(O_1\) and the divided pole bounds whenever the original bound is present.

If \(f\) has special bound \(\lfloor\bar D/2^b\rfloor\), an arbitrary normalized lift \(\widehat f\) on the punctured curve satisfies the fixed bound \(D_0\) after taking its \(2^b\)-th power modulo \(2^{b+1}\). At each fixed prime in the completed unramified chart, replace the lift by a Laurent lift respecting the divided bound. The two functions differ by twice a Laurent series. The binomial identity \[
                  (u+2v)^{2^b}\equiv u^{2^b}\pmod {2^{b+1}}  \tag{B.2}
\] shows that only the bounded local lift matters. This works with arbitrary coefficient indeterminates.

Fix \(j\ge2\) under the congruence hypothesis and put \(Q=2^j\). For \(\bar s\in\mathcal V_j\), write \(\bar s=g^Q\) as above. There is a function \(h\) on \(O_1\), vanishing at \(y\), such that for arbitrary normalized lifts \[
                   \widehat g^Q+2^{j-1}\widehat h^{\,2}
                 \quad\text{has the true bound }D\bmod 2^j.   \tag{B.3}
\]

Start with the bounded lift \(s\) of derivative zero and subtract \(\widehat g^Q\). The difference is divisible by two on the open and bounded by \(D_0\) modulo \(2^{j-1}\) by (B.2). For \(b=1,\ldots,j-2\), suppose the residual difference is divisible by \(2^b\), has zero derivative modulo \(2^j\), and is bounded by \(D_0\) modulo \(2^{j-1}\). Its quotient by \(2^b\) has derivative zero modulo \(2^{j-b}\). The special reduction of this quotient has bound \(\bar D\), by checking the Laurent coefficients. It is a power \(g_b^{2^{j-b}}\) of a normalized function with the corresponding divided bound. Subtract \(2^b\widehat g_b^{\,2^{j-b}}\) from the difference. This term is bounded by \(D_0\) modulo \(2^j\) by (B.2), and by \(D\) at this precision because \(b\ge1\) and \(D=D_0\bmod 2^{j-1}\). Its derivative vanishes modulo \(2^j\). The new difference is divisible by \(2^{b+1}\). At the end the quotient by \(2^{j-1}\) has zero derivative in characteristic two and equals \(h^2\) on \(O_1\). Removing the intermediate terms from the original bounded lift proves (B.3). The intermediate list is empty at \(j=2\).

We will also use a necessary version of this calculation. If a derivative-zero lift exists through precision \(2^m\) and the divisor is fixed through precision \(2^b\) with \(1\le b<m\), the same subtraction of the terms strictly below digit \(b\) leaves a correction \(2^b h^{2^{m-b}}\) modulo \(2^{b+1}\). For the pole calculation one needs only precision \(2^{b+1}\). For the derivative on the punctured open one retains precision \(2^m\) throughout. The intermediate terms have the true bound at precision \(2^{b+1}\) since each contains a factor of two.

\subsection{All-slot construction}\label{proof-B-all-slot-construction}

For a finite list of functions \(v_1,\ldots,v_l\) on a punctured curve, all zero at \(y\), define the injection sum on \(d\) slots by \[
       I(v_1,\ldots,v_l)=
        \sum_{\alpha:\{1,\ldots,l\}\hookrightarrow\{1,\ldots,d\}}
                        \prod_{i=1}^l v_i(x_{\alpha(i)}).
\] The empty-list value is one. This expression is an integer polynomial in the sums \(\sum_\nu v(x_\nu)\), where \(v\) ranges over products of nonempty sublists. Indeed the product of the individual sums is the unrestricted assignment sum. Group its terms by the partition into equal slots. Subtract the injection sums for all proper mergers, which have shorter lists. This recursion works over the integers even when some functions coincide and is independent of \(d\).

For a nonempty subset of the basis vectors \(\bar v_i\) with \(a_i\ge j\), write \(\bar v_i=g_i^Q\), and choose \(h_i\) as in (B.3) for \(j\ge2\). Use lifts to \(O_{j+1}\). With \(Q=2^j\), take the following moment on every number of slots. \[
 \mathcal P=
       I(\widehat g_1,\ldots,\widehat g_l)^Q
       +2^{j-1}\sum_{i=1}^l
           I(\widehat g_1^{Q/2},\ldots,\widehat g_{i-1}^{Q/2},
                      \widehat h_i,\widehat g_{i+1}^{Q/2},\ldots,
                         \widehat g_l^{Q/2})^2.                \tag{B.4}
\] For \(j=1\) use just the first term. Formula (B.4) is evaluated over \(R_{j+1}\). It is symmetric in the slots, evaluating one slot at \(y\) deletes the slot, and setting two slots equal has the same effect as deleting both. Indeed equal slots change every sum by twice a function. Each injection polynomial changes by a multiple of two, so (B.2) and the same identity for the square in the correction prove the last assertion.

Consider one tagged slot, with all other slots allowed to vary. In that slot the first injection sum is exactly \[
                      I_0+\sum_i\widehat g_i I_{-i},
\] where \(I_0\) is computed on the other slots with the original list and \(I_{-i}\) omits \(i\). Its \(Q\)-th power has the fixed bound \(D_0\) modulo \(2^j\), by the same local replacement as in (B.2). Its pure terms \(\widehat g_i^Q I_{-i}^Q\) have this property separately. Every mixed term of the expansion has even coefficient. The sum of the mixed terms is bounded for \(D_0\) modulo \(2^j\) and has Laurent coefficients divisible by two. It therefore has the true bound \(D\) modulo \(2^j\), since the local equations for the divisors agree up to units modulo \(2^{j-1}\).

In the correction of (B.4) only the reduction modulo two of the squared injection sum is needed for the bound modulo \(2^j\). Its tagged-slot terms are constants, \(\widehat g_h^Q\) for indices \(h\ne i\), or \(\widehat h_i^2\). The latter occurs with coefficient \(I_{-i}^Q\) modulo two. Thus the only terms requiring correction combine to precisely (B.3) times \(I_{-i}^Q\). The other terms in the correction have the special bound after removing \(2^{j-1}\). This proves the bound in every slot simultaneously. For \(j=1\) the first term has the special bound by direct reduction.

\subsection{Descent through the last digit}\label{proof-B-descent-through-the-last-digit}

The moment families satisfy the root relations modulo \(2^{j+1}\) and the true pole condition modulo \(2^j\). The following argument applies to any such families expressed by a fixed finite polynomial in single-slot sums of functions vanishing at \(y\).

Choose an effective \(E'\ge D\), disjoint from \(y\), sufficiently large to contain the occurring single-slot functions and products at precision \(2^{j+1}\) and with vanishing special \(H^1\). Clear denominators of the finitely many possible single-slot products. This gives a bound independent of the number of slots. Expand the moments in tensor powers of a free section basis \(1,s_1,\ldots,s_m\) with \(s_i(y)=0\). Coefficients with specified nonconstant slots define a linear functional on the corresponding coordinate monomials of the large-bound section algebra. Permutation of slots and deletion at \(y\) make the prescription consistent. Setting two slots equal and deleting them says precisely that the coefficients of the square equation, multiplied by all other coordinate monomials, vanish. Thus there is a functional \(\Lambda:A_{E'}\longrightarrow R_{j+1}\) on the actual large-bound root algebra.

By (B.1), the small bound and its double have free base-changing section spaces, and the inclusions into the corresponding large spaces split over \(R\). Indeed the inclusions are injective on special fibres, so an invertible minor gives a splitting. Restriction of each large section space to the punctured affine open is also split injective as a module map. Postcompose it with the base-point jets through the degree of the large bound, including the constant coefficient. This composite is injective on the special fibre by counting zeros, so has a left inverse over \(R\) and after every base change. Thus extracting coefficients in the remaining slots is legitimate even in finite precision. Choose a normalized basis for \(E'\) extending one for \(D\), with complementary variables \(b_i\) generating the ideal \(I\) cutting out \(A_D\). The slotwise bound modulo \(2^j\) means \(\Lambda(I)\subseteq2^j R_{j+1}\), by extracting coefficients in every other slot.

The squares of the complementary special functions are independent modulo the space of the doubled small bound. A relation would put the square of a linear combination in that bound, and pole orders put the combination itself in the small bound. Lift the corresponding extracting functionals in the doubled large space, annihilating the doubled small space and selecting the indicated complementary squares. In the root equation every other surviving term has a factor of two and a complementary variable. It follows that \(b_i^2\in 2I\). Every other section coordinate has square in \(2A_{E'}\) by the special algebra. Modulo \(2I\), the ideal \(I\) is therefore spanned by the squarefree monomials containing a complementary variable. These monomials are independent in the special algebra. This proves \[
                          I\cap2A_{E'}=2I.                   \tag{B.5}
\] The binary functional \(\Lambda|_I/2^j\bmod 2\) extends, by (B.5), to the entire special algebra. Subtract \(2^j\) times this extension from \(\Lambda\). The result factors through \(A_D\) and has the same reduction modulo two.

The reduction of any functional \(A_D\to R_{j+1}\) factors through \(S_j\), since \(2^j\)-torsion maps into \(2R_{j+1}\). In (B.4) the reduced moments are exactly the injection sums of the chosen \(\bar v_i=g_i^Q\), by Frobenius. The new functional on \(S_j\) extracts the squarefree monomial of those coordinates and annihilates the other squarefree monomials. Augmentation extracts the empty monomial. All proposed monomials are independent. This proves Theorem~\ref{th:der}.

\subsection{An exact finite family of coefficient signals}\label{proof-B-an-exact-finite-family-of-coefficient-signals}

Fix a parameter \(t\) at \(y\), write \(U=1+\sum_{m\ge1}c_mt^m\), let \(g_C\) be the genus and take \[
               J=\max(1,2g_C-1+2\deg D).
\] The first \(J\) coefficients of a differential in \(W\), from degree zero through \(J-1\), give a split injection over \(R\). Its reduction is injective because a nonzero section of \(\Omega^1_C(2\bar D)\) has at most \(2g_C-2+2\deg D\) zeros counted with multiplicity. Lift an invertible minor. Thus the coordinates of \(dU\) in the Smith basis are integral linear combinations of \(m c_m\) for \(1\le m\le J\).

Each \(\lambda\) in the dual of the differential jet space whose reduction annihilates the image of \(d(V/2V)\) gives an element \[
                     e_\lambda=\sum_{m=1}^J \lambda_m m c_m
                              \ \in\ 2N\cap A_D[2].           \tag{B.6}
\] Evenness follows from the annihilator condition in the full special section space. The two-torsion assertion follows from \(2dU=0\). Changing a lift of \(\lambda\bmod 2\) has no effect. The Smith rows with \(a_i=1\) yield \(e_\lambda=2z_i\). By Theorem~\ref{th:der} for \(j=1,2\), these divided initials form a basis of the cotangent kernel of \(S_1\to S_2\). Equivalently use the rows \(2c_m\) for \(m\equiv2\bmod4\), together with binary combinations of the odd rows annihilating the full special section space. Rows \(4\mid m\) need not vanish integrally, but their divided initials in \(S_1\) vanish. Odd multiples act identically on elements killed by two.

On the actual original main family, Theorem~\ref{th:elementary} now implies that the algebraic elements (B.6) generate the whole \(E\) for any finite number of independent labels. Their number can be reduced to \(d_1-d_2\). This is a statement about coefficients of genuine universal roots. Producing them by private bounded-root presentations is an additional geometric question.

\section{Delayed nonlinear loss on a nonspecial divisor}\label{app:delay}

\subsection{Statement}\label{proof-C-statement}

Let \(r\ge3\), \(q=2^r\), \(c=2^{r-2}\), and \(R=\mathbf Z_2,\ k=\mathbf F_2\). On the smooth proper completion of \(w^3=t^{2q}+t+1\) take \(x=\infty\) and \(y=(0,1)\). In the completed chart at \(x\) set \[
       \eta=w^4/t^{2q},\qquad
       \phi=t^{-2q}(1-c\eta+c^2\eta^2),\qquad
       D=(\phi)_x.                                            \tag{C.1}
\] Let \(A_D\) represent the normalized root \(U^2=1,\ U(y)=1\) with this bound. Write \(S_j=A_D/(2A_D+A_D[2^j])\).

\textbf{Delayed product loss.} The divisor is nonspecial of degree \(6q\) on a curve of genus \(2q-1\). For \(1\le j\le r-2\) the layers are the full fixed-pole layers on the normalized sections of \(\lfloor 6q/2^j\rfloor x\). The remaining nontrivial layers and marked roots are \[
 \begin{array}{c|c|l}
 j & S_j & U|_{S_j}\\ \hline
 r-1 & k\langle u,v,z\rangle & 1+u t^{q/2}+v t^q+z t^{2q}\\
 r   & k[a,b]/(a,b)^2         & 1+a t^q+b t^{2q}.
 \end{array}                                                  \tag{C.2}
\] Here \(k\langle u,v,z\rangle=k[u,v,z]/(u^2,v^2,z^2)\). All \(S_j\) for \(j\ge r+1\) are \(k\). Both top tangent coordinates survive, and their product vanishes although the derivative-zero lift space at this height has full possible dimension two.

At \(r=3\) the data are \[
 w^3=t^{16}+t+1,\quad
 \phi=t^{-16}-2w^4t^{-32}+4w^8t^{-48},\quad \bar D=48x.
\] At height two the bound \(12x\) permits \(t,t^2,t^3,t^4\), of which precisely \(t^3\) is lost. Height three has the directions \(t^8,t^{16}\) with zero product. The required first moments modulo eight are \(t^8-4w^2t^8\) and \(t^{16}+2w^4-2\). The proof below includes the exceptional correction at \(r=3\).

\subsection{Smoothness, the gap and the moving divisor}\label{proof-C-smoothness-the-gap-and-the-moving-divisor}

Put \(s=1/t\), \(H=1+s^{2q-1}+s^{2q}\). Choose \(e\in\{1,2\}\) with \(2qe+1=3h\). The chart with \(H\) invertible and \(\tau=w^e/t^h\) has equation \(\tau^3=sH^e\). On the overlap one recovers \(w\), using \(\gcd(3,e)=1\). These monic charts give a finite flat triple cover of the projective line. The affine special equation has a unit partial derivative in \(t\), and the infinity chart has a unit partial derivative in \(s\) at the added point. Properness and flatness give smoothness over \(R\). The simple zero of \(sH^e\) at \(s=0\) gives geometric irreducibility of both fibres by the valuation criterion for a cube. The point \(x\) is a section with parameter \(\tau\), and \(t\) is a parameter at \(y\) since \(3w^2\) is a unit there.

At \(x\), \(t,w\) have pole orders \(3,2q\). The functions \(t^i w^b\), \(i\ge0,\ 0\le b\le2\), are an affine basis with distinct pole orders. Consequently the special pole semigroup is \(\langle3,2q\rangle\). Its three residue classes have least orders \(0,2q,4q\). The genus is \(2q-1\), either by counting the missing orders or by the degree-three tame map with \(2q+1\) branch points, each of ramification index three. In particular \[
                q,\quad 13q/4\quad\text{are gaps}.             \tag{C.3}
\] For \(q\), use \(q<2q\) and \(3\nmid q\). For \(13q/4\), use \(13q/4<4q\) and \(13q/4\equiv4q\bmod3\). At \(r=3\) these gaps are \(8\) and \(26\).

The pole order of \(\eta\) is \(2q\), so the three terms of (C.1) before scalar coefficients have zero orders \(6q,4q,2q\). Thus \(\phi\) belongs to \(R[[\tau]]\) and reduces to a unit times \(\tau^{6q}\). Weierstrass preparation gives a finite free horizontal component of rank \(6q\). The infinity chart ring maps onto its quotient because \(1,\tau,\ldots,\tau^{6q-1}\) generate modulo two and the quotient is finite over \(R\). This closed immersion into the chart gives a closed immersion into the curve since the finite source is proper and the curve separated. Its ideal is Cartier at the special point by faithful flatness of completion, hence on the finite component since its special point meets every closed nonempty locus. It is disjoint from \(y\) by properness and the special support. Moreover \(\deg\bar D=6q>4q-4=2g-2\), so (B.1) of Appendix B holds. The divisor agrees with \(D_0=6q x\) modulo \(c\).

\subsection{Lower layers and the missing coordinate}\label{proof-C-lower-layers-and-the-missing-coordinate}

For \(1\le j\le r-2\), every divided-bound special function has a normalized lift on the punctured curve whose \(2^j\)-th power satisfies the fixed bound modulo \(2^j\), by (B.2) of Appendix B. This is the true bound at this precision. The derivative of that power is zero modulo \(2^j\). Theorem~\ref{th:der} gives the full fixed-pole layer.

At \(j=r-1\) the divided bound is \(12x\). Since \(2q>12\), the normalized special basis is \(t,t^2,t^3,t^4\). For the first, second and fourth directions take the respective lifts \[
                 t^{q/2},\quad t^q,\quad
                 t^{2q}+c(w^4-1).                            \tag{C.4}
\] Their derivatives vanish modulo \(2^{r-1}\). The first two terms multiplied by \(\eta\) have pole order at most \(5q\). Also \[
                  \phi(t^{2q}+cw^4)=1+c^3\eta^3.               \tag{C.5}
\] Here \(3(r-2)\ge r\). This proves the pole tests since subtracting the scalar \(c\) is harmless.

If the third direction passed the derivative test, the normal form (B.3) of Appendix B at \(j=r-1\) would give a function \(h\) regular away from \(x\) with \[
                  t^{3q/2}+c h^2
                    \quad\text{bounded by }D\bmod 2^{r-1}.
\] After multiplication by \(\phi\), at the digit \(c\) this requires \(h^2-w^4/t^{q/2}\) to have pole order at most \(6q\). But \(w^4/t^{q/2}\) has pole order \(8q-3q/2=13q/2>6q\). Thus \(h\) would have pole order \(13q/4\), violating (C.3). Since the other three directions lift and the test is linear, the lost coordinate vanishes identically in the section expansion on \(S_{r-1}\). Theorem~\ref{th:der} gives the entire first row of (C.2), including independence of products.

At \(j=r+1\) the divided bound is \(3x\). Its sole possible direction would have special function \(t^{2q}\). Apply the necessary version of the digit subtraction in §2 of Appendix B, with \(m=r+1\), \(b=r-2\). There would be a bounded lift \(t^{2q}+c h^8\bmod 2^{r-1}\). Hence \(h^8-w^4\) would have pole order at most \(6q\), forcing the impossible pole order \(q\) for \(h\). The universal upper bound of Theorem~\ref{th:der} gives \(S_{r+1}=k\) and then the same for every later layer.

\subsection{Two independent top directions on the true bound}\label{proof-C-two-independent-top-directions-on-the-true-bound}

The divided bound at \(j=r\) is \(6x\), so \(U|_{S_r}=1+a t^q+b t^{2q}\), with \(a^2=b^2=0\), by the upper bound of Appendix B. To prove independence of \(a,b\), work at precision \(2^{r+1}\). For any number of slots on the affine open write \[
       A=\sum_\nu t_\nu,\qquad B=\sum_\nu (w_\nu-1),
             \qquad C_*=\sum_\nu w_\nu t_\nu^4 .
\] Use the following two families of moments. \[
 \begin{split}
      P_1&=A^q-\mathbf 1_{r=3}\,4C_*^2,\\
      P_2&=A^{2q}+c B^4+2c B^2 .
 \end{split}                                                   \tag{C.6}
\] They are symmetric, deletion at \(y\) holds, and two coincident slots can be removed modulo \(2^{r+1}\). For the powers of \(A\) use (B.2) of Appendix B. The term \(cB^4\) is invariant under even changes modulo \(8c=2^{r+1}\), and \(2cB^2\) has the same property. At \(r=3\), \(4C_*^2\) is invariant modulo sixteen.

We check each tagged slot modulo \(2^r\), the precision needed before the last-digit descent. Write \(A=A_0+t\) and likewise for the other sums. The first pure tagged-slot term of \(P_1\) is \(t^q\) at \(r\ge4\). Multiplication by \(\eta\) gives pole order \(5q\), and \(c^2\) vanishes modulo \(2^r\) in this range. For \(r=3\) the pure term is \(t^8-4w^2t^8\). Its product with the local equation is congruent modulo eight to \[
       t^{-8}-2w^4t^{-24}+4w^2t^{-40}(w^6-t^{32}).
\] The first two terms are regular at \(x\). In the third term replace \(w^6-t^{32}\) by \((t+1)^2\) modulo two using \(w^3=t^{16}+t+1\). The term is regular at \(x\). This explicitly checks the exceptional high pole.

The pure term of \(P_2\) satisfies \[
 t^{2q}+c(w-1)^4+2c(w-1)^2\equiv t^{2q}+c(w^4-1)\pmod{2^r},
\] because \((w-1)^4+2(w-1)^2=w^4-4w^3+8w^2-8w+3\). Equation (C.5) checks the bound.

All mixed terms can be checked coefficient by coefficient. For \(0<i<2^m\), \[
                  v_2\binom{2^m}{i}=m-v_2(i).
\] Indeed \(\binom{2^m-1}{i-1}\) is odd, by the binary geometric-series identity in characteristic two. Thus in each expansion of \(A^q\) and \(A^{2q}\) the only mixed term of valuation one has \(t\)-exponent \(q/2\) and \(q\), respectively. Multiplying by \(\eta\) leaves their pole orders at most \(5q\), and the \(c^2\) term vanishes against a factor of two for every \(r\ge3\). For every mixed term of valuation at least two, the motion disappears modulo \(2^r\) since \(4c=2^r\), and the fixed bound is automatic. In \(cB^4\) only the mixed term with \((w-1)^2\) can remain modulo \(2^r\). Its coefficient is divisible by \(2^{r-1}\), and its special pole order is \(4q\). The mixed terms in \(2cB^2\) and in the exceptional \(4C_*^2\) vanish at the required precision. Terms independent of the tagged slot are regular there.

By the all-slot last-digit descent of Appendix B §4, the two families give functionals on the true \(A_D\) at precision \(2^{r+1}\) after a correction divisible by \(2^r\). Their reductions through \(S_r\) have first moments \(t^q,t^{2q}\). Thus \(a,b\) are linearly independent. The conclusion uses every monomial multiple of the root equation through the two-slot deletion identity.

\subsection{The actual integral carry annihilates the product}\label{proof-C-the-actual-integral-carry-annihilates-the-product}

At \(y\) write \(U=1+\sum_{m\ge1} z_m t^m\) in \(A_D[[t]]\). The first row of (C.2) gives \[
               z_{3q/2}=2v_0+\kappa,\qquad 2^{r-1}\kappa=0.
\] Take \(v_0\) augmented. Every augmented square is divisible by two by the full special algebra. Choose \(H\) with \(2H=\kappa^2\), so \(2^r H=0\). Then \[
              z_{3q/2}^2=2V_*,\qquad
              V_*=2v_0^2+2v_0\kappa+H,\qquad [V_*]_r=0.
\] The coefficient of \(t^{3q}\) in the one integral equation \(U^2=1\) now reads \[
          2\left(z_{3q}+V_*+
                \sum_{i=1}^{3q/2-1} z_i z_{3q-i}\right)=0.
\] The parenthesis therefore vanishes in \(S_r\). The only remaining term there is \(ab\), proving \(ab=0\). Together with the two independent moments and the augmentation, this proves the second row of (C.2). The statement that the derivative lift space has dimension two follows from the upper bound and the existence of both independent coordinates. It also follows directly by differentiating the pure lifts of §4.

The two last layers of this family expose an additional generator in the comparison kernel of the transition. In the notation of (C.2), \[
                    \ker(S_{r-1}\to S_r)=(u,vz).
\] The cotangent kernel detects only \(u\). The extra quadratic generator is forced by the same integral square equation. This restricts any claim that derivative data alone classify all heights on arbitrary nonspecial moving bounds. In the original moving main family, the separate all-height independence theorem rules out such missing products, which is why the full elementary module theorem of Appendix A applies there.

\section{The negative factor and the sevenfold readout}\label{app:seven}

\subsection{Result and scope}\label{proof-D-result-and-scope}

Use the three-layer moving basic label, so \[
 q=4,\quad M=5,\quad L=8,\quad C:\ w^5=u^{14}+u^6+u.
\] \[
 x=(0,0),\quad y=\infty,\quad T=1/u,\quad \rho=w/u^2.
\] The main label \(U\) has the actual bound \((u^8-2w^4)_x+\ell\) of \cite[Appendix R]{LLMulti}, with \(\ell\) of degree three, and \(U(y)=1,\ U^2=1\). Its augmented algebra is denoted \(A=\mathbf Z_2\oplus N\). In this appendix \[
 E=2N\cap A[2],\qquad S=J_1(A),\qquad
 \operatorname{in}_1(2a)=[a]_1 .
\] The last notation is the additive identification modulo \(4N\). The cotangent class of \(\operatorname{in}_1(e)\) is taken in \(\mathfrak m_S/\mathfrak m_S^2\).

\textbf{Theorem.} There exists one smooth proper geometrically integral curve over \(\mathbf Z_2\), obtained by a fixed tower over the original curve for \(r=3\), on which the entire original basic space and the original short output space are unchanged under every base change. On it a finite set of uniquely solved private labels reports \[
                 1+eG_1,\qquad e\in E,\qquad
       \operatorname{in}_1(e)\equiv a_{1,T\rho}
                       \pmod{\mathfrak m_S^2}.
\] Here \(G_1\) is the pullback of the original short section. The same tower works for any finite number of independent copies of this basic label, any output width and all choices of words in the elementary multiplication and switch construction. In particular this strictly enlarges the principal readable submodule \(A(2X_1)\), whose first cotangent image is supported on \(a_{1,T}\).

The construction uses one local test point of degree three and seven global auxiliary polynomial roots. The seven global functions serving as their arguments need only have the prescribed jets at the test point. No global equality between their product and a norm in one variable will be used.

\subsection{Negative polynomial factor}\label{proof-D-negative-polynomial-factor}

Write \(z=w/g(u)\), where \(g(u)^5=1+u^5+u^{13}\) and \(g(0)=1\). Then \(u=z^5,\ w=zg(z^5)\). In the universal algebra \(16N=0\) and \(N\) is nilpotent. At \(x\) the increment \(U-1\) has an ordinary finite negative Laurent tail. Indeed \((1-2\rho^4)(U-1)\) has pole order at most \(40\) and one may multiply its increment coefficients by \(1+2\rho^4+4\rho^8+8\rho^{12}\). As \(\rho^4\) has pole order \(36\), the bound \(H=160\) suffices. Equivalently this calculation takes place modulo \(16\) and lifts uniquely on the augmented coefficients.

There is a unique factorization \[
 U=P(z^{-1})R(z),\qquad P(t)\in1+tN[t],\qquad
 R(z)\in1+N[[z]].
\] For existence, start with the factorization modulo \(N\) and correct the two factors at each step \(N^i/N^{i+1}\) by the strictly negative and the nonnegative parts of the multiplicative error. The finite nilpotency index terminates this procedure. The two subgroups intersect only in \(1\). Uniqueness and \(U^2=1\) imply \(P^2=R^2=1\). Multiplication by the regular inverse \(R^{-1}\) shows \(\deg P\le H\).

For later use we spell out why the following Laurent computations give uniqueness over \textbf{every} test algebra. First take the representing algebra of all the independent labels in a proposed word system, and then its quotient by the indicated bounds and word equations. This is a finite augmented algebra with augmentation ideal killed by a single power of two, by the single-label finiteness theorem and finite tensor products. Thus every increment in this algebra may be checked in a bounded precision where each moving denominator is a monomial times a unit in the Laurent ring. The punctured expansion and the corresponding principal-part test agree on the increment module. The free base summand consists of the constant solution. Necessity of the Laurent tests is first applied to this universal quotient, and their identities are then mapped to every test ring. Conversely one checks the constructed universal solution over \(A\) and pulls it back to any test ring. In particular one never cancels a moving equation on an unrestricted \(B[[z]]\) for an arbitrary test algebra \(B\).

Suppose \(V(t)\) is a polynomial root label of degree at most \(H\) with constant term \(1\), and at a branch above \(x\) the function \(t\) has expansion \(z^{-1}+O(z^J)\) with \(J>2H\). Replacing \(t\) by \(z^{-1}\) in \(UV(t)\) does not affect its negative rows. Regularity implies \(P(z^{-1})V(z^{-1})\) is regular, by the regular unit \(R\). This polynomial in \(z^{-1}\) must be the constant \(1\). Hence \(V=P\). Conversely \(P\) works.

\subsection{The precision needed for the sevenfold local product}\label{proof-D-the-precision-needed-for-the-sevenfold-local-product}

Put \(Q=A/A[4]\) and \(\widehat Q=A/A[2]\). Both retain the augmentation. The increment ideal of \(Q\) is killed by \(4\), that of \(\widehat Q\) by \(8\). The kernel of \(\widehat Q\to Q\) is killed by \(2\). In both rings \(dU=0\), because \(2dU=0\) integrally and the coefficient modules of functions and differentials off the relative poles are flat over \(\mathbf Z_2\). These calculations can all be made on the affine complement of the indicated poles, with Laurent checks in the completed charts.

The inherited exact layer theorem gives \[
 Q/2Q=J_2(A)=k\langle \alpha_0,\beta_0\rangle,\qquad
 U|_{J_2}=1+\alpha_0 T^4+\beta_0 T^8,\qquad
 U|_{J_3}=1+dT^8.
\] Here \(k=\mathbf F_2\) and \(\alpha_0,\beta_0\) are the \(T,T^2\) coordinates, respectively. The space \(2N_Q\) is one-dimensional over \(k\), generated by \(2\beta\) for any lift of \(\beta_0\). Also \(2\alpha=0\) for any lift of \(\alpha_0\). This follows by multiplying the claimed relations by \(4\) in \(A\) and using \(8N\simeq\mathfrak m_{J_3}\). Choose \(\alpha,\beta\) as the actual negative Laurent coefficients of \(U-1\) at orders \(20,40\).

In \(Q\) there is no polar term at \(\ell\), by \(2c_\ell=0\). The geometric-series argument puts \(U-1\) in the fixed bound \(2L\Delta\) at \(x\). Thus \[
 U_Q=1+\alpha T^4+\beta T^8+2\beta K,\qquad
 K\in H^0(C_k,2L\Delta-y).
\] This expansion follows from the fixed free basis of \cite[Appendix R, (R.13)]{LLMulti} and \(2N_Q=k(2\beta)\). The actual bound on \((1-2\rho^4)U_Q\) at \(x\) gives \[
 K=\rho^4T^8+K_0,\qquad K_0\in H^0(C_k,L\Delta-y).
\] Indeed the only nonconstant term contributing to the moving tail is \(2\beta\rho^4T^8\), and \(\rho^4T^8\) is regular away from \(x\) and vanishes at \(y\). The equation \(dU_Q=0\) gives \(dK_0=0\), hence \(K_0=F^2\) for \(F\in H^0(C_k,4\Delta-y)\), by the square criterion for the function field of a smooth curve over a perfect field.

There is a necessary additional check at the next precision. Lift \(\alpha,\beta\) to \(\widehat\alpha,\widehat\beta\) in \(\widehat Q\), and \(F\) to an integral function \(\widehat F\) in the fixed bound. Since \(2\alpha=0\), we have \(4\widehat\alpha=0\). On the affine complement write \[
 U_{\widehat Q}=1+\widehat\alpha T^4+\widehat\beta T^8
      +2\widehat\beta(\rho^4T^8+\widehat F^{\,2})+Z.
\] All coefficients of \(Z\) belong to the kernel of \(\widehat Q\to Q\). Differentiation gives \[
               dZ=-4\widehat\beta\,F\,dF.
\] The term from \(\rho^4T^8\) vanishes since \(8\widehat\beta=0\). The vector \(4\widehat\beta\) belongs to this kernel and is nonzero, since \(8\beta\) for a representative in \(A\) is nonzero by \(J_3\). Applying a binary linear functional of value \(1\) on this vector shows \(F\,dF\) is exact in \(k(C)\). If \(F\) were nonsquare, \(1,F\) would be a basis of \(k(C)\) over \(k(C)^2\) and every exact form would have the form \(b^2dF\). This excludes \(F\,dF\). Therefore \(F\) is square, and \(K_0\) is a fourth power from \(H^0(C_k,2\Delta-y)\), a linear combination of \(T^4,T^8\). Its contribution is absorbed by the chosen \(\alpha,\beta\). The negative part of \(\rho^4T^8=z^{-76}g(z^5)^4\) over \(k\) is exactly \(z^{-76}\), because \(g(z^5)-1\) starts at order \(25\).

The equation \(U_Q^2=1\) gives \(\alpha^2=-2\beta,\ \beta^2=0,\ 2\alpha\beta=0\). For the last relation use \(2\alpha=0\), and for terms with \(2\beta K\) use \(4N_Q=0\). The regular tail of \(2\beta\rho^4T^8\) therefore has zero product with the other increments, and the polynomial factor is exactly \[
                   P_Q(t)=1+\alpha t^{20}+\beta t^{40}+2\beta t^{76}.
\]

Let \(\zeta\) be a primitive seventh root of unity in the unramified cubic extension. The product \(\prod_{i=0}^6 P_Q(\zeta^i t)\) is invariant under \(t\mapsto\zeta t\), hence only exponents divisible by seven can occur, since \(\zeta^j-1\) is a unit for the others. The only possible positive exponents from the displayed polynomial are \(20,40,60,76\). None is divisible by seven. Consequently \[
                   \prod_{i=0}^6 P_Q(\zeta^i t)=1.                 \tag{A}
\] On the other hand, in \(J_1(A)\) modulo the square of its augmentation ideal, the six basis roots \[
                  T,\ T^2,\ T^3,\ T\rho,\ T^4,\ T^2\rho
\] have pole orders \(5,10,15,14,20,19\) at \(x\), and the negative parts of their squares in \(z\) are just their leading monomials. Thus \[
          \prod_{i=0}^6 P(\zeta^i t)
                   \equiv 1+a_{1,T\rho}t^{28}
                \pmod{\mathfrak m_S^2}\quad\hbox{over }S.         \tag{B}
\] Only the exponent \(28\) survives the sum over the seven rotations in the linear part. Formula (A) is an integral precision statement. Formula (B) alone would not suffice for the next gate.

\subsection{Realizing all seven arguments on one curve}\label{proof-D-realizing-all-seven-arguments-on-one-curve}

We give the construction in detail because replacing the seven labels by seven independent points of a polynomial root functor would not preserve the problem.

Start on the original curve \(X_0\), with its chosen split branches above \(x,b,\ell,y\). Denote these by \(x_*,b_*,p_*,y_*\), respectively. The point \(p_*\) is finite étale of degree three, with parameter \(\nu=u-\widehat{u(\ell)}\) and residue field \(\mathbf F_8\). At the other two marked finite points retain the parameters \(z,u-1\). At each step below the branches stay unramified at these four chosen points and retain those parameters. The basepoint is the designated branch above \(y_*\).

Fix the precision \(J=20H\), and a power of two \(d>H\), for instance \(d=256\). At step \(i=0,\ldots,6\) introduce a new global function \(t_i\) on a new curve above the preceding one. Let \(B\) be one sufficiently high degree closed point of the preceding special fibre, lifted to a finite étale horizontal point, outside all prescribed supports. Choose \(f\in H^0(\mathcal O(B))\) and take the projective hypersurface \[
                v^d+v=f,\qquad t_i=v^{-1}-1 .
\] In the product of the preceding curve with \(\mathbf P^1\) this has bidegree \((B,d)\). Require \(f(y_*)=2\), \(f(b_*)=0\) and prescribe, to order \(J+3\), the jets of \(f\) at \(x_*,p_*\) as \(v_0^d+v_0\), using respectively \[
                    v_0=\frac{z}{1+z},\qquad
                    v_0=\frac{\nu}{\zeta^i+\nu}.
\] These are integral jets on the designated base points, including the degree-three point. In particular the latter is a prescription over the base, in the finite étale residue algebra, and does not require a scalar extension of the curve. The derivative in \(v\) reduces to \(1\) away from poles. Take the branch \(v=1\) at \(y_*\), \(v=0\) at \(b_*,x_*,p_*\). Hensel lifting gives \[
 t_i(y_*)=0,\qquad
 t_i=z^{-1}+O(z^J)\text{ at }x_*,
 \qquad t_i=\zeta^i/\nu+O(\nu^J)\text{ at }p_* .                 \tag{C}
\] The restrictions at \(x_*,p_*\) mean the branches with constant term zero. The parameters on the lower curve still serve as parameters on these branches.

Here and below, preceding base points denote their chosen lifts. To choose \(B\), let \(g\) be the current genus and \(c\) the total length over the base of the prescribed jets (here \(4(J+3)+2\) suffices). It suffices that its degree \(b_0\) exceed \(2g+c\) and the degrees of all previous label bounds to be preserved. Riemann--Roch and reduction modulo two give surjectivity onto the prescribed jet space over \(\mathbf Z_2\). On the special fibre the space of solutions has positive affine dimension, and a constant section is excluded already by the prescribed first jet at \(x_*\). Thus the single allowable simple pole is present, with a unit leading coefficient. A point of arbitrarily high degree exists by the finite map through the original \(u\)-line, taking a point over a sufficiently large irreducible place. One may enlarge the degree threshold to exceed the sum of the degrees of the excluded supports. A closed point of the smooth special fibre lifts over the corresponding unramified extension by smoothness, and the conjugates give the required horizontal point.

This cover is finite flat of degree \(d\). At \(B\), take a parameter \(s\) and \(a=1/v\). The equation is \[
                   s(1+a^{d-1})=(sf)a^d .
\] The local chart is smooth on the special fibre by the derivative in \(s\) at \(s=a=0\), and local Eisenstein gives geometric integrality in both fibres. The remaining chart is smooth on the special fibre by the derivative in \(v\). The cover is proper and flat, hence smooth throughout by the closedness of the nonsmooth locus and properness. The same two charts give finite flatness, or one can use the degree-\(d\) relative hypersurface description, which cuts a nonzero degree-\(d\) form on each \(\mathbf P^1\) fibre.

Two exact section statements are essential.

\begin{itemize}
\tightlist
\item
  The projection \(\pi\) has \(\pi_*\mathcal O=\mathcal O\oplus \mathcal O(-B)^{d-1}\) as a module, with the first summand pulled back from the lower curve. For example the hypersurface sequence gives the quotient \(\mathcal O(-B)^{d-1}\) by the first summand, and this extension splits since \(H^1(B)=0\). Equivalently one can use the basis \(1,v,\ldots,v^{d-1}\) off \(B\) and the local chart above. Twisting by a previous bound of degree \(<b_0\) gives negative degree in the additional summands on the special fibre. A free two-term cohomology complex has split injective first differential there and over \(\mathbf Z_2\), hence the additional summands have no sections after any base change. The old spaces and their marked functions are unchanged.
\item
  If \(0\le h\le H\), then for \textbf{every} test algebra the sections of \(h(t_i)_\infty\) have basis \(1,t_i,\ldots,t_i^h\). To see this, tensor the hypersurface sequence by the pullback of \(\mathcal O_{\mathbf P^1}(h)\). Its kernel on the product is \(\mathcal O(-B)\boxtimes\mathcal O_{\mathbf P^1}(h-d)\). The two factors have no \(H^0\) after any base change and their remaining cohomology is free over the base before base change. The product complex therefore has no \(H^0,H^1\) after base change. This proves the assertion by restriction, using that the lower curve has only constants after base change. The pole divisor of \(t_i\) is the pullback of a point of \(\mathbf P^1\), so this is exactly the indicated section space.
\end{itemize}

At every later step choose the new \(B\) large enough also for these new label bounds. In particular the old short space, all original basic spaces, all finitely many types of \cite{LLMulti} gate spaces, and all earlier polynomial spaces are unchanged on the final curve. Equality of actual roots is reflected by faithful flatness. Use the prescribed new branch of \(x_*\) to impose on the label \[
 V_i\text{ of bound }H(t_i)_\infty
 \quad\hbox{the condition}\quad U V_i\text{ regular at }x_* .
\] At this branch remove the local summands of the two original pole divisors, keeping the sum elsewhere. Horizontal divisors supported on distinct special closed points separate over the henselian base, so this is an actual effective divisor. The branch meets \(H(t_i)_\infty\) with multiplicity \(H\). The principal-factor argument and (C) prove that the unique solution over each point of the basic functor is \(V_i=P(t_i)\). In particular the polynomial coefficients in all seven labels come from the \textbf{same} basic point.

Let \(W=V_0\cdots V_6\), with the sum of the seven bounds. Put \(D=7H\). At the chosen branch of \(p_*\) the pole order of \(W\) is at most \(D\). By (C), the complete negative rows there agree with \(\prod_i P(\zeta^i/\nu)\). Indeed replacing one argument in a degree-\(H\) polynomial changes its value by a term of order at least \(J-H+1\), and the remaining six factors have pole order at most \(6H\). Equations (A),(B) thus give \[
 4[\nu^{-l}]W=0\quad(1\le l\le D),\qquad
 [W-1]_{S,\mathrm{lin},\mathrm{polar}}=a_{1,T\rho}\nu^{-28}.
                                                                    \tag{D}
\] The first equality is in the integral augmented module tensored with the unramified cubic coefficient ring. At any other branch the word \(W\) is given its ordinary sum bound. No condition at those branches is inferred from (D).

\subsection{A trace inverse with a degree-three input}\label{proof-D-a-trace-inverse-with-a-degree-three-input}

One final auxiliary double cover of the last curve supplies the following data, without changing the earlier label spaces. We give the adjustment of \cite[Appendix R]{LLMulti} §8 for the nonrational test point. On the new curve write \(p_+,b_+\) for the chosen split branches above \(p_*,b_*\), \(G\) for its genus. There is an effective divisor \(F_*\) disjoint from these branches and the basepoint such that \[
            E_0=F_*+D p_+ +b_+,\qquad \deg E_0=G,\qquad
       h^0(\overline E_0)=1,\quad h^1(\overline E_0)=0 .
\] For every \(H'\ge D+1\) the normalized sections in the bound \(F_*+H'p_++b_+\) consequently have free coordinates the principal rows \(D+1,\ldots,H'\) at \(p_+\), with the three coefficient components at each row. The inverse respects largest pole orders. On the special fibre a vector supported on just the first row, with coefficient \(a\in\mathbf F_8\), has simple-pole reading \(\operatorname{Tr}_{\mathbf F_8/k}(a)\) at \(b_+\).

Here is the construction. On the preceding special curve of genus \(g\), choose a rational differential \(\omega\) regular and nonzero at \(p_*,b_*\), by approximation. Put \(K=(\omega)\) and \(V=H^0(K)\) in rational-function notation. As in \cite[Appendix R]{LLMulti} choose a high-degree point \(P_0\), of degree \(>4g-4\), and a rational function \(p_0\) such that \[
          L_0=\operatorname{div}(p_0)+P_0+Dp_*-K
\] is reduced effective, disjoint from the prescribed points and \(P_0\), with \(p_0\) having a genuine simple pole at \(P_0\). Require the leading coefficient of \(p_0\) at \(p_*\) in degree \(-D\) to be \((\omega/d\nu)(p_*)\), and \(p_0(b_*)=(\omega/d(u-1))(b_*)\). These are nonzero fibre prescriptions in the indicated line bundle.

For clarity the finite choice follows the same elementary sieve as in \cite[Appendix R]{LLMulti}. If \(m\) is the degree of the map of the preceding curve to the original \(u\)-line, there are at most \(m(2^a+1)\) degree-\(a\) closed points. Fix nonzero fibre prescriptions at the excluded points and all points of degree at most \(a_0\), taking \(a_0\) so that \(2m\sum_{a>a_0}2^{-a}<1/8\). Write \(c\) for the total length of these prescriptions and \(l=\deg P_0+3D-(2g-2)\). When \(l-c>2g-2\), the affine space has dimension \(l-c-g+1\). The chance of a double zero at an unspecified point of degree \(a\) is \(2^{-2a}\) if \(l-c-2a>2g-2\). In the complementary range it is at most \(2^{-2a+c+g}\) for \(2a\le l\), by \(h^0(E)\le\deg E+1\) in nonnegative degree. For \(2a>l\) it is zero. The latter total is bounded by \(2m\,2^{c+g}\sum_{2a\ge l-c-2g+2}2^{-a}\), arbitrarily small as \(\deg P_0\) increases. Vanishing at \(P_0\) has probability at most \(2^{h^0(Dp_*-K)-l+c+g-1}\). Taking both latter bounds below \(1/8\) suffices. Large points can again be chosen above irreducibles of sufficiently high degree.

Choose a binary linear functional \(\Lambda\) on \(H^0(2K)\) for which \((v,v')\mapsto\Lambda(vv')\) on \(V\) is nondegenerate. Choose a basis of \(V\) with distinct orders at a rational point, in increasing pole-order convention. At each stage its last square has unique maximal pole order among the products so far, and the previous nonzero principal minor allows its value to be chosen to keep the new determinant nonzero. The evaluation \(h\mapsto\operatorname{res}_{P_0}(p_0 h\omega)\) is injective on \(H^0(2K)\), since \(\deg P_0>4g-4\) and \(p_0\) has a simple pole there. Thus there exists \(v^*\in k(P_0)\) such that this residue followed by the trace with weight \(v^*\) equals \(\Lambda\).

Let \(\mathcal B\) consist of \(L_0\) and one sufficiently large additional closed point, chosen away from all designated data. As in \cite[Appendix R]{LLMulti}, use the double cover \(z'^2+z'=\widehat f_*\) with simple poles at \(\mathcal B\), with reduction vanishing to order at least \(D+2\) at \(p_*\), and vanishing at \(x_*,b_*,y_*\), with value \((v^*)^2+v^*\) at \(P_0\). These prescriptions and nonzero simple principal parts at \(L_0\) are interpolated by Riemann--Roch with the additional point, requiring a genuine pole there by choosing its degree large enough. More explicitly, if the total length of these data is \(c_*\), one can take the additional degree \(>c_*+2g+\deg L_0\) and larger than the maximum degree of all earlier bounds, and lift the section on the étale horizontal support as in \cite[Appendix R]{LLMulti}. The simple-pole chart \(s z'\) gives the smooth geometrically integral model. The projection has module \(\mathcal O\oplus\mathcal O(-\mathcal B)\), preserving all earlier spaces over arbitrary test algebras. All four specified branches split. Write \(P_0^+\) for the branch other than \(z'=v^*\), and choose \(p_+,b_+\) other than the branches \(z'=0\) over the corresponding points of the special curve. Use any designated basepoint over \(y_*\). Put \[
                       F_*=P_0^+ + R_{\mathcal B-L_0},
\] where \(R\) is the sum of the indicated ramification points taken once. Its degree is \(G-1-3D\), with \(G=2g-1+\deg\mathcal B\).

Indeed on the special fibre a section of the low bound has the form \(A'+z'B'\). The two-branch sum at the split points and the local ramified basis give \[
          B'\in H^0(P_0+Dp_*+b_*-L_0)=p_0 H^0(K+b_*)=p_0 V .
\] At \(p_*,b_*\), \(z'B'\) is regular on the prohibited branch by the imposed vanishing, hence \(A'\) is regular there. The only possible remaining pole of \(A'\) is a simple one at \(P_0\), with principal part \(-v^*\) times that of \(B'\). For \(B'=p_0 v_0\), the residue theorem applied to \(A'v'\omega\) for every \(v'\in V\) gives \(\Lambda(v_0 v')=0\). Therefore \(B'=0\) and \(A'\) is constant. Degree and Riemann--Roch give the asserted vanishing of \(H^1\). For an additional single row at \(p_+\) we have \(B'=p_0 v_0\) with \(v_0\in H^0(K+b_*+p_*)\). The two-branch sum and the prescribed leading coefficients identify the residues of \(v_0\omega\) at \(p_*,b_*\) with the input \(a\) and the output reading. The residue theorem gives precisely the claimed trace. The low bound and its enlargements have free section spaces commuting with all base changes by the two-term cohomology argument in \cite[Appendix R]{LLMulti}.

\subsection{A local moving-bound gate and all remaining rows}\label{proof-D-a-local-moving-bound-gate-and-all-remaining-rows}

In the notation of (D), put \(s=6,\ d_*=D+1,\ e_*=D+1-28,\ H_*=e_*+(s+1)D\). Take a private root label \(Y\) with bound \(F_*+H_*p_++b_+\). Require the word \(W Y\) to have, at \(p_+\), the local horizontal bound \[
            \nu^{D}-2\nu^{D-e_*}=\nu^{D}(1-2\nu^{-e_*}).
\] Everywhere else take the sum of bounds. This is an actual effective local Cartier divisor of degree \(3D\) over the base, since the completed quotient is free on \(1,\ldots,\nu^{D-1}\) over the unramified cubic ring. As in \cite[Appendix R]{LLMulti}, (R.12), it algebraizes on an affine neighbourhood. To see surjectivity from that affine ring to the finite completed quotient it suffices by Nakayama to check modulo two, where this is the ordinary length-\(D\) thickening of the closed point. The finite image is closed on the proper separated curve; completion checks the Cartier property.

For a normalized increment \(\Delta=Y-1\), write \(\mathcal L\) for the integral operation of taking rows \(d_*,\ldots,H_*\) at \(p_+\) followed by the principal-part inverse of §5. The selected equations for \(\Delta\) are linear, with matrix reducing at the closed augmentation point to the identity. The matrix is invertible over \(A\). By (D), \[
                   V_0=\mathcal L\big(2\nu^{-e_*}(W-1)\big)
\] has all coefficients in \(E\); only negative coefficients of \(W-1\) can contribute, since \(e_*<d_*\). For increments with coefficients in \(E\), the operation \[
                   \mathcal T(\Delta)=\mathcal L((W-1)\Delta)
\] depends only on \(W|_S-1\), as \(2E=0\) and \(A[2]E=0\). Each application inserts at least one augmentation factor from \(S\), so \(\mathcal T^{s+1}=0\) on these increments. The unique solution of the selected equations is \[
                   \Delta=\sum_{j=0}^{s}(-\mathcal T)^j V_0 .
\] Indeed the desired high rows are those of \((1-2\nu^{-e_*})W(1+\Delta)\). The terms with \(2\Delta\) vanish, the contribution from \(W\) itself has order at most \(D\), and the remaining equations are \((1+\mathcal T)\Delta=V_0\). In particular \(\Delta\) has coefficients in \(E\), so \(2\Delta=\Delta^2=0\), verifying \(Y^2=1\).

The initial term \(V_0\) has pole order at most \(e_*+D\). Each multiplication by \(W-1\) adds at most \(D\), and the inverse does not increase the largest selected order. In the final multiplication by \(W-1\), the term with \(s+1\) augmentation factors vanishes \textbf{before} taking rows, because \(\mathfrak m_S^{s+1}=0\). Thus every nonzero term has pole order at most \(e_*+(s+1)D=H_*\). All unselected higher rows vanish. If one works in a tensor product of basic labels, the same bound uses only the six coordinates of the chosen factor, since the operator depends only on that label.

Let \(e\) be the simple coefficient of \(Y-1\) at \(b_+\). It belongs to \(E\). Apply \(\operatorname{in}_1\) and then cotangent projection to the inverse formula. Every term with at least one multiplier drops out. Formula (B) places the only surviving contribution in row \(d_*\), with coefficient \(a_{1,T\rho}\). Section 5 takes trace on this row, and \(\operatorname{Tr}_{\mathbf F_8/k}(1)=1\). Consequently \[
                      \operatorname{in}_1(e)
                         \equiv a_{1,T\rho}\pmod{\mathfrak m_S^2}.
\] Transfer this coefficient to the pulled-back original short root \(1+tG_1\) by requiring its product with \(Y\) to be regular at the chosen \(b_+\) only. The leading coefficient of \(G_1\) is an odd scalar, the other corrections are in \(E\), and the unit simple row forces \(t=e\). The double row vanishes since \(E^2=0\). At all other branches use the sum bound. The original multiplication gates, pulled back to this same curve, now give \(Ae\) in addition to \(A(2X_1)\).

The construction first solves over the universal basic algebra. The inverse matrices remain units and all root and pole identities persist after arbitrary base change. The prescribed root words are single-valued labels with their indicated bounds. Conversely any solution over a test algebra has the unique polynomial labels of §2 and the unique selected rows just solved. Thus all private labels are uniquely determined by the original basic point. All branches and the final curve have been chosen once for the entire family.

\subsection{Resource bounds and conclusion}\label{proof-D-resource-bounds-and-conclusion}

One may take \(H=160,\ d=256,\ J=3200,\ D=1120,\ e_*=1093,\ H_*=8933\). The degrees of the old bounds are multiplied by \(2d^7\). If \(B_i\) has degree \(b_i\) at step \(i=0,\ldots,6\), the \(i\)-th polynomial label has final degree \(2H b_i d^{6-i}\) since \(t_i\) has degree \(b_i\) on its defining curve. Let \[
        B_W=2H\sum_{i=0}^{6} b_i d^{6-i},
       \qquad B_Y=G+3(H_*-D).
\] The protecting bounds in §§4--5 give finite recursive choices of the \(b_i\) and \(G\); the genus at a step with lower genus \(g\) is \(dg+(d-1)(b_i-1)\) by the displayed projection module. If \(B_{\rm old}\) is the maximum degree of the finitely many old bound types on \(X_0\), then \[
                    2d^7 B_{\rm old}+B_W+B_Y
\] bounds every original or additional label and named product in this construction. This includes \(UV_i\), \(WY\) and the final transfer word. A single seed can be made using seven polynomial labels and their seven testing products, one product \(W\), \(Y\) and \(WY\), one transfer label and its testing product, hence at most nineteen new labels. Any finite number of copies can be made by repetition. The same old switch and multiplication construction allows arbitrary finite sums with coefficients from the common \(S\). No sharpness of these geometric resource bounds is asserted.

The conclusion is an actual enlargement of the readable submodule in the first case beyond two layers. The proof does not by itself extract \(T^3\) or \(T^2\rho\), and it does not identify all of \(E\).

\section{Variation of integral lifts with fixed special presentations}\label{app:special}

\subsection{Statement}\label{proof-E-statement}

Let \(R=\mathbf Z_2, k=\mathbf F_2\), and let X be a pointed smooth proper R-curve with geometrically integral fibres. The basic normalized square-root labels on X have finite augmented coordinate algebra A with nilpotent augmentation ideal N killed by a power of two. Assume they generate the coordinate algebra, as in the inherited main family. Set

\[
  S_j=A/(2A+A[2^j]),\qquad E=2N\cap A[2],\qquad
  \operatorname{in}_1(e)=[e/2]_1\quad(e\in E).
\]

The last map is well defined, has kernel \(E\cap4N\), and is A-linear through the quotient action on \(S_1\).

Consider two presentations with the same pointed curve, same basic labels, same finite list of labels, and same multiplicative word equalities. Corresponding pole bounds must have the same special divisor. Their integral lifts may differ arbitrarily. In each presentation, forgetting all additional labels is assumed to be an isomorphism to the basic functor on every test R-algebra. Thus we require existence and uniqueness at the level of functors.

Write \(W_i,W'_i\) for corresponding normalized universal labels viewed meromorphically on the same curve with coefficients in A. Let K be the ideal generated by the coefficients of the differences of any specified subset of these labels, measured in a common large free pole space whose embedding by base-point jets splits. For common short outputs with unit principal coefficient this is exactly the matching ideal generated by their reported coefficient differences.

On the basic labels over \(S_2\), take square roots on the function argument alone, keeping the test coefficients fixed. Multiply two independent copies of this new family over \(B=S_2\otimes_k S_2\). Suppose the resulting basic point factors through \(S_1\), and denote the associated homomorphism by

\[
             \gamma:S_1\longrightarrow S_2\otimes_k S_2 .
\]

This factorization holds for every main-label family of \cite{LLMulti} and for independent accompanying fixed labels, as proved in §4 below.

\textbf{Theorem.} Under these hypotheses,

\[
           K\subset E,\qquad \operatorname{in}_1(K)\subseteq\ker\gamma .
\]

The conclusion also holds for a joint of any nonempty number of such presentations. Each pair may use a different integral lift of every auxiliary divisor. The special fibre and equations remain fixed throughout the comparisons.

This is an obstruction on a specified geometric parameter space. It does not by itself prevent switching between presentations whose special divisors or lists of words differ.

\subsection{Two elementary lemmas}\label{proof-E-two-elementary-lemmas}

\textbf{Lemma 1.} On each label of either arm, reduction to \(S_2\) gives a section with coefficients that are fourth powers of rational functions on \(X_k\), with those functions having poles bounded by the special divisor divided by four and rounded down.

\textbf{Proof.} A normalized label lies in a one-label functor. Its universal coordinate algebra maps to A by restriction and hence gives a map on \(J_2\). The one-label moving-bound upper theorem in the inherited source 2701.00005v1, used also in \cite[Appendix R]{LLMulti}, §5, gives this description. The inverse of Frobenius on the square subfield of the special function field is well defined since k is perfect. Extend it by the identity on the k-algebra of coefficients. This operation respects all sums, products and word equalities. The pole assertion follows one point at a time, in coordinates over k or after an unramified residue-field extension. \ensuremath{\square}

\textbf{Lemma 2.} The corresponding labels agree modulo two, and every coefficient of \(W_i'-W_i\) in a common large normalized pole space belongs to E.

\textbf{Proof.} Over the special test algebra \(A/2\), the two lists of equations are identical since all special divisors and word equations coincide. The common basic point admits exactly one extension. Enlarge the two bounds simultaneously to a nonspecial bound H free under arbitrary base change. Jets of length \(\deg H+1\) at the base point give an injective map after reduction, since a nonzero section with that many zeros cannot have poles of degree at most \(\deg H\). Over R this is a split injection. At the base point write \(W_i'=W_i+2\eta\) with zero constant term in \(\eta\). The equality of the squares gives

\[
               4\eta(W_i+\eta)=0 .
\]

The second factor is a unit in the power series ring. Thus \(2(W_i'-W_i)=0\) there and hence on the whole common pole space by the splitting. All differences have augmentation zero, and equality modulo two gives their evenness in N. \ensuremath{\square}

\subsection{Local rows and the global comparison}\label{proof-E-local-rows-and-the-global-comparison}

The reductions of \(W_i,W'_i\) to \(S_2\) coincide by Lemma 2. Let \(\mathcal W_i\) be the product of two independent coefficientwise function-square-root copies of this common label over B. Lemma 1 implies that these functions form a solution of the common special presentation, including all private labels. Each factor has at most half the special pole order and the product fits the original special bound. The basic part of the solution is the one defining \(\gamma\). By uniqueness, \(\mathcal W_i\) is also the specialization of \(W_i\) via \(A\to S_1\to B\).

At any special point in the finite union of supports, pass to its unramified residue lift and use a parameter t. Let \(d\ge0\) be the common special multiplicity for the given label. Scale the two local defining equations by units so that

\[
      \Phi\equiv\Phi'\equiv t^d\pmod2,
      \qquad \Phi'-\Phi=2Q,\qquad Q\in R'[[t]],
\]

where \(R'/R\) is unramified. Write \(\Delta W=W'_i-W_i\). Its Laurent coefficients are in E after scalar extension. To see this, expand the common large pole basis of Lemma 2. For moving denominators take the Laurent expansions of increments at a precision that kills N. They then have finite negative tails, since an equation congruent to a power of t is invertible in the Laurent ring at every finite precision. The normalized increments have coefficients in N, which is unchanged on passing to any such precision because A splits as \(R\oplus N\). Thus the following coefficient identities are exact. Subtracting the two regular products \(\Phi'W'_i\) and \(\Phi W_i\) gives

\[
   [t^a]\big(\Phi'\Delta W +2Q(W_i-1)\big)=0 \qquad(a<0).
\]

The summand \(2Q\) removed on the left has no negative exponents. The first term belongs coefficientwise to E, so every negative coefficient of \(2Q(W_i-1)\) is killed by two. Consequently every negative coefficient of \(\overline Q(W_i|_{S_2}-1)\) vanishes, by the definition of \(S_2\). If \(\overline Q=0\), the next assertion is automatic. Otherwise set \(a_0=\operatorname{ord}_t\overline Q\ge0\). The special label \(W_i|_{S_2}\) has pole order at most \(a_0\), as multiplication by the unit part of \(\overline Q\) does not change the pole order. Each of its two function-square-root copies therefore has pole order at most \(\lfloor a_0/2\rfloor\). It follows that

\[
        \overline Q(\mathcal W_i-1)\text{ has no negative coefficient}.
\]

This argument checks every negative coefficient at once and remains valid when the coefficient algebra is nonreduced. Indeed one may expand the function coefficients in a k-basis of the test algebra, and pole order is measured by the most negative nonzero row, without division by that row's coefficient. The unramified extension used for expansions is faithfully flat, and the operation on functions is taken on the original k-function field before expansion, so no ambiguity about residue-field Frobenius occurs.

On the common meromorphic locus apply the A-linear map

\[
        \lambda=\gamma\circ\operatorname{in}_1:E\longrightarrow B
\]

to the coefficients of \(\Delta W\), and call the resulting function \(Z_i\). Its formation is compatible with transition to a larger pole space and its expansions. In particular the local equation, after applying \(\lambda\) to each negative coefficient, becomes

\[
          [t^a]\big(t^d Z_i + \overline Q(\mathcal W_i-1)\big)=0
          \qquad(a<0).
\]

This uses \(\operatorname{in}_1(2z)=[z]_1\) for the particular residual coefficients that lie in E. The second term has no negative rows. Thus \(Z_i\) has the required special bound at every point, and it vanishes at the base point.

For any word, expand the difference of its two evaluations. All terms with two or more differences vanish because \(E^2=0\). Applying \(\lambda\) to each remaining term gives exactly the linearization of the word at \((\mathcal W_i)_i\) with increments \((Z_i)_i\). Hence

\[
                (\mathcal W_i+\epsilon Z_i)_i,
                \qquad \epsilon^2=0,
\]

is a solution over \(B[\epsilon]/(\epsilon^2)\) of the special presentation. Normalization and the square equations hold, since the base has characteristic two. Its basic labels have zero increments. The unchanged solution \((\mathcal W_i)_i\) over the same test algebra has the same basic labels. Uniqueness implies \(Z_i=0\) for every label. The split jet injection then says that \(\lambda\) kills the coefficients of every difference. A-linearity gives the ideal assertion. A sum of pairwise difference ideals satisfies the same restriction, proving the assertion for an arbitrary finite joint. \ensuremath{\square}

\subsection{The inherited main family}\label{proof-E-the-inherited-main-family}

For each basic label write the positive-layer coordinates of the actual original main family as \(a_{1,f}\), \(a_{2,g}\), indexed by \(G_1,G_2\). Use the convention that coordinates outside their index set are zero. Since \(G_2\subset G_1\) and products of two members of \(G_2\) are individual members of \(G_1\), the homomorphism is explicit,

\[
 \gamma(a_{1,f})=a_{2,f}\otimes1+1\otimes a_{2,f}
              +\sum_{g,h\in G_2,\ gh=f}a_{2,g}\otimes a_{2,h}.
\]

There is no wrapping of a w-exponent here. Both roots have exponent less than half of M, their total denominator exponent is at most q, and positivity of the order at the base point is preserved under multiplication. The formula follows by multiplying the two roots of the special function argument. Every image is augmented in a truncated commutative k-algebra and has square zero. Since \(S_1\) has freely truncated variables, the displayed formula defines a homomorphism and verifies the factorization by checking the actual basic labels. Independent main labels or fixed labels are handled one at a time. For a fixed label with zero second layer of its augmentation, both copies are trivial and its first-layer variables go to zero. For the remaining fixed labels the same product argument uses their full rounded root bases.

If \(x\in\ker\gamma\), its coefficient of \(a_{1,g}\) vanishes for every \(g\in G_2\). Indeed apply augmentation to the second tensor factor. This kills all coefficients of monomials supported wholly on \(G_2\). For \(f=gh\) with \(g,h\in G_2\), inspect the coefficient of \(a_{2,g}\otimes a_{2,h}\). The only possible quadratic correction from the singleton images is the coefficient of \(a_{1,g}a_{1,h}\) when the indices are distinct, already zero. Hence every such product coefficient also vanishes.

In the main family \(T=u^{-1}\) belongs to \(G_2\) for all \(r\ge2\). Its first-layer coefficient is killed by transition, and the original principal trace has this linear term after division by two. It cannot be switched to zero by varying only integral lifts at fixed special divisors with the unchanged basic algebra. The binary switches used to realize the full \cite{LLMulti} module change special divisors. The earlier bound-only switches in \cite[Appendix R]{LLMulti}, §9 bind short labels to augmentation multiples and use a larger basic algebra. Neither contradicts this theorem. At \(r\ge3\) the product \(T^3=T\cdot T^2\) is another prohibited linear term. It belongs to \(G_1\), is killed by transition, and need not be a singleton in \(G_2\).

The theorem controls differences between arms. A fixed nonzero reading common to all arms is unrestricted by it.

\subsection{Higher congruences}\label{proof-E-higher-congruences}

Suppose the corresponding divisors agree over \(R/2^j\) for some \(j\ge1\), while the equations and the basic labels agree as before. Then the two solutions coincide modulo \(2^j\) by uniqueness. Set \(E_j=2^jN\cap A[2]\). Write the difference of their local equations as \(2^j Q\) using unit rescaling over the completed local ring. The proof above applies to \(E_j\), with \(\operatorname{in}_j(e)=[e/2^j]_j\), with the first-layer homomorphism replaced by the analogous map

\[
              \gamma_j:S_j\longrightarrow S_{j+1}\otimes_k S_{j+1}.
\]

Indeed the local residual is now \(2^j Q(W_i-1)\), whose double vanishes on every negative row. This detects exactly \(S_{j+1}\). Function-square-root and multiplication of two copies recovers the correct basic point at level j. The A-action on \(E_j\) factors through \(S_j\), and the same split-jet and dual-number argument applies. Thus \(K\subset E_j\) and \(\operatorname{in}_j(K)\subseteq\ker\gamma_j\) whenever the indicated homomorphism exists.

For the inherited main families it exists for all j. A product of two good roots of layer \(j+1\) has twice the permitted denominator range of its factors, within that of layer j, and its T-exponent is at least two. A singleton good root remains good. Independent fixed labels satisfy the same factorization with their own rounded bases.

\subsection{Explicit kernel at height three for one moving label}\label{proof-E-explicit-kernel-at-height-three-for-one-moving-label}

Use the notation of the geometric comparison theorem in this comparison theorem. Write \(S=J_1(A)=k\langle t,s,v,z,w,y\rangle\), in the order of the roots

\[
                T,\quad T^2,\quad T^3,\quad T\rho,\quad T^4,\quad T^2\rho .
\]

Here the six lower-case letters denote coefficient variables and do not denote a base point, parameter or curve coordinate. Write \(J_2=k\langle\alpha_0,\beta_0\rangle\), corresponding to \(T,T^2\). The transition sends only \(s,w\) to \(\alpha_0,\beta_0\), respectively. Let \(a,b\) denote the second-layer variables in the left copy, and \(a',b'\) those in the right. The comparison homomorphism of this appendix is

\[
 \gamma(t)=a+a',\quad \gamma(s)=b+b'+aa',\quad
 \gamma(v)=ab'+a'b,\quad \gamma(w)=bb',\quad
 \gamma(z)=\gamma(y)=0 .
\]

Its kernel and rank are exactly

\[
         \ker\gamma=(z,y,vw,sv+tw),\qquad \operatorname{rank}_k\gamma=9.
\]

Indeed the stated ideal is killed. Its quotient is spanned by \(1,t,s,v,w,ts,tv,tw,sw\) since all degree-three monomials vanish. Their images are independent. The least-degree parts of the images of \(t,s\) are independent in degree one. The images of \(v,w,ts\) have independent degree-two parts, since \(ts\) includes the additional terms \(ab+a'b'\). The images of \(tv,tw\) are \(aa'(b+b')\) and \((a+a')bb'\). Finally \(sw\) maps to \(aa'bb'\).

\section{The sharp fixed-special cotangent restriction}\label{app:sharp}

\subsection{Notation and the nonlinear obstruction}\label{proof-F-notation-and-the-nonlinear-obstruction}

The final local argument proves the cotangent restriction in Theorem~\ref{th:special}; the sevenfold construction attains its one-dimensional image.

Use the notation of the geometric comparison theorem in Appendix E. Write \(S=J_1(A)=k\langle t,s,v,z,w,y\rangle\), in the order of the roots

\[
                T,\quad T^2,\quad T^3,\quad T\rho,\quad T^4,\quad T^2\rho .
\]

Here the six lower-case letters denote coefficient variables and do not denote a base point, parameter or curve coordinate. Write \(J_2=k\langle\alpha_0,\beta_0\rangle\), corresponding to \(T,T^2\). The transition sends only \(s,w\) to \(\alpha_0,\beta_0\), respectively. Let \(a,b\) denote the second-layer variables in the left copy, and \(a',b'\) those in the right. The comparison homomorphism of Appendix E is

\[
 \gamma(t)=a+a',\quad \gamma(s)=b+b'+aa',\quad
 \gamma(v)=ab'+a'b,\quad \gamma(w)=bb',\quad
 \gamma(z)=\gamma(y)=0 .
\]

Its kernel and rank are exactly

\[
         \ker\gamma=(z,y,vw,sv+tw),\qquad \operatorname{rank}_k\gamma=9.
\]

Indeed the stated ideal is killed. Its quotient is spanned by \(1,t,s,v,w,ts,tv,tw,sw\) since all degree-three monomials vanish. Their images are independent. The least-degree parts of the images of \(t,s\) are independent in degree one. The images of \(v,w,ts\) have independent degree-two parts, since \(ts\) includes the additional terms \(ab+a'b'\). The images of \(tv,tw\) are \(aa'(b+b')\) and \((a+a')bb'\). Finally \(sw\) maps to \(aa'bb'\).

There is one further restriction on the cotangent image. For every pair of arms with identical special divisors, all word equalities fixed, and the same basic functor as in Appendix E, the leading ideal L of their integral matching kernel satisfies

\[
    \boxed{\quad L\subseteq\ker\gamma\cap\big((z)+\mathfrak m_S^2\big).
                 \quad}                                             \tag{F.1}
\]

In particular only the direction \(T\rho\) can occur as a nonzero cotangent class. This sharpens the nonlinear bound of Appendix E, which by itself would allow \(T^2\rho\) also. The space on the right of (F.1) has dimension 54. No assertion is made here that every element of that space is attained.

\subsection{A quadratic refinement of the divided square}\label{proof-F-a-quadratic-refinement-of-the-divided-square}

Put \(Q=A/A[4]\) and denote its augmentation ideal by M. By the precision computation in Appendix D §3 one has

\[
 M=k\alpha\oplus (\mathbf Z/4)\beta\oplus k\alpha\beta,\quad
 \alpha^2=-2\beta,\quad \beta^2=2\alpha=0,\quad
 2M^2=M^3=0.
\]

The additive decomposition follows because the three indicated reductions are independent in the augmentation of \(J_2\), and \(2M=k(2\beta)\ne0\). In the standard parameter \(u=\xi^5, w_{\rm curve}=\xi g(\xi^5)\) at the main pole the only negative terms of the universal increment in Q are

\[
               \alpha\xi^{-20}+\beta\xi^{-40}+2\beta\xi^{-76} .
\]

For any augmented element \(x\in A\), choose a half of \(x^2\), which is even by the freely truncated special algebra. Its image in Q gives a well-defined quadratic map

\[
         q:\mathfrak m_S/\mathfrak m_S^2\longrightarrow M,
                   \qquad q(\overline x)=[x^2/2]_Q .
\]

The target is an abelian group and the map need not be linear. To check independence, changes of half are killed by two. Adding \(2u\) to x changes the half by \(2xu+2u^2\), zero in Q by \(2M^2=0\). Adding \(c\in A[2]\) changes the half by \(xc+c^2/2\), killed by four. A product \(uv\) of augmented elements has divided square in \(2M^2=0\), and its polar cross with x is in \(M^3=0\). This handles all changes of representatives. The same verification applies over every finite unramified extension of R. For residue-field scalars one uses their integral lifts in the formula for the quadratic map.

Apply the row of order \(2m\) of \(U^2=1\) and divide by two in Q. If the coefficient at order m is \(c_m\) in the Laurent increment, it gives

\[
        0=[c_{2m}]_Q+q(\overline c_m)
        +\sum_{j<l,\ j+l=2m}[c_j]_Q[c_l]_Q ,                 \tag{F.2}
\]

where a row of order m denotes exponent \(-m\), and integer indices of either sign are included. The only possible nonzero cross between distinct negative rows in Q is the one at \(20+40=60\). The regular tail lies in \(2M\), so crosses with it vanish. At the six orders \(10,20,30,28,40,38\), the first-layer coefficients of the original root are exactly the six variables above, because the factors from \(g(\xi^5)^2\) do not change negative terms. Consequently

\[
   q(t)=-\alpha,\quad q(s)=-\beta,\quad q(v)=-\alpha\beta,
       \quad q(z)=q(w)=0,\quad q(y)=-2\beta .                 \tag{F.3}
\]

In particular on the cotangent kernel of the transition, spanned by \(t,v,z,y\), all polar crosses vanish. This follows also from the fact that lifts of the kernel have images in \(2M\) up to terms from \(M^2\). The independent binary directions \(\alpha,\alpha\beta,2\beta\) show that

\[
           \ker q\cap\ker(\pi_{1,\mathrm{cot}})=kz.
                                                               \tag{F.4}
\]

Over a residue extension the three coefficients are squared, so (F.4) still holds after extending scalars. In particular testing a nonrational branch does not enlarge the kernel.

\subsection{A local estimate that applies to every auxiliary word}\label{proof-F-a-local-estimate-that-applies-to-every-auxiliary-word}

Fix any label W on the first arm and its counterpart on the second. At a special point use a parameter h and equations \(\Phi,\Phi'\) for their bounds rescaled to the same reduction \(h^d\). Write \(\Phi'-\Phi=2P\). As in Appendix E every negative coefficient of \(2P(W-1)\) belongs to E. Hence \(P(W_Q-1)\) has no negative rows, since each negative coefficient of \(P(W-1)\) is killed by four.

If \(\bar P=0\), all displaced rows have zero first initial. Otherwise write \(a_0=\operatorname{ord}_h\bar P\) and \(P=h^{a_0}L+2P_1\) with L an integral power series unit. The reduction of \(W_Q-1\) modulo two has pole order at most \(a_0\). As \(4M=0\), so does \(2(W_Q-1)\). It follows that \(2P_1(W_Q-1)\) has pole order at most \(a_0\), and then so does \(h^{a_0}L(W_Q-1)\). In particular

\[
                 \operatorname{pole}_h(W_Q-1)\le 2a_0 .         \tag{F.5}
\]

Use the Laurent coefficients \(c_m\) of this auxiliary increment before reduction. For any \(m>a_0\), equation (F.2) holds as for the basic label. The term \([c_{2m}]_Q\) vanishes by (F.5). Each distinct pair summing to \(2m\) has at least one index greater than \(a_0\), hence its coefficient lies in \(2M\) after passage to Q. Its product with an augmented coefficient is zero by \(2M^2=0\). Thus \(q(\overline c_m)=0\) and \([c_m]_{J_2}=0\), so (F.4) places the cotangent class of this row in \(kz\) after extending residue scalars. Each negative row of \(\bar P(W|_S-1)\) is a combination of precisely such rows.

For the global step compose \(\operatorname{in}_1\) on E with cotangent projection and quotient by \(kz\). This is A-linear with the scalar augmentation action on its target. Apply it to each label difference. At every pole the inhomogeneous displaced rows vanish, so the resulting functions satisfy the original special bounds. All word equations linearize at the constant solution, and basic increments vanish. Uniqueness over dual numbers in each coordinate forces these functions to vanish as in Appendix E. This proves the bound (F.1).

\paragraph{Attainment on one fixed special presentation.}
Keep every word, every label, and every individual bound in Appendix D unchanged except the test bound of the product \(WY\) at \(p_+\). Choose \(\nu^{1120}\) in the zero arm and \(\nu^{1120}-2\nu^{27}\) in the nonzero arm. They have the same special divisor. In the zero arm the product \(W\) already has the ordinary bound, and the selected matrix gives the unique increment zero; the unselected rows vanish. In the nonzero arm Appendix D gives the uniquely solved increment with divided cotangent \(z\). The identical short-transfer word reports the respective coefficients. Thus exactly the stated cotangent direction can vary. No assertion of attainment of all ideals in the necessary target follows.

\section{The one-label absolute obstruction}\label{app:absolute}

\subsection{Statement}\label{proof-G-statement}

Put \(R=\mathbf Z_2\) and \(k=\mathbf F_2\). We use the original one-label moving source in \cite[Appendix R, (R.12)]{LLMulti} at height three. Its pointed curve is the smooth proper model of \[
 w^5=u^{14}+u^6+u,\qquad x=(0,0),\qquad y=\infty ,
\] with \(T=u^{-1}\), \(\rho=w/u^2\), and basic divisor \[
 D_U=(u^8-2w^4)_x+\ell .
\] The auxiliary simple pole \(\ell\) is the degree-three point of \cite[Appendix R, (R.14)]{LLMulti}. The source label \(U\) is normalized at \(y\) and satisfies \(U^2=1\). Write its augmented integral solution algebra as \(A=R\oplus N\). The inherited results needed here are the nonspeciality of \(D_U\), the equality of its special section space with that of \(40x\), and the first-layer description \[
 S_1=J_1(A)=k\langle a_H,a_G,a_B,a_Z,a_{G^2},a_S\rangle,
 \qquad U|_{S_1}=1+\sum_f a_f f^2 .
\] The variables commute and have square zero. The following seven normalized functions will be used. \[
 H=T,\quad G=T^2,\quad B=T^3=HG,\quad
 Z=T\rho,\quad S=T^2\rho,\quad C=T^3\rho^2=ZS,\quad G^2=T^4 .
\] Their pole orders at \(x\) are \(5,10,15,14,19,33,20\), respectively. They have no other poles and all vanish at \(y\). In particular \(C\) belongs to the full special section space, although \(C^2\) exceeds its bound. The identities \(ZG=HS\), \(Z^4=\rho^4 H^4\), \(S^4=\rho^4 G^4\), \(C^2=\rho^4 B^2\) are integral.

Let \(X/R\) be the single curve carrying the presentation. It can be any pointed smooth proper curve with geometrically integral fibres on which the basic label is transported by a pointed pullback preserving its functor, as in \cite{LLMulti} and the sevenfold construction. Consider any finite system of normalized square roots on \(X\) with effective horizontal Cartier bounds away from the basepoint and multiplicative word equations. Suppose that forgetting to the basic label is an isomorphism of functors on all test \(R\)-algebras. Equivalently we have the unique universal labels on \(X\) over \(A\), with the given basic point, and uniqueness after every base change. For the proof it suffices to have this universal solution and uniqueness for the constant basic point over \(k[\epsilon]/(\epsilon^2)\).

\textbf{Theorem.} If an output is \(1+eG_1\) with \(e\in E=2N\cap A[2]\) and the reduction of its normalized integral section \(G_1\) nonzero, then \[
 \boxed{\quad [a_B]\operatorname{in}_1(e)=0,\qquad
           \operatorname{in}_1(2z)=[z]_1 .\quad}
\] Here \([a_B]\) extracts just the linear \(a_B\) coefficient. More generally the conclusion holds coefficientwise for an output whose whole increment has coefficients in \(E\), using a common large free section space with split special reduction. It also holds for a difference of two corresponding output labels whose increments agree modulo two and whose difference has coefficients in \(E\). The two systems need not have the same private labels, words, or special divisors.

This last conclusion concerns a difference of \emph{outputs}. No comparison between their private labels is needed. We prove a formula for each individual label in one presentation. It also shows that the obstruction persists for finitely many independent basic labels by specializing all the other basic labels to their constant points.

\subsection{Moment functionals and the square of a private root}\label{proof-G-moment-functionals-and-the-square-of-a-private-root}

For a normalized source function \(f\) put \(A_f=\sum_i f_i\), with one copy on each of a variable number of source slots. Denote the slot sums by \[
 a=A_H,\quad b=A_G,\quad c=A_B,\quad z=A_Z,\quad s=A_S,
 \qquad m=A_C .
\] These letters refer to polynomials in the slot sums, not to the coefficient variables of \(S_1\). Treat the slot sums as primitive for the coproduct \(\Delta\), so that \(\Delta a=a\otimes1+1\otimes a\), and similarly for the others. This just concatenates two lists of slots.

Take one large effective bound \(D'\ge D_U\) on the \textbf{original} curve containing all functions occurring in any single slot used below. The individual slot degrees have a uniform bound because the list of polynomials and their degrees are finite. We can enlarge at \(x,\ell\). Let \(A'\) be its one-root algebra, with kernel \(I\) of \(A'\to A\). Choose a normalized free section basis with the original section basis as its initial part. This is possible by nonspeciality, arbitrary base change and a split inclusion on the special fibre.

We recall the following property and its proof to isolate where nonspeciality is used. \[
                     I\cap 2A'=2I .                              \tag{G.1}
\] The ideal is generated by the complementary coordinates \(v_i\). In the special doubled section space their basis-function squares are independent modulo the original doubled space. Indeed a square with the smaller double bound has its root in the smaller bound. Lift the separating linear forms to kill the integral smaller double space and pick out the designated complementary square. The root equation gives \(v_i^2\in 2I\). Every coordinate square belongs to \(2A'\), since the full special algebra is freely truncated. Thus \(I/2I\) is spanned by squarefree monomials containing a complementary coordinate. They are independent in \(A'/2A'\), proving (G.1). This argument uses the actual section algebra on the lower curve. The transported bound on \(X\) need not be nonspecial.

For a polynomial \(L\) in the slot sums let \(\lambda_L\) mean the moment rule on coordinate monomials. For a monomial of length \(l\), take \(L\) on \(l\) slots and extract the indicated normalized basis coefficients in all slots. At length zero take \(L(0)\). The rule is symmetric and compatible with deletion at the basepoint. If the moment is invariant under inserting two equal slots modulo \(2^j\), it induces a linear functional on \(A'\) modulo \(2^j\). In fact setting the two slots equal and deleting them tests the full root equation times every coordinate monomial, by extracting the remaining slots. If in addition the moment has the true bound \(D_U\) modulo \(2^b\) in each tagged slot, then \[
                \lambda_L(I)\subseteq 2^b R/2^j .
\] This follows by extracting any complementary coordinate in the chosen slot. The rules also make sense on a chosen polynomial representative before imposing the root equation, whether or not an individual summand descends.

In particular \(R_0^2\) for any integral slot polynomial \(R_0\) is invariant under inserting two identical slots modulo four. The fourth power of such a polynomial is invariant modulo eight. These assertions follow by replacing each slot sum by itself plus twice its value on the inserted slot and applying the binomial theorem.

Fix one actual auxiliary or basic root \(W\) over \(A\). Work on an affine open of \(X\) away from its poles, at precision eight. Write \(W\) as a polynomial \(\widetilde W\) with constant term one in the large source coordinates by lifting its increment coefficientwise. Localizing further if necessary is harmless. Denote the moment applied to this polynomial by \(\mu(L)=\lambda_L(\widetilde W)\), so \(\mu(1)=1\). In particular the exact rule on the polynomial square is \[
                 \lambda_L(\widetilde W^2)=(\mu\otimes\mu)(\Delta L).
                                                                  \tag{G.2}
\] By (G.1), \(\widetilde W^2-1\in 2I\) on this open. To see this, work first with a flat ring of functions over \(R\), lifting the expression before passage to finite precision, or tensor (G.1) using the free coordinate splitting. The increment of \(\widetilde W\) has square zero modulo two, and its image in \(A\) is the actual root increment. One may take the open as an affine complement of the actual horizontal pole divisors in the smooth \(R\)-curve. Its function ring is flat and \(W^2=1\) is exact there. Thus whenever \(L(0)=0\), \(\lambda_L\) is defined modulo \(2^{b+1}\) and its moments have true bound modulo \(2^b\), we have \[
          (\mu\otimes\mu)(\Delta L)=0\pmod {2^{b+1}} .             \tag{G.3}
\] The one-digit gain in (G.3) is crucial. Individual uncontrolled summands in an aggregate moment will always be evaluated using the same lift \(\widetilde W\).

The reduction of \(\mu(L)\) modulo \(2^b\) is an actual section for the bound of \(W\) when \(L\) has the indicated true slot bound. Indeed it is the application to \(W\) of the coefficient functional \(A\to R/2^b\), hence respects the local equations of the actual line bundle. This uses the sheaf map on coefficients and requires no base-change hypothesis on the private bound. For \(f=H,G,B,Z,S,C\), write \(f_W=\mu(A_f)\bmod2\). This is exactly the special tangent function of \(W\) when \(U=1+\epsilon f\). In particular all such tangents respect additive word relations and vanish at the basepoint.

\subsection{Binary square moments}\label{proof-G-binary-square-moments}

For \(l=a,b,c,z,s\), let \(l_0\) denote respectively \(H_W,G_W,B_W,Z_W,S_W\). We will evaluate other polynomials at these five values, writing \(R_0(\mathbf f_W)\) for that evaluation. Define \[
         P=ab-c,\qquad Q=zb+as,\qquad J=zs-m .
\] The following square-moment identities hold modulo two. \[
 \mu(R_0^2)=R_0(\mathbf f_W)^2,\quad
 R_0\in\{a,b,c,z,s,a^2,b^2,ab,P,Pa,Pb,Q,J\},                  \tag{G.4}
\] where \(m\) is evaluated at \(C_W\) for \(J\). We give a direct proof.

All these square moments have true single-slot bound modulo two. The single-slot functions of \(a,b,c,z,s\) have pole at most \(20\). The same holds for \(a^2,b^2,ab\). To see this for \(P\), distinguish slot \(i\) and put a subscript minus for polynomials in all the other slots. Then \[
                 P=P_-+H_i b_-+G_i a_- ,
\] since \(HG=B\). Consequently \(Pa,Pb\) have slot orders at most \(15,20\), respectively. For \(Q\) the repeated-slot term \(Z_i G_i+H_i S_i\) is even. For \(J\) the repeated-slot term cancels identically. Thus after reduction each of these polynomials also has slot order at most \(20\). Squaring yields the required bound \(40x\).

For a primitive \(l\), use (G.3) on \(l^2\) modulo four and divide by two. It gives \(\mu(l^2)\equiv \mu(l)^2\bmod2\). More generally, suppose that modulo two \[
 \Delta R_0=\sum_{j=0}^u (L_j\otimes R_j+R_j\otimes L_j),
 \qquad (L_0,R_0^{\rm pair})=(R_0,1).
\] In this display only, \(R_0^{\rm pair}\) denotes the second member of the initial pair. Squaring the displayed coproduct determines the answer modulo four. The conjugate terms of each pair contribute twice a product of squares and twice a square of a product. Between distinct pairs every mixed term occurs twice after evaluating \(\mu\otimes\mu\), so this part is a multiple of four. Dividing (G.3) by two gives \[
 \mu(R_0^2)=\sum_{j\ge1}\mu(L_j^2)\mu(R_j^2)
       +\mu\left(R_0+\sum_{j\ge1}L_j R_j\right)^2\pmod2.        \tag{G.5}
\] In (G.5), all moments refer to the chosen representative and only the left-hand side needs to descend a priori. The extra pairs and the remaining polynomial inside the final square are as follows, in characteristic two.

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
polynomial & extra pairs & remaining polynomial \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(a^2,b^2\) & none & \(a^2,b^2\), respectively \\
\(ab\) & \((a,b)\) & \(0\) \\
\(P\) & \((a,b)\) & \(c\) \\
\(Pa\) & \((a^2,b),(a,c)\) & \(0\) \\
\(Pb\) & \((a,b^2),(b,c)\) & \(0\) \\
\(Q\) & \((z,b),(a,s)\) & \(0\) \\
\(J\) & \((z,s)\) & \(m\) \\
\end{longtable}

Applying (G.5) in this order proves (G.4). In particular the last row says that \[
          C_W^2+Z_W^2 S_W^2
        \quad\text{has the special bound of }W .                \tag{G.6}
\] The term \(\mu(m^2)\) alone need not descend. It has not been treated as a bounded moment.

\subsection{Three corrected fourth powers}\label{proof-G-three-corrected-fourth-powers}

Use the aggregate moments \[
             X_0=a^4+2z^4,\qquad X_1=b^4+2s^4,\qquad
             X_2=P^4+2Q^4 .                                    \tag{G.7}
\] They all have the true single-slot bound modulo four. Indeed at \(x\) one tests that multiplication by \(1-2\rho^4\) leaves pole order at most \(40\). The single-slot pure terms in the first two moments are \(H_i^4+2Z_i^4\) and \(G_i^4+2S_i^4\). The displacement cancels. All mixed terms of the fourth powers at this precision already have an even coefficient and slot pole at most \(40\). For \(P^4\) use the distinguished-slot expansion of §3. Its only pure terms needing correction are \(H_i^4 b_-^4\) and \(G_i^4 a_-^4\). In \(2Q^4\) the corresponding terms are \(2Z_i^4 b_-^4\) and \(2S_i^4 a_-^4\). The remaining terms \(2G_i^4z_-^4,2H_i^4s_-^4\) are bounded. The squared mixed powers of \(P\) involve at worst \(H_i^2G_i^2\), of pole order \(30\). Constants in the designated slot are harmless because \(\rho^4\) has pole order \(36\). All functions are regular elsewhere and are normalized. These checks apply to every number of slots.

For any lift of a special function write a hat over it. Its fourth power modulo four is independent of the lift. We claim \[
\begin{aligned}
 \mu(X_0)&=\widehat H_W^4+2 Z_W^4,\\
 \mu(X_1)&=\widehat G_W^4+2 S_W^4,\\
 \mu(X_2)&=\widehat{(H_WG_W+B_W)}^{\,4}
          +2(Z_W^4G_W^4+H_W^4 S_W^4)
 \qquad \pmod4 .
\end{aligned}                                                  \tag{G.8}
\] The first two follow by applying (G.3) at precision eight. For \(X_0\) this gives, after division by two, \[
 0=\mu(X_0)+3\mu(a^2)^2+6\mu(z^2)^2\pmod4 ,
\] so the first line follows from (G.4). The second uses \(b,s\).

Here are full multiplicities for the third line. For any polynomial \(F\) with a coproduct consisting of the pairs \((L_i,R_i)\) as in (G.5), including the initial pair, let \(D(F)=(\mu\otimes\mu)(\Delta F^4)\). We have \[
\begin{aligned}
 D(F)/2={}&\sum_i\mu(L_i^4)\mu(R_i^4)
            +3\sum_i\mu(L_i^2R_i^2)^2\\
 &+6\sum_{i<j}\left[
     \mu(L_i^2L_j^2)\mu(R_i^2R_j^2)
     +\mu(L_i^2R_j^2)\mu(R_i^2L_j^2)
                  \right]\pmod4 .                              \end{aligned} \tag{G.9}
\] To check the formula, take the fourth power of the coproduct and group monomials by exchanging the two factors. Replacing the coproduct by a lift of its mod-two expression does not change its fourth power modulo eight. Terms of type \(4\) come in conjugate pairs. A term of type \(2+2\) has coefficient six. Within one pair it is fixed by exchange, and between two different pairs it gives two orbits of size two. Terms of type \(3+1\) and \(2+1+1\) have coefficients four and twelve, respectively, and occur in pairs. A type \(2+1+1\) term cannot be fixed because there is just one summand with multiplicity two and the paired summands are exchanged without fixed points. All four distinct terms have coefficient twenty-four. Thus (G.9) keeps the potentially nonzero nonconjugate contributions as well.

Use (G.9) on \(P\) and twice on \(Q\), then (G.3) gives \(D(P)/2+2D(Q)/2=0\bmod4\). The last line of (G.9) for \(P\) is \[
 6\left[\mu(P^2 a^2)\mu(b^2)+
                     \mu(P^2 b^2)\mu(a^2)\right]=0\bmod4 .
\] Indeed the two products are equal modulo two by (G.4), including its \(Pa,Pb\) cases. The last line for \(Q\) disappears after multiplication by two. Its middle sum disappears as well, because \[
 \mu(Q^2)+\mu(z^2 b^2)+\mu(a^2s^2)=0\pmod2
\] on the chosen representative. This cancellation does not require the two last moments to be separately bounded. Collecting the first sums gives \[
 0=\mu(X_2)+\mu(X_0)\mu(X_1)
             +3\mu(P^2)^2+3\mu(a^2 b^2)^2\pmod4 .              \tag{G.10}
\] By (G.4), the last two squares are the fourth powers modulo four of lifts of \(H_WG_W+B_W\) and \(H_WG_W\), respectively. In (G.10) the pure fourth power of \(H_WG_W\) cancels against the uncorrected part of \(\mu(X_0)\mu(X_1)\), since \(1+3=4\). This proves (G.8). The calculation has used only whole aggregate moments in (G.3) at precision eight.

\subsection{A local square identity}\label{proof-G-a-local-square-identity}

At any special point of \(X\), pass to the unramified residue lift and choose a parameter \(t\). A local equation for the bound of \(W\), rescaled by a unit, has the form \(t^d+2P_0\bmod4\), \(P_0\) regular. Write \(p=t^{-d}\overline P_0\), with pole at most \(d\).

Suppose a bounded mod-four function has the expression \(\widehat F^{\,2^i}+2R_0\) with \(i\ge1\), where \(F,R_0\) are special rational functions. Its reduction shows that \(F^{2^i}\) has pole at most \(d\). In the completed chart one can replace \(\widehat F\) by a Laurent lift with the same pole order as \(F\), since its power is independent of the lift modulo four. Multiplying by the actual equation therefore shows that \(p F^{2^i}+R_0\) has pole at most \(d\). All these expansions are made at bounded precision with ordinary finite negative tails.

Apply this observation to the three actual sections (G.8). Locally omit the subscript \(W\) on the tangent functions, and set \[
 \begin{aligned}
  D_Z&=pH^4+Z^4,\\
  D_S&=pG^4+S^4,\\
  D_B&=p(B^4+H^4G^4)+Z^4G^4+H^4S^4.
 \end{aligned}
\] Each has pole order at most \(d\). In characteristic two we have the identity \[
             (pB^2+Z^2 S^2)^2=pD_B+D_ZD_S .                   \tag{G.11}
\] The right-hand side has pole order at most \(2d\). Thus \(pB^2+Z^2S^2\) has pole order at most \(d\). With (G.6) this proves \[
                    \operatorname{pole}(p B_W^2+C_W^2)\le d . \tag{G.12}
\] This is a statement about a single arbitrary root with its own actual bound. It makes no reference to identical special divisors on a second arm.

\subsection{The additive correction and uniqueness}\label{proof-G-the-additive-correction-and-uniqueness}

Finally let \[
                      L=c^2+2m^2 .
\] This slot polynomial gives a genuine functional \(\lambda_L:A\to R/4\). In fact it satisfies the root condition modulo four, and its pure terms in one slot are \(B_i^2+2C_i^2\). They have the true bound modulo four since \(C^2=\rho^4 B^2\). All mixed terms are even and bounded. Write \(M_W=\lambda_L(W)\). Thus \(M_W\) is a section of the actual bound of \(W\) modulo four. By (G.4) its reduction is \(B_W^2\). On the punctured special curve define \[
                 \mathcal T_W=(M_W-\widehat B_W^2)/2+C_W^2 ,
                                                                   \tag{G.13}
\] in which the first term means reduction of the even function divided by two. It is well defined by flatness and independence of the square modulo four. The preceding local test on \(M_W\) shows that the first term plus \(p B_W^2\) has pole at most \(d\). Equation (G.12) proves that \(\mathcal T_W\) has the special bound of \(W\). It is normalized to vanish at the marked point.

On products of roots the two primitive moments \(B_W,C_W\) are additive, and \[
               M_{VW}=M_V+M_W+2B_V B_W\pmod4
\] by \(\Delta L\). This identity can be checked on the common meromorphic open without imposing a new bound. The cross term cancels the cross term of the lifted square in (G.13), and \(C_W^2\) is additive in characteristic two. Hence \(\mathcal T\) carries every multiplicative word equality into its additive tangent equality. On the basic label \(M_U=B^2+2C^2\), \(B_U=B\), \(C_U=C\), after the fixed pullback to \(X\). Consequently \(\mathcal T_U=0\).

The labels \(1+\epsilon\mathcal T_W\) over \(k[\epsilon]/(\epsilon^2)\) now satisfy every special pole bound, normalization, square equation and word equality. Their basic point is the constant solution. Uniqueness forces \(\mathcal T_W=0\) for every label.

To interpret this vanishing, the mod-two functional \(\lambda_L\) is the coefficient of \(a_B\) on \(S_1\). Indeed its reduced moments are \((\sum_i B_i)^2=\sum_i B_i^2\). These are exactly the moments of the linear coordinate extraction from the stated universal first-layer root. The source coefficients generate \(A\), so equality on all moments proves equality of the functionals. If \(W=1+eG_1\) with \(e=2v\in E\), then \(B_W=C_W=0\) and \[
          \mathcal T_W=[a_B]([v]_1)\,\overline{G}_1 .
\] The desired obstruction follows. For a difference of two output labels agreeing modulo two, their functions \(B_W,C_W\) are identical, because these tangents depend only on their special coefficients over the same \(A/2\). Subtract the two identities (G.13) on a common open. The same calculation kills the \(a_B\) coefficient of the divided difference. In a common large section basis the conclusion is coefficientwise by special linear independence. The first divided cotangent of an augmentation multiple scales by its scalar augmentation. Thus the conclusion passes to the actual ideal generated by all such differences, including finite joins.

\subsection{Scope}\label{proof-G-scope}

For independent copies, specialize other basic points to the constant solution over the original \(A\). The tangent solution above has zero increment on every basic label, so the identical argument applies to each of the \(T^3\) coordinates. The proof allows simultaneous coupled auxiliary equations. It does not apply to an extension for which a basic point has nonunique private lifts, or to changing the basic integral source and retaining only an abstractly isomorphic collection of positive layers. No assertion about the \(T^2\rho\) direction is used.

\section{The tensor obstruction at height three}\label{app:tensor}

\subsection{Statement and input}\label{proof-H-statement-and-input}

Use \(n\ge1\) independent copies of the height-three main label on the same pointed curve. Each is transported by the prescribed pointed pullback preserving its represented functor. Let \(A_n\) be their integral algebra. Adjoin any finite list of normalized square roots with effective horizontal Cartier bounds and impose any finite system of multiplicative word equations. Assume forgetting the private labels is an isomorphism to the basic functor on all test algebras. No relation between the private equations or special divisors of two different presentations is imposed.

Write \(S=J_1(A_n)\) with coordinates \(t_i,s_i,v_i,z_i,w_i,y_i\) as in Appendix K. For an output \(1+eG_1\) with \(e\in E=2N\cap A_n[2]\) and nonzero \(\bar G_1\), the assertion is \[
 \operatorname{in}_1(e)\in I_n=
  (t_i,z_i,y_i,v_i s_i,v_i w_i:1\le i\le n).                     \tag{H.1}
\] The same assertion is coefficientwise for differences of two output labels agreeing modulo two whose differences lie in \(E\), using a common large section space with split reduction. The result also passes to the ideal of a finite family of such differences.

The monomials surviving modulo \(I_n\) are products with one choice from
\[1,s_i,w_i,s_iw_i,v_i.\] in each factor. Thus the statement requires all mixed coefficients, including \(v_i s_j\) and \(v_i v_j\) for \(i\ne j\), to vanish. Specializing to one active label would not suffice.

For each basic index use the following notation on its own slots, with the index suppressed when there is no ambiguity. \[
 H=T,\quad G=T^2,\quad B=T^3,\quad Z=T\rho,\quad
 S_*=T^2\rho,\quad C=T^3\rho^2=ZS_*,
\] \[
 a=A_H,\quad b=A_G,\quad c=A_B,\quad z=A_Z,\quad
 s=A_{S_*},\quad m=A_C.
\] \[
 P=ab-c,\quad Q=zb+as,\quad J=zs-m .
\] The capital \(S_*\) denotes a function, separate from the coefficient algebra \(S\). The lower-case slot sums are unrelated to the coefficient variables of the first layer. All these functions are normalized at the basepoint. For a universal label \(W\) the six special tangent functions are \(H_i(W),G_i(W),B_i(W)\) and \(Z_i(W),S_{*,i}(W),C_i(W)\). These are obtained by setting the corresponding single basic input equal to \(1+\epsilon f\) in characteristic two, with all others constant. For a slot polynomial \(L\), write \(L[W]\) for evaluation at these tangent functions in the indicated order over \(k\). This substitutes the tangents, without applying the full moment functional.

\subsection{Actual moments on several labels}\label{proof-H-actual-moments-on-several-labels}

Let \(\mu_W(L)\) be the moment of \(L\) applied to a polynomial lift of \(W\) in large free section coordinates on each lower source. A single lift is used for all terms of any calculation. Products of slot sums belonging to different labels are evaluated on separate slot lists, with the standard coproduct \(\Delta\) primitive on every slot sum in every list. The multiplicative rule for moments follows by concatenating these lists. We use \(U_i\) for each true basic label and \(W\) for any label on the common curve, including a basic one.

Here are the justification and scope of the one-extra-digit rule from Appendix G §2 in this setting. Enlarge each basic divisor to contain the single-slot functions occurring in the finitely many polynomials. Use the actual algebra \(A'_n\) of the independent large labels, and let \(I\) be its kernel on passing to \(A_n\). The small sources are nonspecial on the respective lower curve. As in the one-label argument, each complementary coordinate \(v\) has \(v^2\in2I\), and all coordinate squares are even. The full special algebra of the independent large labels is freely truncated on their union of coordinates. The squarefree monomials with a complementary index are independent there and span \(I/2I\). Therefore \(I\cap2A'_n=2I\).

Work on a flat common meromorphic open and lift the increment of \(W\) to the augmentation of \(A'_n\) on that open. Its lifted square as a root differs from \(1\) by an element of \(I\cap2A'_n\), after tensoring with the flat ring of functions. Thus when \(L(0)=0\), the moment is invariant modulo \(2^{b+1}\) upon insertion of two equal slots of any one label and has the true bound modulo \(2^b\) in each tagged slot, we have \[
    (\mu_W\otimes\mu_W)(\Delta L)=0\pmod {2^{b+1}}.             \tag{H.2}
\] Indeed the functional on \(A'_n\) kills \(2I\) at this precision. Its value on \(W\) modulo \(2^b\) is an actual section of the bound of \(W\), since it is induced by a linear functional on \(A_n\). These statements do not depend on private cohomology. We use the notation \(\mu\) for \(\mu_W\) when the label is understood.

For products over distinct labels of moment polynomials having these properties, the hypotheses are preserved, since only one factor uses any particular tagged slot. The aggregate moments below are polynomials on these independent slot sets. The proof will use the mixed identities (H.2) on a \emph{single} universal private root and then the special uniqueness of the entire coupled presentation.

\subsection{Binary square moments including mixed products}\label{proof-H-binary-square-moments-including-mixed-products}

Use products \(R=\prod R_i\) with one factor per basic label chosen from \[
 \mathcal L=\{1,a,b,c,z,s,a^2,b^2,ab,P,Pa,Pb,P^2,Q,J\}.
\] We have \[
              \mu(R^2)\bmod2=R[W]^2 .                           \tag{H.3}
\] In particular the right side is a section of the special bound of \(W\). For each factor the binary tagged-slot pole of \(R_i\) is at most \(20\). This is clear for primitives other than \(m\), which does not appear alone in the list. For \(P\) the same-slot term cancels and its tagged pole is at most \(10\). This also accounts for \(Pa,Pb,P^2\). In \(Q,J\) the same-slot terms vanish in characteristic two by \(ZG=HS_*\) and \(ZS_*=C\). Thus \(R^2\) has the special bound and is invariant under the required insertion modulo four. Equation (H.2) applies.

For a nonconstant \(R\), express its mod-two coproduct as a sum of exchanged pairs \[
          \Delta R=\sum_j (L_j\otimes R_j+R_j\otimes L_j),
            \qquad (L_0,R_0)=(R,1).
\] Here the symbols \(R_j\) inside a pair denote the right member, apart from the earlier indexed basic factors of \(R\). Squaring modulo four and using (H.2) after division by two gives \[
       \mu(R^2)=\sum_{j>0}\mu(L_j^2)\mu(R_j^2)
                      +\mu\bigl(\sum_j L_jR_j\bigr)^2\pmod2 .   \tag{H.4}
\] Between distinct pairs, conjugate cross terms cancel after division. Within one pair the fixed cross term contributes the indicated square. This calculation uses the chosen lift even for sums whose individual terms need not descend.

For one active label, (H.3) follows from Appendix G §3. The additional case \(P^2\) follows either from its first corrected fourth moment there or directly from (H.4). The only extra pair for \(P^2\) is \((a^2,b^2)\) and the residual polynomial is \(c^2\). For explicitness, apart from the pair with \(1\), the other cases have the following pairs, with the residual polynomial \(\sum_jL_jR_j\) in the final column.

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Factor & Additional exchanged pairs & Residual \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(a,b,c,z,s\) & none & the factor itself \\
\(a^2,b^2\) & none & the factor itself \\
\(ab\) & \((a,b)\) & \(0\) \\
\(P\) & \((a,b)\) & \(c\) \\
\(Pa\) & \((a^2,b),(a,c)\) & \(0\) \\
\(Pb\) & \((a,b^2),(b,c)\) & \(0\) \\
\(P^2\) & \((a^2,b^2)\) & \(c^2\) \\
\(Q\) & \((z,b),(a,s)\) & \(0\) \\
\(J\) & \((z,s)\) & \(m\) \\
\end{longtable}

In the last row the residual contributes the square of the tangent \(C_i(W)\). This does not claim that the separate square moment \(m^2\) has the small bound.

For at least two active labels take the product of the paired coproducts. For each fixed choice of local pairs, the \(2^h\) choices of orientations on \(h\) active labels make \(2^{h-1}\) exchanged pairs. Their products \(L_jR_j\) coincide. Thus \[
                 \sum_j L_jR_j=0\quad\text{over }k
                         \qquad(h\ge2).                          \tag{H.5}
\] All proper members in (H.4) are products from the same list, with smaller total weight. One may use weights \(1\) for \(a,b,z,s\), \(2\) for \(c,m\), extend additively to products and use the homogeneous weights of \(P,Q,J\). All nontrivial split pairs have both members of positive smaller weight. The terms with a whole factor on one side and \(1\) on the other also decrease the weight when the full pair is proper. By induction (H.4) becomes \(\sum_{j>0} L_j[W]^2 R_j[W]^2\). Equation (H.5) identifies this with \(R[W]^2\), proving (H.3).

\subsection{Fourth moments on any number of distinct labels}\label{proof-H-fourth-moments-on-any-number-of-distinct-labels}

A deep choice at one label means one of \(1,a,b,P\). Define the derivation \(\delta\) by \(\delta a=z,\ \delta b=s,\ \delta c=0\), with the other generators sent to zero. It commutes with primitive coproducts in the sense \(\Delta\delta=(\delta\otimes1+1\otimes\delta)\Delta\). In particular \(\delta P=Q\). For a product \(L\) of deep choices, put \[
 M_L=L^4+2(\delta L)^4,\qquad
 m_L(W)=\widehat{L[W]}^{\,4}+2(\delta L)[W]^4\pmod4.            \tag{H.6}
\] Here and below a hat is any lift of a special meromorphic function. The indicated powers are independent of the lift at their stated precision. Both quantities are multiplicative modulo four over products on distinct labels. By Appendix G §4, \(M_{a},M_{b},M_{P}\) have the true small bounds modulo four and the insertion property modulo eight. The same is true of their product. In applying (H.2) to \(M_L\) itself, its congruence modulo four to the product gives the true bound and the fourth-power formula directly gives the insertion property modulo eight.

We claim for every such \(L\) that \[
                         \mu(M_L)=m_L(W)\pmod4.                 \tag{H.7}
\] For one active label this is the three corrected fourth powers of Appendix G (G.8). Those identities apply by setting all other labels constant. For several labels, induction is in the weight of §3. We include details since a product of independently valid moments need not in general have a multiplicative value on a coupled private root.

Use \(D(F)=(\mu\otimes\mu)(\Delta F^4)\). For a paired coproduct of \(F\) as in §3, the fourth-power calculation modulo eight gives \[
\begin{aligned}
 D(F)/2={}&\sum_j\mu(L_j^4)\mu(R_j^4)
            +3\sum_j\mu(L_j^2R_j^2)^2\\
          &+6\sum_{j<k}\{
             \mu(L_j^2 L_k^2)\mu(R_j^2 R_k^2)
            +\mu(L_j^2 R_k^2)\mu(R_j^2 L_k^2)\}\pmod4 .         \end{aligned} \tag{H.8}
\] In fact the formula depends only on the paired coproduct modulo two, since fourth powers are unchanged by an even change modulo eight. In the expansion only multiplicity types \(4\) and \(2+2\) survive the exchange pairing at this precision. The \(3+1\) and \(2+1+1\) terms have coefficients divisible by four and belong to exchanged pairs, and the \(1+1+1+1\) terms are divisible by eight. Type \(2+2\) gives both the fixed and the exchanged contributions in (H.8).

Apply (H.8) to \(F=L\) and with coefficient two to \(F=\delta L\). Their sum is zero by (H.2) at precision eight. All members of the pairs for \(L\) are themselves products of deep choices. Every product of two members at a particular label is among \(1,a,b,P,a^2,b^2,ab,Pa,Pb,P^2\). It follows from (H.3) that in the last line for \(L\), the two products in each brace coincide modulo two, so the line vanishes modulo four. That line for \(\delta L\) vanishes after multiplication by two.

The pairs for \(\delta L\) are obtained by taking \((\delta L_j,R_j)\) and \((L_j,\delta R_j)\) for each pair of \(L\), omitting zero terms. This is an identity of formal sums. The middle line for \(\delta L\) contributes zero after multiplication by two, because modulo two its sum of squared moments is \[
            \mu\!\left(\left(\delta\sum_j L_jR_j\right)^2\right)^2=0
\] by (H.5). No separate pole claim for each differentiated member is needed. Combining the first lines of (H.8) for the two polynomials gives \[
  0=\sum_j \mu(M_{L_j})\mu(M_{R_j})
                 +3\sum_j \widehat{L_j[W] R_j[W]}^{\,4}\pmod4,   \tag{H.9}
\] where (H.3) applied to \(L_jR_j\) gives the middle contribution. Proper pairs in the first sum are known by induction, and the pair \((L,1)\) contributes \(\mu(M_L)\). Replacing every term by the proposed answer in (H.7) satisfies (H.9), since the terms of the form \(1+3\) vanish and the remaining sum equals \[
         2\left(\delta\sum_j L_jR_j\right)[W]^4=0\pmod4 .
\] This proves (H.7). It also shows that these candidate products satisfy the true bound of \(W\) at precision four.

\subsection{Adding transverse choices to the pole bound}\label{proof-H-adding-transverse-choices-to-the-pole-bound}

In each label allow one additional choice, denoted \(v\), with moment and candidate \[
           M_v=c^2+2m^2,\qquad m_v(W)=\widehat{B_i(W)}^{\,2}
                                                     +2C_i(W)^2\pmod4 .
\] The polynomial \(M_v\) is an actual moment modulo four. Its tagged pure part is \(B^2+2C^2\), with \(C^2=\rho^4 B^2\) and all mixed terms even and bounded. Invariance upon inserting a pair holds modulo four. There is no one-extra-digit hypothesis on \(M_v\). For a product of choices \(\mathbf j\) including \(v\), put \(M_{\mathbf j}=\prod M_{j_i}\), \(m_{\mathbf j}(W)=\prod m_{j_i}(W)\). The former is always a true bounded moment modulo four. By (H.3) its reduction on \(W\) equals that of the candidate.

We prove now that the candidate is also bounded modulo four, for every \(\mathbf j\). Each candidate product has the form \(\widehat{F}^{\,2}+2U_0\), where \(F\) is a product of the indicated special square roots of the leading terms. Its leading reduction \(R=F^2\) is bounded by (H.3). At a special point write the local equation of the bound of \(W\) as \(t^d+2P_0\bmod4\), with \(p=t^{-d}\bar P_0\). The candidate is bounded there if and only if \[
                      D_0=pR+U_0
                    \quad\text{has pole order at most }d .       \tag{H.10}
\] Indeed one can lift \(F\) with its same local pole order and square it. Its square already has order at most \(d\). This is a bounded-precision Laurent calculation, with no assumption about lifting a global special section.

Induct on the number of \(v\) choices. The case of none is (H.7). Remove one such index \(i\), and use \(R,U_0,D_0\) for the remaining product. For this index only, omit the tangent subscript and denote its values by \(H,G,B,Z,S_*,C\). Define \[
      A_*=H^4,\quad B_*=G^4,\quad C_*=B^4+A_*B_*,
      \qquad U=Z^4,\quad V=S_*^4,\quad W'=U B_*+A_* V.
\] Replacing the missing index by \(1,a,b,P\) respectively, induction gives four special expressions, each of pole order at most \(d\), \[
 D_0,\qquad D_a=D_0 A_*+R U,\qquad
 D_b=D_0 B_*+R V,\qquad D_P=D_0 C_*+R W' .
\] The characteristic-two identity \[
          D_0D_P+D_aD_b=(D_0 B^2+R Z^2 S_*^2)^2                \tag{H.11}
\] therefore bounds the expression inside its square by \(d\). The additional term \(R(C^2+Z^2S_*^2)\) has the same bound by (H.3), using \(J\) in the missing label and the square roots of the selected leading reductions at the other labels. Those roots are respectively \(1,a^2,b^2,P^2,c\) on the slot side, all allowed by §3. Adding gives \(D_0 B^2+R C^2\) of pole order at most \(d\). This is exactly (H.10) after including the \(v\) choice. Thus the full candidate has the true bound modulo four at every point.

\subsection{The unsquared factor in the word law}\label{proof-H-the-unsquared-factor-in-the-word-law}

There is one additional special identity needed for the product of two arbitrary labels. For a distinguished index \(i\), and choices at all other indices, put \(r_j=1,a_j^2,b_j^2,P_j^2,c_j\) respectively for \(1,a,b,P,v\). We claim \[
     \mu_W\left(c_i\prod_{j\ne i}r_j^2\right)
       =B_i(W)\prod_{j\ne i} r_j[W]^2\pmod2.                    \tag{H.12}
\] Unlike (H.3), this has an unsquared \(c_i\). The proof uses uniqueness for actual coupled word equations.

Over a freely truncated binary test algebra use a basic point \(1+\epsilon B\) in label \(i\). In another active label \(j\) use either \(1+\eta_j B^2\) for choice \(v\), or \(1+\eta_j H^4+\theta_j G^4\) for deep choices. The test variables of different labels are independent. Constants are used for unused labels. For each active label solve the presentation with only that label active. Multiply these lists componentwise. The product satisfies normalization, all root equations and every multiplicative word equality. To see that all special bounds hold, the coefficients of a single deep solution for nonempty supports \(\eta_j,\theta_j,\eta_j\theta_j\) are the special moments \(a_j^4,b_j^4,P_j^4\), respectively. For the \(v\) solution use \(c_j^2\). These descriptions follow by coefficient extraction from the specified basic point. They equal the squares in (H.3). For any selection among the other labels, put \(R'=\prod_{j\ne i}r_j[W]^2\). The two coefficients \(R'\) and \(B_i(W)^2 R'\) have the special bound of \(W\) by (H.3). Consequently \(B_i(W)R'\) does also. At a point where \(B_i(W)\) is regular the first bound suffices, and at a pole the second one suffices. This checks all coefficients of the proposed list, including the ones containing \(\epsilon\).

The product is therefore a solution at the combined basic point. Uniqueness over this special test algebra identifies it with the actual solution. Extracting the coefficient on \(\epsilon\) and the chosen supports at the other indices gives (H.12). This is the only extra unsquared term needed in the coupled word step.

\subsection{Homogeneous defect and arbitrary coupled words}\label{proof-H-homogeneous-defect-and-arbitrary-coupled-words}

We prove for every choice \(\mathbf j\) that \[
                  \mu_W(M_{\mathbf j})=m_{\mathbf j}(W)\pmod4.  \tag{H.13}
\] If necessary adjoin the finitely many intermediate product labels in the given words with the sum bounds and their defining equalities. This preserves the hypothesis on all test algebras. It suffices to check binary product relations, equalities and constant relations on this enlarged finite list. The proof uses induction on the total weight giving \(a,b,v\) weight one, \(P\) weight two, and \(1\) weight zero. For the empty product (H.13) is augmentation.

At one index the exact coproduct for the transverse choice modulo four is \[
          \Delta M_v=M_v\otimes1+1\otimes M_v+2c\otimes c .
\] For a deep choice \(p_*\in\{a,b,P\}\), write its \textbf{ordered} coproduct as \(\sum_l A_l\otimes B_l\), including both orientations. Thus for \(P\) the terms are \((P,1),(1,P),(a,b),(b,a)\). Since \(\delta\) is a coderivation, expansion modulo four gives \[
       \Delta M_{p_*}
       =\sum_l M_{A_l}\otimes M_{B_l}
           +2\sum_{l<h}(A_lA_h)^2\otimes(B_lB_h)^2\pmod4.        \tag{H.14}
\] The coefficient two comes from the binomial coefficient six. All other mixed coefficients of the fourth power are divisible by four. The term with \(2(\delta p_*)^4\) uses only the binary coproduct of \(\delta p_*\). In particular the differentiated contribution is included in the first sum of (H.14).

For clarity compare the word calculation for roots \(V,W\) with the one obtained by evaluating the same polynomials on arbitrary lifts of their special tangents. Tangents are additive on products. The evaluated polynomial \(M_{\mathbf j}\) is independent of all those lifts modulo four, because the exponents in (H.6) and in \(M_v\) have that property. The comparison therefore gives exactly \(m_{\mathbf j}(VW)\) on the candidate side.

Multiply the one-index coproducts. Terms containing two explicit corrections with factor two vanish. In the terms with no such corrections, every pair other than \((M_{\mathbf j},1)\) and \((1,M_{\mathbf j})\) has both sides of smaller total weight, including the split of a \(P\) into \(a,b\). By the induction hypothesis each evaluates on \(V,W\) exactly as in the tangent comparison. In a term with one explicit factor two only binary evaluations matter. A correction in (H.14) has a square on each side with its root among products \(1,a,b,P,a^2,b^2,ab,Pa,Pb,P^2\). All other indices contribute \(r_j^2\) for their local choices. Formula (H.3) proves agreement with the candidate. A correction \(2c\otimes c\) uses (H.12) on the two sides. This proves the homogeneous product law \[
 \begin{aligned}
   D_{\mathbf j}(VW)&=D_{\mathbf j}(V)+D_{\mathbf j}(W),\\
   D_{\mathbf j}(W)&=
       \big(\mu_W(M_{\mathbf j})-m_{\mathbf j}(W)\big)/2\bmod2 .
 \end{aligned}                                                    \tag{H.15}
\] The numerator is even by (H.3). Both terms are bounded modulo four by §5, so its divided difference is a section with the special bound. Indeed one divides the even section locally in the invertible sheaf, using the flat local coordinate ring. The result vanishes at the basepoint.

On a basic label both evaluations agree. If another index is active both vanish by augmentation in that index. For a single active index the one-slot expressions are exactly \(H^4+2Z^4,\ G^4+2S_*^4,\ B^2+2C^2\) for \(a,b,v\), and zero modulo four for \(P\) since \(HG=B,\ ZG=HS_*\). Thus all the basic increments in (H.15) vanish. For a constant label the same is immediate. Equation (H.15) and the special bounds give a genuine solution \(1+\epsilon D_{\mathbf j}(W)\) of all equations over \(k[\epsilon]/(\epsilon^2)\) at the constant basic point. Uniqueness forces zero for every label. This proves the induction and (H.13).

\subsection{Extraction and consequence}\label{proof-H-extraction-and-consequence}

In one factor the binary reductions of \(M_a,M_b,M_P,M_v\) are respectively the coefficient rows of \(s_i,w_i,s_iw_i,v_i\) on \(S\). Indeed their binary slot polynomials are \(a^4,b^4,(ab-c)^4,c^2\). The third is the injection sum for two distinct slots. For a choice \(\mathbf j\) on all factors their product extracts exactly the corresponding squarefree first-layer monomial. Independence of the basic labels and the coefficient characterization of moments give this assertion for all elements of \(A_n\).

If a label has elementary increment, its six tangent functions at every index are zero. Hence for a nonempty choice (H.13) gives zero modulo four. For an even coefficient \(2x\) of that increment the divided value modulo two is exactly the desired monomial coefficient of \([x]_1\). All nonconstant monomials outside \(I_n\) are detected in this way. The constant term is zero by augmentation. This proves (H.1). In the case of two presentations and corresponding labels equal modulo two, their tangent functions agree, so (H.13) gives identical moments modulo four on a common meromorphic open. The same conclusion follows for the even difference by a split common section basis. Multiplication by any element of \(A_n\) preserves (H.1) on \(E\), because \(\operatorname{in}_1\) is linear through \(S\).

In combination with the constructed module in Appendix K this proves its exact maximality for each \(n\), within the stated fixed-source elementary-output model. It also applies to differences of outputs from otherwise unrelated private presentations under the same uniqueness hypothesis. No upper bound on presentations with nonunique private lifts or with a replaced basic source follows from this argument.

\section{The partition identity for negative factors}\label{app:partition}
Let \(U=1+\sum_i x_i f_i\) with commuting \(x_i^2=0\) and Laurent series \(f_i\) of finite negative tail. Write \(U=PR_+\) for its unique negative/regular multiplicative factorization. For finitely many substitutions \(h_l\) set \(L(F)=\sum_lF(h_l)\), \(W=\prod_lP(h_l)\), and let \(\operatorname{pp}\) denote strictly negative projection. For every nonempty subset \(B\),
\[
 [x_B]W=\sum_{\pi\in\operatorname{Part}(B)}\prod_{C\in\pi}
 (-1)^{|C|-1}(|C|-1)!\,L\left(\operatorname{pp}\prod_{i\in C}f_i\right).
\]
Indeed work first over the rational universal coefficient ring. The coefficient of \(x_C\) in \(\log U\) is \((-1)^{|C|-1}(|C|-1)!\prod_{i\in C}f_i\). By commutativity \(\log P=\operatorname{pp}(\log U)\). Substitute and sum to obtain \(\log W\); exponentiation cancels the factorial against the ordered arrangements of each set partition. The resulting formula has integral coefficients; every specified negative row uses finitely many inputs, so descends from the rational universal ring to the integral universal ring and every specialization. No logarithmic denominator remains.
In characteristic two only singleton and pair blocks survive. If \(L(\operatorname{pp}f_i)=\phi_i\) and \(L(\operatorname{pp}(f_if_j))=\phi_i\phi_j\) for distinct \(i,j\), each surviving partition contributes \(\prod_{i\in B}\phi_i\). The number of partitions into singletons and pairs is even in every size at least two, by \(I_0=I_1=1\), \(I_b=I_{b-1}+(b-1)I_{b-2}\). Hence \(W=1+\sum_i x_i\phi_i\). This controls every special row, including the nonlinear coefficients introduced by negative factorization. It does not assume that \(P\) is linear. Modulo four only block sizes at most four survive, with size-three and size-four weights two. Repeated-variable terms require actual integral carry relations and are outside this squarefree-variable identity.

\section{The weighted principal-part readout}\label{app:weight}

\subsection{Statement and notation}\label{proof-J-statement-and-notation}

Fix the original height-three curve \[
  C:\quad w^5=u^{14}+u^6+u,\qquad x=(0,0),\quad y=\infty,\quad T=u^{-1},\quad \rho=w/u^2.
\] Use the original normalized root \(U\) of actual bound \(\mathcal D=(u^8-2w^4)_x+\ell\), and let \(A=R\oplus N\) be its augmented algebra over \(R=\mathbf Z_2\), \(k=\mathbf F_2\). Write \(E=2N\cap A[2]\), \(S_j=J_j(A)\), \(\widehat Q=A/A[2]\), \(Q=A/A[4]\). In the order \[
                T,\ T^2,\ T^3,\ T\rho,\ T^4,\ T^2\rho
\] name the first-layer coefficient variables \(t,s,v,z_0,w_0,y_0\). We reserve \(z\) for the local parameter at \(x\) with \(u=z^5,\ w=z g(z^5),\ g(u)^5=1+u^5+u^{13},\ g(0)=1\).

\textbf{Theorem.} On a single fixed tower of smooth proper geometrically integral covers of the curve of Appendix D there is a finite list of actual bounded normalized square roots, with multiplicative word constraints, giving a unique extension over every test algebra of each point of the original basic functor. Its output is \[
       1+eG_1,\qquad e\in E,\qquad
         \operatorname{in}_1(e)\equiv y_0\pmod {\mathfrak m_{S_1}^2}.
\] Here \(G_1\) is the pullback of the original public short section. All original basic and public spaces are preserved after arbitrary base change. The same tower works for any finite number of independent copies. Previously constructed gates are retained by pullback with their spaces protected.

The local observation is that \(T^2\rho^3=w^3/u^8\) has pole order two at \(y\), so it is absent from the original special section basis. Squaring this function and removing its pole at \(y\) produces the normalized correction \[
       h_y= w/u^{10}+w/u^{15}
              = T^8\rho+T^{13}\rho
              = (T^2\rho^3)^2+\rho\quad\text{over }k.
\] A weight evaluation defined on a finite space of principal parts sends it to \(\tau^8+\tau^{13}\), while the entire special root and its quotient by two-torsion have pole weight at most eight. This separation produces the desired reading.

\subsection{The weighted operation on principal parts}\label{proof-J-the-weighted-operation-on-principal-parts}

Let \(H_0=k((z))/k[[z]]\) and \(b_n=z^{-n}\) in this space for positive n.~Frobenius acts by \(b_n\mapsto b_{2n}\). On the normalized functions \(V_h=H^0(C_k,\mathcal O(hx-y))\) the principal-part map is injective. For \(h=40,80\) a basis is the set of \[
       f_{l,i}=w^i/u^l=T^{l-2i}\rho^i,
      \qquad 0\le i<5,\quad 1\le l\le h/5,\quad 14i<5l.
\] These are \cite[Appendix R]{LLMulti}, (R.13). The leading order \(m=5l-i\) distinguishes them and \(a=l-2i\) is positive. In \(V_{40}\) one has \(i\le2\). All pairwise products of elements of this monomial basis therefore lie in the indicated basis of \(V_{80}\), since there is no reduction of the exponent of w.

There is a k-linear map L on rows 1 through 80 with \[
  L(b_{2n})=L(b_n)^2,\qquad
  L(\operatorname{pp}_x f_{l,i})=\tau^{l-2i}
                    \quad(f_{l,i}\in V_{80}),                      \tag{J.1}
\] where \(\tau\) is an indeterminate and the target is \(k[\tau^{1/64}]\). Every exponent in \(L(b_n)\) lies in \((0,n/5]\).

Here is an explicit certificate. Write \(P_m=L(b_m)\) and, for \(m=2^b q\) with q odd, use \(P_m=P_q^{2^b}\). Through the needed order \(g(z^5)=1+z^{25}+z^{65}+O(z^{100})\) over k. The five lists of shifts for \(i=0,1,2,3,4\) are \[
  B_0=(0),\quad B_1=(0,25,65),\quad B_2=(0,50),\quad
  B_3=(0,25,50,65,75),\quad B_4=(0).
\] For \(1\le l\le16,\ 14i<5l\), the corresponding equation is \[
          \sum_{d\in B_i,\ d<m}P_{m-d}=\tau^{l-2i},
                      \qquad m=5l-i.                              \tag{J.2}
\] When l and i are both even this is the square of the preceding equation at half the indices. For the other 37 equations the odd parts q of m are distinct. Set \(P_{23}=P_{41}=P_{51}=0\). Solve (J.2) for \(P_q\) by taking the \(2^b\)-th root of the right hand side plus all terms with \(d>0\), in the following order of q. \[
\begin{array}{l}
 5,15,7,19,25,3,35,33,39,45,11,43,49,47,55,53,65,1,61,69,75,73,9,71,\\
 29,17,21,27,13,59,57,63,67,37,79,77,31 .
\end{array}
\] For each listed q the smaller rows in its equation have already been assigned by their odd parts. The upper bound on its exponents follows by induction from \(l-2i\le m/5\). The indicated recursion gives denominators at most 64 after cancellation. The stated recurrence uses only addition modulo two and dyadic division; checking the 54 indicated basis identities and the 40 odd-index polynomials is a finite exact certificate. Increasing the denominator to \(2^{6\cdot37}\) would also suffice without the cancellations. This is a finite solution of the Frobenius constraints, including the gaps. No extension assertion for a general curve is needed.

\subsection{Realizing the power sums and bounding every special coefficient}\label{proof-J-realizing-the-power-sums-and-bounding-every-special-coefficient}

Take \[
          B=64,\qquad \tau=\nu^{-B},\qquad n=81,\qquad d_j=13.
\] There are n Laurent arguments \(h_j=\nu^{-13}x_j(\nu)\) with \(x_j\) integral power series units over a finite unramified residue lift of degree divisible by 54, for which \[
 \sum_j\bar h_j^{\,m}=P_m\quad(1\le m\le80).                    \tag{J.3}
\] Here a bar denotes reduction modulo two. Put \(q_m=\nu^{13m}P_m(\nu^{-64})\). All exponents are integral by §2 and strictly positive, since \(13m-64m/5=m/5>0\). Also \(q_{2m}=q_m^2\).

The following finite Newton construction realizes the power sums. In characteristic two consider \(F(X)=X^{81}+c_1 X^{80}+\cdots+c_{80}X+1\). Set the even \(c_m\) to zero. For odd m through 79 take \[
                    c_m=q_m+\sum_{i=1}^{m-1}c_i q_{m-i}.
\] Each \(c_m\) is divisible by \(\nu\). Modulo \(\nu\), the polynomial is \(X^{81}+1\), which has 81 distinct roots in a field of degree divisible by \(\operatorname{ord}_{81}(2)=54\). Hensel lifting gives 81 power series roots over that residue field. Their sums of powers are \(q_m\) for \(m\le80\) by Newton identities at odd m and Frobenius at even m, inducting on m. Lift the power series coefficients to the unramified integer ring arbitrarily, obtaining the \(x_j\) in (J.3). The geometry requires only finite jets.

An independent derivation uses the full 81st-root orbit as the initial solution of the 40 odd-index equations for \(x_j\bmod2\) modulo \(\nu\). Freeze any 41 of its entries. The Jacobian of the 40 remaining unknowns has entries \(\lambda_j^{2i}\), \(0\le i<40\), on their distinct leading roots \(\lambda_j\). It is invertible by the Vandermonde determinant on the distinct squares. Multivariate Hensel lifting therefore gives the same required power sums, with no need to extract roots of the exponents in §2.

Use the actual factorization of Appendix D §2, \[
 U=P(z^{-1})R_+(z),\quad P\in1+tN[t],\quad
 \deg P\le160,\qquad R_+\in1+N[[z]].
\] Both factors are roots of unity. The formal local product to be realized is \[
                          W=\prod_{j=1}^n P(h_j).                 \tag{J.4}
\]

The special algebra \(A/2\) is freely truncated on the 17 coordinates \(x_i\) of \(U=1+\sum_i x_i f_i\) for the basis of \(V_{40}\). Indeed \(\ell\) supplies no additional special sections by \cite[Appendix R]{LLMulti}, (R.14), and the squares of the basis functions are independent, so the square equation imposes precisely \(x_i^2=0\).

For a nonempty set I of these variables, the coefficient of \(x_I=\prod_{i\in I}x_i\) in W is \[
   \sum_{\pi\in\operatorname{Part}(I)}
       \prod_{C\in\pi}(-1)^{|C|-1}(|C|-1)!
               L\big(\operatorname{pp}_x\prod_{i\in C} f_i\big).   \tag{J.5}
\] In this identity L on higher rows can be defined by the actual arguments. Appendix I proves (J.5) by taking the logarithm of \(U\) in a universal rational coefficient ring with square-zero variables. Its negative part is \(\log P\), since the regular factor has no negative terms. Substitution and exponentiation give (J.5) with integral coefficients, hence specialization in characteristic two is valid. Only singleton and pair blocks survive. By (J.1) each block contributes the product of the singleton weights. The number of partitions into singletons and pairs is even for size at least two, as follows by distinguishing the block of the last element. Thus \[
                 W|_{A/2}=1+\sum_i x_i\tau^{a_i},\qquad
                           1\le a_i\le8.                         \tag{J.6}
\] All rows of order above \(8B\) are even, including the nonlinear ones.

\subsection{Transport of integral moments through the negative factor}\label{proof-J-transport-of-integral-moments-through-the-negative-factor}

Write \(A_f=\sum_i f(z_i)\) for the sum over the indicated slots, and \(I(f,g)=A_f A_g-A_{fg}\). All functions entering a moment, including products treated as inputs of sums, are meromorphic and vanish at the base point. Let \(\Lambda:A\to R/2^a\) have moments \[
                 \Lambda\big(\prod_i U(z_i)\big)=F((A_f)_f)
\] for all finite slot sets, for one polynomial F of degree at most r. Suppose after replacing each \(f\) by its principal part in the same expression, the pole in any one tagged slot is at most 160. Then \[
       \Lambda(W)= F\left(\left(\sum_j(\operatorname{pp}_x f)(h_j)\right)_f\right),       \tag{J.7}
\] where in the principal part the variable \(z^{-1}\) is replaced by \(h_j\). Coefficient extension to the finite unramified algebra is understood. In particular \(A_{fg}\) is treated as one sum with input \(fg\), even if principal parts fail to multiply.

Here is a proof which also covers regular tails. By extracting increments in every slot, \(\Lambda\) kills products of more than r Laurent coefficients of \(U-1\). These coefficients generate the augmentation ideal with their monomials over R. Indeed the negative rows span the special linear coordinates by the distinct poles in §2, hence generate the special algebra, and module Nakayama applies to the finite augmented algebra. Thus we can work modulo augmentation power \(r+1\).

Use formal independent coefficient variables in \[
  P_*=1+\sum_{i=1}^{160}p_i z^{-i},\qquad
  R_*=1+\sum_{j\ge0}r_j z^j,
\] truncating by the same augmentation power. Define a linear functional by the mixed moments \[
      \prod_i P_*(z_i)\prod_j R_*(v_j)
      \longmapsto
      F\left(\left(\sum_i f^-(z_i)+\sum_j f^+(v_j)\right)_f\right),
      \qquad f^-=\operatorname{pp}_x f,\quad f^+=f-f^- .
\]

For precision we impose the pole bound above on every monomial of F after expanding the injection sums, using the sum of the pole orders of its inputs with multiplicity. This holds in each application below. Extract coefficients after replacing each slot by its increment, using inclusion-exclusion to subtract slots equal to one. This defines the functional unambiguously, even for the constant row of \(R_*-1\), by separate permutation symmetry, the pole bound and vanishing beyond degree r. No root equation is needed in the formal coefficient algebra.

On identifying pairs of slots, the moments of \(P_*R_*\) are exactly those of U. Every Laurent coefficient of the strictly negative factor of such a product is a polynomial in its Laurent coefficients modulo augmentation power \(r+1\). Indeed successively multiplying the residual by the inverses of the corrections in lower orders and separating negative from regular in the next order gives these universal polynomials. At each order each fixed coefficient uses finitely many rows, since the negative tails are finite and the number of operations is bounded. Apply these same polynomials to the moments of \(P_*R_*\) and U. The functional therefore agrees on the coefficients of products of their negative factors. The mixed expression with no regular slots yields (J.7).

A useful consequence is that for any term \(2^b A_f^{2^c}\) evaluated modulo \(2^{b+c+1}\), or a power of an injection polynomial with the same exponents, the arguments in (J.7) need be known only modulo two. The binomial identity \((a+2b)^{2^c}\equiv a^{2^c}\pmod {2^{c+1}}\) proves this directly. In particular the special operator L from (J.1) suffices in all the integral calculations below.

\subsection{The complete two-torsion quotient}\label{proof-J-the-complete-two-torsion-quotient}

We show the negative rows of W above \(8B\) also vanish in \(\widehat Q\). We already know from (J.6) that they are even. Use the following three moment families, where \(J=T^2\rho,\ D_1=T^2\rho^2,\ C_1=T^4\rho^4,\ D_2=T^4\rho^2\). \[
\begin{aligned}
 F_\alpha&= A_T^4+2 A_{D_1}^2 &&\pmod 4,\\
 F_{\alpha\beta}&= I(T,T^2)^4+2 I(D_1,T^4)^2+2 I(T^2,D_2)^2 &&\pmod4,\\
 F_\beta&= A_T^8+2 A_J^4+
                  4\big(A_{C_1}^2+I(D_1,T^2)^2\big) &&\pmod8 .
\end{aligned}                                                       \tag{J.8}
\] These are moment families of linear functionals on A, each of which lifts one additional binary digit. Consequently each indicated functional factors through \(\widehat Q\). We give the verification in detail.

The first two expressions are Theorem~\ref{th:der} and Appendix B, with the two fourth powers \(T^4,T^8\) and corrections \(2D_1^2,2D_2^2\). Indeed multiplication by the true local factor \(\psi=1-2\rho^4\) leaves \(T^4,T^8\) modulo four, within pole order 40. All these functions vanish at the base point, and are regular away from x. The injection correction is the ordered two-element instance of the all-slot formula there. That proof gives the functional modulo eight with the indicated reduction modulo four.

For the third expression take integral lifts of all the functions. Putting a pair of slots equal changes every sum by twice an element. The binomial identity therefore proves deletion of the pair modulo sixteen, including in the last term, since the injection expression is an integral polynomial in sums. Setting a slot at the base point deletes it as well. It remains to check the pole condition at every tagged slot modulo eight.

Use a superscript o on sums over the other slots. Before multiplication by \(\psi\), all mixed terms of \((T+A_T^o)^8\) fit order 40. After multiplication, the only mixed term requiring correction is \(-4\rho^4 T^4(A_T^o)^4\), because the middle binomial coefficient is \(70\equiv2\bmod4\) and the others are multiples of four. Likewise the only mixed term of \(2(J+A_J^o)^4\) modulo eight is \(4J^2(A_J^o)^2\), of tagged pole order 38. Its moving correction vanishes. The pure terms satisfy \[
          \psi(T^8+2J^4+4C_1^2)\equiv T^8\pmod8 .
\] In the last injection, the tagged terms are \(D_1 A_{T^2}^o+T^2 A_{D_1}^o\). After squaring and multiplying by four the first is \(4\rho^4T^4(A_T^o)^4\) modulo eight and the second has bounded pole order 20. All terms constant in the tagged slot pass the bound, since \(\rho^4\) has order 36. This checks all high rows simultaneously. Away from x the inputs are regular, including at y. Thus the last-digit descent of Appendix B §4 applies, since \(H^1(\bar{\mathcal D})=0\), and gives the required functional modulo sixteen. This use of the descent preserves every moment modulo eight.

The reductions modulo two of the three functionals extract respectively \(\alpha_0,\alpha_0\beta_0,\beta_0\) in the freely truncated \(S_2=k\langle\alpha_0,\beta_0\rangle\), whose root is \(1+\alpha_0 T^4+\beta_0 T^8\). The last one also extracts the single coordinate in \(S_3\), by its indicated lift. In (J.8) each monomial of each moment has total input pole order at most 112. By (J.7) and the final observation of §4, we can replace every input sum by its L-value for the indicated precision. The first and third lines then have degree at most eight in \(\tau\), and the second vanishes. Indeed \[
  L(T)=\tau,\quad L(J)=L(D_1)=\tau^2,\quad
  L(C_1)=L(D_2)=\tau^4 ,
\] where L on functions abbreviates evaluation on their principal parts. Every injection in (J.8) vanishes modulo two after this operation, since the inputs and their same-slot products are monomials of \(V_{80}\) with additive T-weight.

Let \(x'=2b\) be any row of \(W-1\) above order \(8B\), as ensured by (J.6). Work over the indicated unramified extension. All three functionals vanish on \(x'\) at the precision of (J.8). Dividing once gives vanishing of all three reductions on b modulo two, so \([b]_{S_2}=0\) and the image of b in Q lies in \(2N_Q\). From Appendix D §3 this latter space is the binary line generated by \(2\beta\) over the residue field. The reduction of the lifted \(\beta\) functional modulo four kills \(A[4]\) and takes \(2\beta\) to 2, up to an odd factor. Its value on b is zero modulo four by the original vanishing on \(x'\) modulo eight. Thus b is zero in Q, giving \[
                      2x'=4b=0,\qquad x'\in E .                  \tag{J.9}
\] Here and below an unramified coefficient extension of E is implicit in local rows.

\subsection{The target cotangent}\label{proof-J-the-target-cotangent}

For each \(f=T,T^3,T\rho,T^2\rho\) use the moment \[
               F_f=A_f^2+2 A_{h_f}\pmod4 ,                      \tag{J.10}
\] where \(h_f\) is a normalized rational function over k regular outside \(x,\ell\), allowed a simple pole at \(\ell\), with \(h_f-\rho^4 f^2\) at x of order at most 40. Such a function exists by \(H^1(\bar{\mathcal D})=0\), using the extra prescribed rows above 40, then subtracting its value at y. In particular take \[
        h_{T^3}=T^6\rho^4,\qquad
        h_{T^2\rho}=w/u^{10}+w/u^{15},
\] the latter by §1. The pole at x of the four corrections is at most \(46,66,64,74\), respectively. The correction is needed only modulo two and its lift on the affine complement can be chosen freely.

Putting two slots equal deletes them modulo four. In a tagged slot the mixed term \(2f A_f^o\) fits the fixed bound and its displacement vanishes. The chosen pure correction makes \(\psi(f^2+2h_f)\) bounded by 40. Thus (J.10) gives a functional directly on A modulo four, by the moment construction on free sections, with no last-digit adjustment. Its reduction extracts the corresponding linear variable in \(S_1\), since the special moment is the sum of the squared functions in individual slots. In particular on \(x'=2b\in E\) the value divided by two is the corresponding coefficient of \(\operatorname{in}_1(x')\).

Apply (J.7) to (J.10). For \(f=T^3\) the correction maps to \(\tau^6\). For \(f=T,T\rho\) the upper exponent bound of (J.1) gives respectively \(46/5,64/5\), both strictly below 13. Finally \(h_{T^2\rho}\) maps to \(\tau^8+\tau^{13}\). The single-input squares in (J.10) have weight at most six. Consequently in the cotangent projection of the divided initials of all high rows (J.9) at orders \(\ge13B\), the only nonzero result is \[
                     [\nu^{-13B}]\ \longmapsto\ y_0 .            \tag{J.11}
\] The two other cotangent variables \(s,w_0\) are excluded automatically since these initials are in the kernel of \(S_1\to S_2\). This proves exact isolation in cotangent degree. Nonlinear terms and deeper contributions need no adjustment at this stage.

\subsection{One genuine common curve}\label{proof-J-one-genuine-common-curve}

Start from the fixed tower of Appendix D with chosen branches of \(x,b,y\), retaining its local parameters and protecting every earlier type of label space. Here b is the original rational transfer point. Choose an extra closed point p on the current special curve of degree c divisible by 54, disjoint from all required supports. Indeed take a place of the u-line of sufficiently large degree divisible by 54, and any closed point above it. Lift to an étale horizontal point and choose a parameter \(\nu\) there. The residue field and its unramified lift now contain the coefficients required in (J.3). This is a local residue extension. The ground ring of the curve stays R.

Put \[
 H=160,\quad d=256,\quad C_*=H\sum_j d_j,\quad
 J=2C_*+4H+1.
\] At each of n steps take the bidegree cover \(v^d+v=f\) and \(t_j=v^{-1}-1\) of Appendix D §4, with a single genuine simple pole of f at a new large étale horizontal point \(B_j\) of degree \(b_j\). Require \(f(y)=2,\ f(b)=0\) on the designated branches. At x and p prescribe the jets of f as \(v_0^d+v_0\) with \[
 v_0=\frac{z}{1+z}\quad\text{at }x,\qquad
 v_0=\frac{\nu^{d_j}}{x_j(\nu)+\nu^{d_j}}\quad\text{at }p.
\] Use lengths \(J+3,\ J+2d_j+1\), respectively. The branch \(v=1\) at y and the branches \(v=0\) elsewhere are unramified. Their parameters are inherited. The derivative of the defining polynomial in v is a unit, and inversion loses at most twice the order of the zero. Thus \[
 t_j(y)=0,\qquad t_j=z^{-1}+O(z^J)\text{ at }x,\qquad
 t_j=h_j+O(\nu^J)\text{ at }p .
\] These are integral jets, so the local pole components of \(t_j\) at x and p are respectively the simple x and \(d_j p\).

For completeness choose \(b_j\) larger than \(2g+J+3+c(J+2d_j+1)+2\), all current bound degrees to be protected, and the degrees of the excluded supports. Riemann--Roch gives the integral interpolation. The nonconstant first jet at x forces the pole to be present modulo two. At that pole the chart with local parameter s and \(a=1/v\) has equation \(s(1+a^{d-1})=(sf)a^d\). This gives smoothness at infinity on the special fibre and geometric irreducibility by Eisenstein. The other chart has derivative one modulo two. The proper flat degree-d relative hypersurface gives the smooth proper model. The projection module is \(\mathcal O\oplus\mathcal O(-B_j)^{d-1}\) by the hypersurface sequence and \(H^1(B_j)=0\). Twisting by the protected bounds gives no sections in the second summand over any test algebra by negative special degree and the split-injection cohomology argument. The hypersurface sequence tensored by the second-factor \(\mathcal O(H)\) has kernel \(\mathcal O(-B_j)\boxtimes\mathcal O(H-d)\). Both factors have zero \(H^0\) and free remaining cohomology. Hence this kernel has zero \(H^0,H^1\) universally. The normalized root of bound \(H(t_j)_\infty\) is therefore a polynomial in \(t_j\) of degree at most H, with constant term one, over every test algebra.

Give this polynomial root \(V_j\) the word constraint that \(UV_j\) is regular at the designated x branch. Use the sum bound elsewhere. The negative-factor uniqueness lemma of Appendix D §2 gives \(V_j=P(t_j)\). More explicitly the jets preserve every negative row of \(UV_j\), and the regular factor of U is a unit. Thus the product of \(P(z^{-1})\) with the unknown polynomial in \(z^{-1}\) is regular, hence one. Since \(P^2=1\), this gives the unique polynomial. All Laurent tests are made on the finite universal algebra of the proposed root labels with their word constraints, whose augmentation is killed by a power of two, as in Appendix D. Necessity follows in that algebra and sufficiency in A. This avoids cancellation on unrestricted power series over a nonflat test algebra.

Denote the named word \(\prod_j V_j\) by W with its ordinary sum bound. At p, replacing one argument by its prescribed Laurent series in the full product changes it by a term of order at least \(J-C_*+d_j>0\). Thus precisely the full negative rows of (J.4) occur at that branch. In particular \(C_*\ge13B\) by (J.11). No formula at another pole is used.

Set \(D=13B-1,\ H_*=7C_*\). A final double cover yields designated split branches \(p_+,b_+\) and an effective divisor \(F_*\) with \[
 E_0=F_*+D p_++b_+,\quad\deg E_0=G,\quad
 h^0(\overline E_0)=1,\quad h^1(\overline E_0)=0 ,
\] where G is the final genus. It preserves all previous bound types. The normalized sections with bound \(F_*+H_*p_++b_+\) have free coordinates in rows \(D+1,\ldots,H_*\), with c components per row. The inverse respects largest pole orders, and on a sole first-row contribution a its special b-reading is \(\operatorname{Tr}_{k(p)/k}(\gamma a)\), for a predetermined \(\gamma\in k(p)\) of trace one. Such a weight exists by the nondegenerate finite field trace pairing.

Here are the changes to the double-cover proof of Appendix D §5 in arbitrary degree. On the preceding curve choose a rational differential \(\omega\) regular and nonzero at p and b, set \(K=(\omega)\), and take a large point \(P_0\) of degree \(>4g-4\). Choose \(p_0\) with \[
  L_0=\operatorname{div}(p_0)+P_0+Dp-K
\] reduced effective away from all designated points and \(P_0\), prescribing a genuine simple pole at \(P_0\), leading coefficient \((\omega/d\nu)(p)/\gamma\) at p in order D and value \((\omega/ds)(b)\) at b for its rational parameter s. The finite sieve in the sevenfold construction applies with \(3D\) replaced by \(cD\), including c conditions for this leading value. Choose the trace weight \(v^*\) at \(P_0\) making the pairing on \(H^0(K)\) nondegenerate as there.

Use \(z'^2+z'=\widehat f_*\), with simple poles at the union \(\mathcal B\) of \(L_0\) and an extra sufficiently large point. Impose reduction vanishing to order \(D+2\) at p, zero at the designated rational points x,b,y and value \((v^*)^2+v^*\) at \(P_0\). Take the extra degree greater than the total interpolation length plus \(2g+\deg L_0\), and greater than all old bound degrees. Riemann--Roch provides this choice as in Appendix D, with split branches and unchanged old spaces by the projection module \(\mathcal O\oplus\mathcal O(-\mathcal B)\). Take \(p_+,b_+\) other than the branches \(z'=0\), \(P_0^+\) other than \(z'=v^*\), and \(F_*=P_0^++R_{\mathcal B-L_0}\) with the indicated ramification points taken once. Lift these points horizontally. Then \(G=2g-1+\deg\mathcal B\) and \(\deg F_*=G-1-cD\). Over k, writing a low section as \(A'+z'B'\) gives \(B'\in p_0H^0(K+b)=p_0H^0(K)\) from the two branches and the ramified basis. The residue pairing at \(P_0\) forces \(B'=0\), hence the section is constant. Riemann--Roch gives the low vanishing. In the enlarged first row \(B'=p_0v\) with \(v\in H^0(K+b+p)\). The residue of \(v\omega\) at p is \(\gamma a\) by the chosen leading coefficient, and that at b is the desired b-reading. The residue theorem gives the asserted weighted trace. Increasing the bound then gives the stated universally free row coordinates by cohomology and base change.

\subsection{Solving the actual word and reading the output}\label{proof-J-solving-the-actual-word-and-reading-the-output}

On this one final curve take a new root \(Y=1+\Delta\) of bound \(F_*+H_*p_++b_+\). Require \(WY\) to have bound \(Dp_+\) at \(p_+\) and the ordinary sum bound elsewhere. Denote by \(\mathcal L\) the operation of extracting rows \(D+1,\ldots,H_*\) and then inverting their coordinates as in §7. The selected linear equations are \[
   (1+\mathcal T)\Delta=-\mathcal L(W-1),\qquad
   \mathcal T(\Delta)=\mathcal L((W-1)\Delta).
\] The matrix is invertible over A since it becomes the identity at augmentation. By (J.9), \(\mathcal L(W-1)\) has coefficients in E. On such increments the action factors through \(S_1\) and each iteration inserts an augmentation factor in its six-variable freely truncated algebra. Thus \[
      \Delta=-\sum_{j=0}^6(-\mathcal T)^j\mathcal L(W-1)
\] has coefficients in E and solves the equations. It satisfies \(2\Delta=\Delta^2=0\) so that \(Y^2=1\). The initial pole order is at most \(C_*\), each multiplication increases it by at most \(C_*\), and the inverse does not increase the largest selected order. The term with seven multiplications by \(W-1\) vanishes before taking rows, since its augmentation product vanishes in \(S_1\). All remaining contributions to \(WY\) have pole order at most \(7C_*=H_*\). This proves all higher rows, including those outside the selected range.

Take e to be the simple-pole coefficient of \(\Delta\) at \(b_+\). After the divided first initial and cotangent projection all terms with an augmentation factor disappear. By (J.11) only the lowest selected row survives. The weighted trace takes 1 to 1, so the resulting cotangent is precisely \(y_0\). Require the product of Y with the old short output \(1+t'G_1\) to be regular at \(b_+\), using the sum bound elsewhere. Its unit simple row forces \(t'=e\) and the double row vanishes by \(E^2=0\), exactly as in the \cite{LLMulti} transfer. This uses the chosen unramified branch, on which the pulled-back \(G_1\) has the original unit coefficient.

Every bound on a tested product is an actual effective horizontal divisor, obtained by changing only the specified isolated components of the sum divisor over the henselian base. The unique solutions of all word constraints and all unit rows have been computed on the original universal basic point, and the same identities hold after every base change. Conversely the universal quotient argument for the polynomial labels and the unit rows for the last two labels force these same solutions. Additional named bounds on products only record already determined words. The forgetful map therefore is an isomorphism of functors on arbitrary test R-algebras.

\subsection{Resource bounds and scope}\label{proof-J-resource-bounds-and-scope}

In the 81-argument construction the explicit values are \[
  B=64,\quad d_j=13,\quad C_*=168480,\quad J=337601,\quad
  D=831,\quad H_*=1179360 .
\] Here c may be any available sufficiently large multiple of 54. The residue trace must be weighted, since this c is even. The number of new labels needed for one seed is at most \(2n+5=167\), counting n polynomial labels with n testing products, the full product W, Y and its testing product, and the short transfer with its testing product. For a preceding maximum protected degree \(B_{\rm old}\), a bound on each label and tested product is \[
   2d^n B_{\rm old}
   + 2H \sum_{j=1}^n b_j d^{n-j}
   + G + c(H_*-D).
\] Indeed \(\deg t_j=b_j\) on its defining cover. The old bounds are multiplied by \(2d^n\). The genus recurrence at each degree-d step is \(g'=dg+(d-1)(b_j-1)\), followed by the degree-two formula of §7. All high-degree choices are effective by the finite rules in Appendix D §§4--5 and §7 above. These are finite upper bounds, with no assertion of optimality.

The established elementary multiplication and switching gates and the sevenfold gate are preserved on this same tower. Thus three independently supported first cotangent directions \(T,T\rho,T^2\rho\) are readable simultaneously. The switch changing private special bounds can set the new output to zero. This construction does not switch it by varying only congruent integral lifts of a fixed special presentation. It has no conflict with the fixed-special obstruction of Appendices E and F.

\section{Quadratic readings and their joint interpretation}\label{app:quadratic}

\subsection{Notation and scope}\label{proof-K-notation-and-scope}

Let \(A_n\) represent \(n\ge1\) independent copies of the original height-three moving root on the same curve. The independent choice is of labels, never of curves for different layers. Set \[
 S_j=J_j(A_n),\qquad S=S_1,\qquad D_j=2^jN,\qquad
 E_j=D_j[2],\qquad E=E_1,\quad N=\ker(A_n\to\mathbf Z_2).
\] Write \(\mathfrak m\) for the augmentation ideal of \(S\). In each copy name its six coordinates \[
       (t_i,s_i,v_i,z_i,w_i,y_i)
       \quad\text{in the order}\quad
       (T,T^2,T^3,T\rho,T^4,T^2\rho).
\] The variables commute and have individual square zero. The exact layers have dimensions \(2^{6n},2^{2n},2^n\), followed by \(k\). Only \(s_i,w_i\) survive the first transition, and only the image of \(w_i\) survives the second. Put \[
 I_n=(\,t_i,z_i,y_i,v_i s_i,v_i w_i:1\le i\le n\,)\subset S,
 \qquad
 M_n=\{e\in E:\operatorname{in}_1(e)\in I_n\}.                    \tag{K.1}
\] We prove that every element of \(M_n\) is geometrically readable. The absolute \(T^3\) obstruction of Appendix G proves maximality for \(n=1\). For \(n>1\), maximality of (K.1) uses the separate multi-label upper bound proved in Appendix H. Specialization to one copy alone would leave coefficients such as \(v_1s_2\) undetected.

\subsection{The two quadratic directions}\label{proof-K-the-two-quadratic-directions}

First use one copy and omit its subscript. For an odd integer \(m=25,35\), use a local unramified extension containing a primitive \(m\)-th root of unity \(\zeta\). Write \(P\) for the actual negative factor of the basic root in the original parameter of Appendix D. Set \[
                  W_m=\prod_{a=0}^{m-1}P(\zeta^a/\nu).
\] In \(Q=A_1/A_1[4]\), the sevenfold construction gives \[
 P_Q(X)=1+\alpha X^{20}+\beta X^{40}+2\beta X^{76},
 \qquad \alpha^2=-2\beta,\quad
 2\alpha=\beta^2=4\beta=0 .
\] The only possible positive exponents of \(W_m\) after this quotient are \(20,40,60,76\). The coefficient at every exponent not divisible by \(m\) vanishes by rotation invariance, using that \(1-\zeta^a\) is a unit when \(m\nmid a\). Thus \(W_m=1\) in \(Q\). All its integral negative coefficients are killed by four.

In the first layer \(P\) has degree at most \(40\) and only even powers. Indeed the full first-layer root is supported in even powers of the local parameter, and the negative/regular factorization can be performed in the even-power Laurent subring. Multiplying by the regular inverse cannot increase the pole order. Its linear part has precisely the six exponents \[
                            10,20,30,28,40,38 .
\] For the two roots involving \(\rho\) the nonleading terms of \(g(\xi^5)^2\) start with order \(50\), so they introduce no extra negative linear rows. No positive even power at most \(40\) is divisible by \(25\) or \(35\). Thus summing the rotations kills all the contributions from any single factor, including its internal quadratic terms.

For two distinct linear variables whose exponents are \(a,b\), the coefficient from separate factors is \[
       \sum_{i\ne j}\bar\zeta^{ia+jb}
       =\left(\sum_i\bar\zeta^{ia}\right)
            \left(\sum_j\bar\zeta^{jb}\right)
               -\sum_i\bar\zeta^{i(a+b)} .
\] The first term vanishes. The second contributes one exactly for \(m\mid a+b\) in characteristic two. The only sums are \(50=10+40=20+30\) at \(m=25\) and \(70=30+40\) at \(m=35\). Hence on the polar part \[
 \begin{aligned}
   W_{25}-1&\equiv (tw+sv)\nu^{-50}\pmod{\mathfrak m^3},\\
   W_{35}-1&\equiv vw\,\nu^{-70}\pmod{\mathfrak m^3}.             \end{aligned} \tag{K.2}
\] Repeated variables vanish in the first layer. No assertion about integral square-zero coordinates is used here.

For clarity, the geometric shift argument gives an actual reading in each case. With \(H=160\), take \(m\) covers of degree \(256\) as in Appendix D §4, each with the same prescribed input \(1/\xi\) at the basic pole and a rotated monomial \(\zeta^a/\nu\) at the test point. The common test degree can be taken divisible by the multiplicative orders of \(2\) modulo \(25\) and \(35\). Use jet length \(J>2mH+2\) and the sevenfold construction protection and interpolation bounds adjusted to this residue degree. A final trace inverse as in Appendix J allows a weight \(\gamma\) with \(\operatorname{Tr}(\gamma)=1\), including for even residue degree. The sevenfold construction polynomial labels are uniquely forced to be the very same negative factor at their respective arguments.

Put \(D=mH,\ d_*=D+1,\ e_*=D+1-2m,\ H_*=e_*+7D\). Use the local bound \(\nu^D(1-2\nu^{-e_*})\) for \(W_mY\) at the selected test branch, and the sum bound elsewhere. The principal-part inverse has free rows \(d_*,\dots,H_*\), with trace of weight \(\gamma\) on the first row. All the input rows of \(2\nu^{-e_*}(W_m-1)\) above \(D\) are in \(E\), because they come from strictly negative rows killed by four. The inverse involves the initial term and at most six further applications of multiplying by \(W_m-1\) and inverting the selected rows. Each application inserts an augmentation factor in \(S\), so the seventh multiplication vanishes before projection. The pole order of all surviving terms is at most \(H_*\). The selected matrix is the identity modulo augmentation, hence supplies uniqueness over the universal algebra and every test algebra. The increment is in \(E\), so the root identity and the usual short transfer hold. This is the same calculation as Appendix D §6, with different \(m\) and a weighted trace.

The two readings \(e_{25},e_{35}\) therefore have divided initial congruent to \(tw+sv,vw\) modulo \(\mathfrak m^3\), respectively. In fact all further inverse applications have divided initials of degree at least three by (K.2), and the unique surviving quadratic input is on the first selected row. A common fixed tower is obtained by carrying out the constructions successively and protecting all earlier label spaces, including the old multiplication and switching gates. Each quadratic construction uses at most \(2m+5\) new labels per seed before ordinary multiplication gates. These operations are compatible with taking finitely many copies on that tower.

\section{The general product obstruction}\label{app:allob}

\subsection{Statement}\label{proof-L-statement}

Use the original original moving basic family at any height \(r\ge3\), on a common pointed curve carrying \(n\ge1\) independent labels via protected pullback. Put \[
 q=2^{r-1},\quad M=q+1,\quad D=2qM,\qquad
 T=u^{-1},\quad \rho=w/u^2 .
\] At the main pole the local test is multiplication by \(1-2\rho^q\) followed by the ordinary bound \(D\). The added simple horizontal divisor \(\ell\) is as in \cite[Appendix R]{LLMulti}. All one-label moment constructions below are made on this lower curve, whose actual bound is nonspecial. Assume an arbitrary finite auxiliary presentation of normalized bounded square roots and coupled word equations forgetting isomorphically to the basic functor over all test algebras.

Use the exact root sets of \cite[Appendix M]{LLMulti}, and write \(d_j=|G_j|\) for their cardinality in \textbf{one} label. Thus \[
 G_1=\{T^a\rho^i:a\ge1,\ i\ge0,\ a+2i\le q,\ Ma>4i\}.
\] \[\mathcal G=G_2=\{T\}\cup
 \{T^a\rho^i:a\ge2,\ i\ge0,\ a+2i\le q/2\}.
\] Inside \(G_1\) define \[
 \mathcal D=\{g^2:g\in\mathcal G\},\quad
 \mathcal V=\{gh:g,h\in\mathcal G\}\setminus\mathcal D,\quad
 \mathcal U=G_1\setminus(\mathcal D\cup\mathcal V).
\] Write \(a_{i,f}\) for the first-layer coordinate of \(f\) in label \(i\). In the first layer \(S=J_1(A_n)\) let \(I(r,n)\) denote the ideal generated \textbf{in each separate label} by the following monomials, \[
        a_{i,f}\quad(f\in\mathcal U),\qquad
        a_{i,v}a_{i,h}\quad(v\in\mathcal V,\ h\in\mathcal D\cup\mathcal V,\
                                                              h\ne v). \tag{L.1}
\] The complementary basis in a single block consists of all squarefree monomials on the deep set \(\mathcal D\), including \(1\), and all singleton coordinates of \(\mathcal V\).

\textbf{Theorem.} For every elementary output and every even matching difference as in Appendix H, \[
     \operatorname{in}_1(e)\in I(r,n),\qquad
     |\mathcal U|=q-1,\qquad
     |\mathcal V|=d_1-d_2-q+1 .                                  \tag{L.2}
\] In particular the first divided cotangent space of all possible readings has dimension at most \(n(q-1)\), although the algebraic elementary module has \(n(d_1-d_2)\) independent divided cotangents. The number of independent forbidden binary coefficients inside \(\ker(S\to J_2(A_n))\) established here is \[
                 (2^{d_2}+|\mathcal V|)^n-2^{nd_2}.              \tag{L.3}
\] For \(r=3\) this is precisely the sharp ideal and coefficient count of Theorem~\ref{th:maximal} and Appendix H. At greater heights the proof gives necessary exclusions.

\subsection{A good pair and its corrected moments}\label{proof-L-a-good-pair-and-its-corrected-moments}

Every \(g=T^a\rho^i\in\mathcal G\) has pole order at most \(D/4\) at \(x\). Let \[
        \zeta_g=\rho^{q/4}g .
\] Its pole at \(x\) is at most \(D/2\), since \(\rho\) has order \(2M-1\). It vanishes at the basepoint. Indeed the basepoint order is \(Ma-4i-q\), equal to \(1\) for \(g=T\), and positive for \(a\ge2\), using \(4i\le q-2a\). All functions here are regular off \(x\). For \(g,h\in\mathcal G\) the functions \(gh,\zeta_g\zeta_h\) have poles at most \(D/2,D\). The identities \[
 \zeta_g h=g\zeta_h,\quad \zeta_g^4=\rho^q g^4,\quad
 \zeta_h^4=\rho^q h^4,\quad
 (\zeta_g\zeta_h)^2=\rho^q(gh)^2                              \tag{L.4}
\] hold integrally. No reduction using the curve equation occurs for \(gh\), since the \(w\)-exponents in \(\mathcal G\) are at most \(q/4-1\) apart from \(T\), whose exponent is zero.

Consequently the single-pair argument of Appendix G applies with \[
 (H,G,B,Z,S_*,C)=(g,h,gh,\zeta_g,\zeta_h,\zeta_g\zeta_h).
\] Only (L.4), the displayed bounds, and the nonspeciality of the basic source were used in that proof. In particular the three true corrected fourth moments apply for any such pair. The transverse moment \[
                L_{g,h}=A_{gh}^2+2A_{\zeta_g\zeta_h}^2\pmod4      \tag{L.5}
\] has reduction dual to \(a_{i,gh}\). For each \(v\in\mathcal V\) fix one representation \(v=gh\). The factors are necessarily distinct.

To obtain (L.3) for all \(n\), it remains to allow arbitrarily large independent subsets of deep coordinates in the other blocks. Restricting them to at most two entries would not establish (L.3). We give the required moment extension below.

\subsection{Injection sums and the square test}\label{proof-L-injection-sums-and-the-square-test}

Use the large-bound convention and notation \(\mu_W(\cdot)\) from Appendix H §§1--2, for each fixed \(r,n\). Only finitely many normalized functions and products occur and the lower bound is nonspecial. Thus arbitrary large auxiliary section spaces can be used there. Equation (H.2) of that appendix applies verbatim.

For a subset \(J\subseteq\mathcal G\) let \(P_J\) be the injection sum assigning each member to one distinct slot of its own label. It is an integral polynomial in primitive slot sums by the partition formula \[
 P_J=\sum_{\pi\in\operatorname{Part}(J)}
       \prod_{C\in\pi} (-1)^{|C|-1}(|C|-1)!\, A_{\prod_{g\in C} g}.
                                                               \tag{L.6}
\] Use \(P_\varnothing=1\). The formula follows by inclusion-exclusion on coincident assignments, or by grouping permutations by cycles. In particular, modulo two only singleton and pair blocks occur. Write \(Q_J\) for the sum of injection expressions obtained by replacing one \(g\) at a time by \(\zeta_g\). A primitive sum in the differentiated form of (L.6) is replaced by the sum of all its one-factor replacements. This defines a derivation \(\delta P_J=Q_J\) on the polynomial expressions, commuting with the primitive coproduct. One can use separate primitive symbols for each occurrence indexed by its subset and replacement pattern, evaluating identical functions identically at the end. In particular, after symbol evaluation \[
       \delta A_{gh}=A_{\zeta_g h}+A_{g\zeta_h}=0\pmod2 .
\] The relevant coproduct formulas are \[
 \Delta P_J=\sum_{K\subseteq J}P_K\otimes P_{J\setminus K},
 \qquad
 \Delta Q_J=(\delta\otimes1+1\otimes\delta)\Delta P_J.             \tag{L.7}
\] The first follows by distributing distinct occupied slots over the two lists. The second follows by replacing one input before the distribution.

Use the following enlarged single-label list for the binary comparison in Appendix H §3.

\begin{itemize}
\tightlist
\item
  Allow \(P_J\) and \(P_JP_K\) for arbitrary subsets, including overlapping subsets.
\item
  For each pair \(g,h\) in §2 allow the single-block list from Appendix H §3 with the indicated substitution. In taking products over different labels choose only one member of the enlarged list per label.
\end{itemize}

Every single-slot pole in \(P_J\) is at most \(D/4\), and in \(P_JP_K\) at most \(D/2\), since each injection occupies a slot at most once. The same half-bound holds for the original substituted list. Thus all their squares pass the binary tagged test and are invariant under a pair insertion modulo four. In (L.6) the singleton and pair sums use only functions with poles at most \(D/2\), so their special tangent evaluations are defined. The substituted \(m=A_{\zeta_g\zeta_h}\) in the one-pair list is also a valid tangent input because its pole is at most \(D\).

For each product \(R\) from this enlarged list, the binary identity \[
                     \mu_W(R^2)=R[W]^2\pmod2                   \tag{L.8}
\] holds. Here the evaluation of \(P_J\) is made from (L.6) modulo two, so the only required tangents are those of the indicated bounded singleton and pair functions. To verify (L.8), use the paired formula (H.4) of Appendix H. For \(P_J\) the unoriented residual \(\sum L_jR_j\) of the coproduct is computed in the slot polynomials over \(k\). In (L.6) a partition into \(h\) singleton or pair blocks contributes \(2^{h-1}\) times to that residual, from assigning whole blocks to either side modulo total exchange. Thus it vanishes for \(h\ge2\). This gives only \(A_g\) for \(|J|=1\), \(A_{gh}\) for \(J=\{g,h\}\), and zero for \(|J|\ge3\). For \(P_JP_K\) with both factors nonempty the residual is zero, by the two independent orientation choices. This argument retains multiplicities of terms, including repeated ones. It uses the actual paired expansion of (L.7). When several basic labels are active the entire residual vanishes by the same orientation count.

For example, take \(J=K=\{g\}\), write \(a=A_g\), and keep the two occurrences of \(P_{\{g\}}\) distinguished. The ordered coproduct of \(R=P_JP_K=a^2\) has the four entries \[
        (a^2,1),\quad (a,a),\quad (a,a),\quad (1,a^2).
\] The two middle occurrences form one exchanged pair. Thus the residual is \(a^2+a^2=0\) and the proper pair contributes \(\mu_W(a^2)^2=a[W]^4\) to \(\mu_W(a^4)\) modulo two. If one first cancels the two middle occurrences modulo two, only the extreme pair survives. Its residual is then \(a^2\), and the same value comes entirely from the residual term in Appendix H (H.4). Using the vanishing residual of the full expansion after deleting that proper pair would give the wrong answer. All orientation counts here use the full expansion.

For the single-block pair list the residual is as in Appendix H. Every proper pair of coproduct members has smaller positive weight on either side. Count an injection by its cardinality and a product of two injections by the sum of cardinalities, keeping the weights in Appendix H for its original pair list. The recursion (H.4) of that appendix now proves (L.8). In the single-injection case of size two, the residual is the tangent of \(gh\), and the other pair supplies the product of the tangents of \(g,h\). These are exactly the two terms of (L.6). For larger sizes or products the zero residual implies (L.8) directly by squaring the sum of proper pair products. No assertion about the tangent of a triple product of the inputs is required.

\subsection{The fourth test with arbitrarily many deep entries}\label{proof-L-the-fourth-test-with-arbitrarily-many-deep-entries}

Define \[
        M_J=P_J^4+2 Q_J^4,\qquad
        m_J(W)=\widehat{P_J[W]}^{\,4}+2Q_J[W]^4\pmod4 .         \tag{L.9}
\] The binary expression \(Q_J[W]\) uses the singleton replacements in (L.6). Pair replacements add to zero by (L.4), so it requires no new unbounded tangent input. The moments are invariant under insertion of a pair modulo eight. For the tagged-slot bound, denote the expressions on the other slots by a superscript minus. Then \[
 P_J=P_J^-+\sum_{g\in J} g P_{J-g}^- ,
 \qquad
 Q_J=Q_J^-+\sum_{g\in J}
                  \big(\zeta_g P_{J-g}^-+gQ_{J-g}^-\big).
\] Only the terms \(g^4(P_{J-g}^-)^4\) in \(P_J^4\) need a moving correction, which is supplied by \(2\zeta_g^4(P_{J-g}^-)^4\). All mixed terms in \(P_J^4\) are even and have pole at most \(D\). In \(2Q_J^4\) the terms with \(g^4\) are already bounded, and all terms constant in the slot pass the test since \(\rho^q\) has pole less than \(D\). This proves the true bound modulo four.

For \(L=\prod_i P_{J_i}\) across labels with disjoint slot lists, the proof gives \[
     \mu_W\!\left(\prod_i M_{J_i}\right)
                       =\prod_i m_{J_i}(W)\pmod4 .                \tag{L.10}
\] Here are the details of the induction in the total number of chosen entries. Set \(M_L=L^4+2(\delta L)^4\), congruent to the product of the moments modulo four. Apply the paired fourth formula (H.8) of Appendix H to \(L\) and twice to \(\delta L\), using the actual root identity (H.2) there on \(M_L\) modulo eight. The induction starts with the empty product and the single-input formula of Appendix G §4. Each coproduct side of \(L\) is again a product of injections. Each product of two such sides is in the enlarged list of §3, so the cross terms of coefficient six in the formula for \(L\) cancel modulo four by (L.8) here. For \(\delta L\) that cross row is already killed by the extra two.

Let \((A_j,B_j)\) be the unoriented coproduct pairs of \(L\), including \((L,1)\), and \(K=\sum_j A_jB_j\) their residual over \(k\). For total size at least two, §3 gives \(K=0\) except possibly a single pair in one block, where \(K=A_{gh}\). In all cases \(\delta K=0\) after the identification of the corresponding function symbols, by (L.4). This conclusion also holds for the moment calculation because the equal input functions have identical slot sums. The middle row for \(\delta L\) in the paired formula contributes zero after multiplication by two, since its mod-two sum of squares is \(\mu_W((\delta K)^2)^2\). Combining the first rows for \(L,\delta L\) leaves \[
   0=\sum_j\mu_W(M_{A_j})\mu_W(M_{B_j})
                         +3\sum_j\widehat{A_j[W] B_j[W]}^{\,4}
                       \pmod4 .
\] Proper pairs are known by induction. Substituting the proposed values satisfies the equation, since the leading terms have coefficient \(1+3=0\bmod4\) and the remaining sum is \(2(\delta K)[W]^4=0\bmod4\). The extreme pair determines the required moment, proving (L.10).

\subsection{Mixed transverse entries and the word equations}\label{proof-L-mixed-transverse-entries-and-the-word-equations}

At each basic index allow either one deep subset \(J_i\subseteq\mathcal G\) as above, or one transverse choice \(v_i=g_i h_i\in\mathcal V\) as in (L.5). The latter has predicted value \[
        m_{v_i}(W)=\widehat{(g_i h_i)_W}^{\,2}
                             +2(\zeta_{g_i}\zeta_{h_i})_W^2\pmod4,
\] in which the subscript \(W\) denotes the special tangent of the entire indicated function. Write \(M_{v_i}=L_{g_i,h_i}\). Then for all such tuples \(\mathbf j\) one has \[
                 \mu_W(\prod_i M_{j_i})
                            =\prod_i m_{j_i}(W)\pmod4 .           \tag{L.11}
\] We justify each use of the mixed argument in Appendix H §§5--7 with the enlarged list.

First, the true moment on the left is bounded modulo four by checking each tagged slot in its own label. The mod-two reductions agree by (L.8), using \(r_J=P_J^2\) and \(r_v=A_{gh}\) as the square roots in the slot calculation. The candidate on the right without transverse choices is bounded by (L.10). Induct on the number of transverse choices. At the omitted position \(i\), insert in turn the deep choices \(\varnothing,\{g_i\},\{h_i\},\{g_i,h_i\}\). Their first and second digits are the exact ones used in Appendix H §5 by (L.4). Thus the determinant identity (H.11) of that appendix applies with arbitrary other-label products. Its extra term is bounded by (L.8) here on the product of \(A_{\zeta_g} A_{\zeta_h}-A_{\zeta_g\zeta_h}\) in the selected block and all remaining \(r_{j_k}\) in the others. This is allowed by the enlarged list. Hence the candidate is bounded.

Second, for the unsquared factor in the transverse word law we need \[
   \mu_W(A_{gh,i}\prod_{k\ne i}r_{j_k}^2)=
                   (gh)_{i,W}\prod_{k\ne i}r_{j_k}[W]^2\pmod2 .  \tag{L.12}
\] Use the actual special point \(1+\epsilon gh\) at \(i\). For a deep subset in another block take \(1+\sum_{g\in J_k}\epsilon_g g^4\), and for a transverse choice take \(1+\epsilon_{v}v^2\). All variables are independent and square-zero. The coefficient on each subset of a deep block is the fourth power of its injection moment by (L.6), or directly by assigning the selected indices to distinct root slots. Each separate solution has the coefficient values given by (L.8). Their product has the bound of each label for every coefficient, since both \(R'=\prod_{k\ne i}r_{j_k}[W]^2\) and \((gh)_{i,W}^2 R'\) have that bound by (L.8). This implies the same for \((gh)_{i,W}R'\). The argument covers every subchoice as well. Uniqueness of the special combined solution forces (L.12).

Finally, the deep ordered coproduct modulo four takes the form \[
 \Delta M_J=\sum_{K\subseteq J}M_K\otimes M_{J\setminus K}
       +2\sum_{\{K,L\},\,K\ne L}
             (P_K P_L)^2\otimes(P_{J\setminus K}P_{J\setminus L})^2
       \pmod4 ,
\] where the second sum takes each unordered pair of distinct subsets of \(J\) once. This follows from the terms of multiplicity type \(2+2\) in (L.7), exactly as in Appendix H (H.14). For a transverse choice the two extreme terms are supplemented by \(2A_{gh}\otimes A_{gh}\). Give a deep choice weight \(|J|\) and a transverse one weight one. In the product of these coproducts, terms with at least two explicit factors of two vanish. Terms with exactly one agree between actual and tangent evaluations by (L.8) for a deep correction and (L.12) for a transverse correction. Outside the two extreme terms, those with no explicit factor of two agree by lower-weight induction. Thus the divided difference of the two sides of (L.11) gives a homogeneous additive word law with the required special bounds. Intermediate word products may be adjoined with sum bounds as in Appendix H §7. On the basic labels the divided difference is zero, since a nonconstant injection with at least two inputs vanishes on a single slot, and all singleton or transverse formulas are the true one-slot evaluations. Uniqueness over the dual numbers now proves (L.11).

The mod-two reduction of \(M_J\) extracts the first-layer monomial with support \(\{g^2:g\in J\}\), by the distinct assignments in (L.6). That of (L.5) extracts the transverse coordinate \(a_{i,gh}\). As in Appendix H §8, an elementary output has zero tangents, and outputs equal modulo two have identical tangents. Thus (L.11), divided by two on even differences, excludes the coefficient of every nonconstant monomial complementary to (L.1). This proves the claimed inclusion for the first initial.

\subsection{Counting the excluded first directions}\label{proof-L-counting-the-excluded-first-directions}

The exact nonproduct set \(\mathcal U\) is \[
 \begin{array}{c|l}
 a & i\text{ in } T^a\rho^i\\ \hline
 1&0\le i\le q/4\\
 2&1\le i\le q/2-1\\
 3&q/4\le i\le q/2-2 .
 \end{array}                                                     \tag{L.13}
\] For \(a=1\) no positive exponents can split, and the basepoint condition gives the displayed range. For \(a=2\) only \(T\cdot T\) is possible. For \(a=3\) one factor must be \(T\) and the other \(T^2\rho^i\), with \(i\le q/4-1\). For every \(4\le a\le q\), choose \(a_1+a_2=a\) with \(2\le a_j\le q/2\), both even if \(a\) is even, and exactly one odd otherwise. The even case uses the sum of two even intervals from \(2\) to \(q/2\). For odd \(a\), necessarily \(q\ge8\), use one odd interval from \(3\) to \(q/2-1\) and one even interval. Then \[
   \left\lfloor\frac{q/2-a_1}{2}\right\rfloor+
   \left\lfloor\frac{q/2-a_2}{2}\right\rfloor
             =\left\lfloor\frac{q-a}{2}\right\rfloor.
\] Thus every allowed \(i\) is a sum \(i_1+i_2\) within the two capacities, and the corresponding roots are in \(\mathcal G\). The initial basepoint inequality for \(a\ge2\) is automatic from \(a+2i\le q\), since \(Ma-4i\ge2M-2(q-2)>0\).

Counting (L.13) gives \(q-1\). Also \[
 d_1=1+q/4+q^2/4,\qquad
 d_2=1+q^2/16,\qquad
 |\mathcal V|=3q^2/16-3q/4+1 .
\] For the first equality sum \(1+\lfloor(q-a)/2\rfloor\) from \(a=2\) to \(q\) and add the first row of (L.13). These counts imply (L.2). Each block has \(2^{d_2}+|\mathcal V|\) complementary monomials. Those without any transverse coordinate are precisely the monomials that survive the first transition, so their number is \(2^{nd_2}\). This proves (L.3).

For one label the first divided cotangent upper bounds at heights \(3,4,5\) are \(3,7,15\) compared to the algebraic dimensions \(4,14,52\). Thus along this family the proportion permitted by the bound is at most \[
                  \frac{q-1}{3q^2/16+q/4}\longrightarrow0 .
\] This bounds the image in the first divided cotangent space only. The minimum number of generators of a readable submodule can exceed that dimension. At height three with one label, the maximal readable submodule needs five generators, and its first divided cotangent image has dimension three. No claim of geometric attainability of all directions in (L.13), or of all nonlinear monomials in (L.1), is made at heights \(r>3\).

\section{A protected all-height construction}\label{app:cone}

\subsection{The assertion}\label{proof-M-the-assertion}

The following construction is stated first for a smaller cone to establish the principal-part operator, full moment descent and protected geometric implementation. Appendix N strengthens the cone, leaving these proofs of the implementation unchanged.

Use \(r\ge3,\ q=2^{r-1},\ L=2q,\ M=q+1,\ D_x=LM\) and the main curve \[
 C:\quad w^M=u^{2M+4}+u^6+u,\quad T=1/u,\quad \rho=w/u^2 .
\] The original bound of the normalized root \(U\) is \((u^L-2w^q)_x+\ell\), where \(x=(0,0)\) and the base point is \(y=\infty\). Use \(A=R\oplus N\) for this label's algebra, \(R=\mathbf Z_2,\ k=\mathbf F_2,\ S_j=J_j(A)\), and \(E=2N\cap A[2]\). The first layer is freely truncated on \(a_{1,f}\) for \[
 G_1=\{T^a\rho^i:a\ge1,\ i\ge0,\ a+2i\le q,\ Ma>4i\}.
\] Write \(\operatorname{ct}(e)\) for the first divided initial of \(e\in E\) followed by cotangent projection.

\textbf{Theorem.} On a single fixed tower protecting all \cite{LLMulti} label spaces, each \[
               f=T^a\rho^i\in\mathcal B
                 =\{f\in G_1:8i>qa\}
\] has a finite private presentation of a short output \(1+e_fG_1^{\rm short}\) with \(e_f\in E\) and \(\operatorname{ct}(e_f)=a_{1,f}\). Every presentation forgets isomorphically to the basic point on every test algebra. The tower can be chosen once for all these presentations, all finite numbers of independent basic points, and all subsequent \cite{LLMulti} arithmetic, transfer and switch words. The private special bounds may change.

The distinct sets by \(a=1,2,3\) have ranges \[
 q/8<i\le q/4,\qquad q/4<i\le q/2-1,\qquad
 3q/8<i\le q/2-2
\] respectively. No \(a\ge4\) occurs. Their total size is \(1\) for \(q=4\), \(2\) for \(q=8\), and \(q/2-3\) for \(q\ge16\). The original \(T\) reading gives one more direction. The conclusion is a lower bound on simultaneous attainment. The theorem does not assert that all directions allowed by the product obstruction are attained.

\subsection{A subspace stable under taking square roots}\label{proof-M-a-subspace-stable-under-taking-square-roots}

Work over k. The products in this section are functions on the original curve. Use their unreduced expressions in \(T,\rho\), including exponents of \(\rho\) greater than M. Set \[
 \mathcal C=\operatorname{span}_k\{T^a\rho^i:1\le a\le2q,\ 0\le8i\le qa\}.
\] Every member is regular outside x and vanishes at y because \(Ma-4i\ge(q/2+1)a>0\). Let \(\mathcal P\subset\mathcal B\) consist of the monomials for which \(a,i\) are not both even. Each element of \(\mathcal B\) is a unique iterated square of an element of \(\mathcal P\). All intermediate roots still lie in \(\mathcal B\).

\textbf{Lemma.} If \(g\in\mathcal C+\operatorname{span}_k\mathcal P\) is a square in \(k(C)\), then \(g\in\mathcal C\), its displayed \(\mathcal P\)-coefficients are zero and \(\sqrt g\in\mathcal C\).

The relation on the curve is \[
                T^{2q}(T^5+1)=\rho^M T^4+1.                     \tag{M.1}
\] The polar divisor of \(\rho\) has degrees \(2q+1\) at x and 4 at y. Thus \([k(C):k(\rho)]=2q+5\), and \(k(C)=k(\rho,T)\) shows \(1,T,\ldots,T^{2q+4}\) are independent over \(k(\rho)\). In particular every displayed representation of g is a unique polynomial in T of degree at most \(2q\), with coefficients in \(k[\rho]\).

Since \(dT\ne0\) by its odd pole order at x, differentiating (M.1) and g gives \[
                  \rho^q g_T+T^{2q}g_\rho=0
                           \quad\text{in }k(C).
\] Write \(g_\rho=(T^5+1)C_0+D_0\) with \(\deg_T D_0<5\). Inserting (M.1), the terms of T-degree \(\ge2q\) are precisely \(T^{2q}D_0\), and the whole polynomial has T-degree at most \(2q+4\). Hence \(D_0=0\) and \[
         (\rho^M T^4+1)C_0=\rho^q g_T,\qquad
                    g_\rho=(T^5+1)C_0                            \tag{M.2}
\] as polynomial identities. The first forces \(C_0\) to be T-even and divisible by \(\rho^q\), and the second forces it to be \(\rho\)-even. Its constant coefficient in T vanishes by the absence of \(T^0\) in g. Thus \(C_0=\rho^q B^2\) with \(B\in k[T,\rho]\) supported in \(1\le a\le q-3\). Integrating both partial identities in (M.2) yields \[
 g=V^2+B^2\big(T+\rho^M(T^5+1)\big),\qquad
 T+\rho^M(T^5+1)=\big(T^{q+3}+T^{q-2}+T^{-2}\big)^2.          \tag{M.3}
\] Here the first identity is polynomial, since the residual has zero partial derivatives. The second is in the function field by (M.1).

For each monomial \(T^b\rho^j\) of B, the term \(T^{2b}\rho^{M+2j}\) occurs in g without cancellation. Its \(\rho\)-exponent exceeds those of every element of \(\mathcal P\). Therefore \[
              8(M+2j)\le2qb,\qquad b\ge4+4/q+8j/q .
\] In particular all three monomials contributed by \(T^b\rho^j(T^{q+3}+T^{q-2}+T^{-2})\) lie in \(\mathcal C\), using \(b+q+3\le2q\). Likewise every monomial of the polynomial \(B^2(T+\rho^M(T^5+1))\) lies in \(\mathcal C\), since its largest T-exponent is at most \(2(q-3)+5\). The remaining \(V^2\) is exactly the even-even part of g and therefore has all terms in \(\mathcal C\) and \(V\in\mathcal C\). This proves the lemma.

\subsection{Finite Frobenius-linear pole moments}\label{proof-M-finite-frobenius-linear-pole-moments}

Use a parameter z at x with \(u=z^M,\ w=zg(z^M)\), \(g(u)^M=1+u^5+u^{2M+3}\) and \(g(0)=1\). Let \(\mathrm{pp}\) be principal part in z and \(\Phi\) denote squaring on \(k((z))/k[[z]]\) and on \(k[\tau]\). Both are \(k[\Phi]\)-modules, the first free with basis \(z^{-m}\) for odd \(m>0\). The map \(\mathrm{pp}\) is injective and commutes with \(\Phi\) on the space of all normalized functions regular outside x. Hence the \(\mathrm{pp}(p)\), \(p\in\mathcal P\), are free over \(k[\Phi]\) modulo the \(k[\Phi]\)-span of \(\mathrm{pp}(\mathcal C)\). Indeed a relation gives a genuine functional identity \[
                  \sum_{j\ge0}
             \Big(c_j+\sum_{p\in\mathcal P} b_{jp}p\Big)^{2^j}=0
\] with \(c_j\in\mathcal C,\ b_{jp}\in k\), finitely supported. The term for \(j=0\) is a square, so the lemma removes all \(b_{0p}\) and allows its square root to be absorbed into \(c_1\). Iteration proves the assertion, including after extension to \(k(\Phi)\) by clearing denominators.

For each fixed \(p_0\in\mathcal P\) there is a \(k[\Phi]\)-linear operator \(\mathscr L=\mathscr L_{p_0}\) on principal parts with values in \(k[\tau]\) such that \[
 \mathscr L(\mathrm{pp}\,\mathcal C)=0,\qquad
 \mathscr L(\mathrm{pp}\,p)=\mathbf1_{p=p_0}D(\Phi)\tau
                     \quad(p\in\mathcal P),                       \tag{M.4}
\] where \(D\in k[\Phi]\) is nonzero. For an explicit size bound put \[
 H=(r+1)D_x,\qquad
 B_0=\max\{H,\, 2qM+(2M-1)q^2/4\},\quad
 b=\lceil B_0/2\rceil,\quad
 e=b\lfloor\log_2 B_0\rfloor .
\] The generators have pole orders at most \(B_0\), because \(i\le q^2/4\) in \(\mathcal C\). Represent them by vectors on the b odd basis elements up to \(B_0\) with entries of degree at most \(\lfloor\log_2 B_0\rfloor\) in \(\Phi\). Select a basis over \(k(\Phi)\) of the cone span, append all the \(\mathcal P\)-vectors and complete by coordinate vectors. The corresponding adjugate row selecting \(p_0\), with values interpreted as operators applied to \(\tau\), gives (M.4) with D the determinant. Set values on the other odd basis elements to zero. The determinant and all entries of the adjugate have degree at most e. In particular \[
 P_m=\mathscr L(z^{-m}),\qquad P_{2m}=P_m^2,\qquad
                        \deg_\tau P_m\le m2^e .                   \tag{M.5}
\] This construction operates on genuine principal parts and accommodates all gaps. It does not assume that \(\mathrm{pp}\) is multiplicative.

\subsection{The simultaneous test on the quotient by four-torsion}\label{proof-M-the-simultaneous-test-on-the-quotient-by-four-torsion}

This is where a restriction to linear coordinates or to the second layer alone would be insufficient. We use all the integral dual moments of \cite[Appendix M.1.2, surviving squarefree moments]{LLMulti} with a specified choice of lifts. For each \(2\le j\le r\) and nonempty subset I of \(G_j\), that proof gives a linear functional \[
                 \Lambda_{j,I}:A\to R/2^{j+1}
\] whose reduction extracts the corresponding squarefree monomial in \(S_j\). Its slot polynomial on products of U has, modulo \(2^j\), the form \[
            \sum_{s=0}^{j-1} 2^s Q_s^{h_s},\qquad h_s=2^{j-s}.       \tag{M.6}
\] Write \(A_g\) for the sum of g over the slots. Choose every \(Q_s\) to be a finite sum of integral injection polynomials \[
  I(g_1,\ldots,g_m)
       =\sum_{\pi\in\operatorname{Part}([m])}
         \prod_{C\in\pi}(-1)^{|C|-1}(|C|-1)!\,A_{\prod_{i\in C}g_i}.
                                                                    \tag{M.7}
\] These evaluate exactly to the sum over injections on every slot set, by inclusion-exclusion on equalities of assigned slots. They are lifts of the required binary moments. The \cite{LLMulti} correction works for these choices, since the visible correcting digit uses only reduction modulo two, and the next stage takes its actual residual. No final adjustment changes (M.6).

Here are two bounds on the \emph{individual} roots \(g=T^a\rho^i\) in (M.7) at stage s, in addition to the \cite{LLMulti} slope estimate. \[
               h_s a\le L,\qquad
               h_s(a+2i)\le(s+1)L,\qquad
                   i/a\le q/(2h_s).                             \tag{M.8}
\] Initially \(g\in G_j\) gives these inequalities. Suppose the bounds hold for all preceding stages. In each actual integral moment of (M.7) a tagged slot contains at most one root, so raising to \(h_t\) at stage \(t<s\) gives tagged T-degree at most L and weight at most \((t+1)L\), including all mixed terms. The local factor \(\psi=1-2\rho^q\) preserves T-degree and adds at most L to weight. In the original construction of \cite{LLMulti} the indices of the dual monomials for the next correction are obtained by taking coefficients in these moments after multiplication by one tagged \(\psi\), division of the excess by \(2^s\) and reduction modulo two. These operations cannot introduce indices of larger degree or weight in any slot. Each selected index is \(g^{h_s}\), giving the first two bounds. The last bound follows by the \cite{LLMulti} slope induction. This verifies (M.8) without expanding any power of \(\rho\) using the curve equation at the formal correction stage.

Only \(s\le j-2\) matter in (M.6) at precision \(2^{j-1}\). Thus \(h_s\ge4\). Modulo two, (M.7) uses only singleton and pair blocks because all larger factorial factors vanish. Every input of a surviving \(A_g\) is therefore a single root or a product of two roots satisfying \[
               1\le a\le 2L/h_s\le q,\qquad i/a\le q/8 .
\] All are in \(\mathcal C\). Also their actual x-poles have order at most \(2(s+1)D_x/h_s\le H\) by (M.8). By (M.4), replacing the primitive sums by their principal-part values under \(\mathscr L\) annihilates each \(Q_s\) modulo two.

Write \(U=P(z^{-1})R_+(z)\) for the actual strictly negative and regular factors. The augmented coefficients are killed by \(2^{r+1}\), hence the moving inverse \(1+2\rho^q+\cdots+2^r\rho^{rq}\) gives pole order at most H for \(U-1\). The proof of Appendix D §2 gives \(\deg P\le H,\ P^2=1\). Suppose a finite family of Laurent arguments \(h_\alpha\) over an unramified coefficient extension satisfies \[
          \sum_\alpha\bar h_\alpha^m=P_m(\nu^{-1})\quad(1\le m\le H)
\] with reduction modulo two. Set \(W=\prod_\alpha P(h_\alpha)\) for the moment. Then \[
                  4(W-1)=0.                                    \tag{M.9}
\]

To prove this, transport (M.6) through the negative factor as in Appendix J §4. For the formal coefficient proof there, pad P by zero coefficients to a larger auxiliary degree if necessary. More precisely take \(K=(rL+1)^2\), since each injection in (M.7) uses distinct roots of weight at most rL by (M.8). Each expanded monomial of \(Q_s^{h_s}\) has total input pole at most \(K(s+1)D_x\le KrD_x\), even when all input sums are evaluated in a single tagged slot. The formal Laurent degree \(\max(H,KrD_x)\) thus suffices for the transport proof. It gives (M.6) on W by the replacements \[
                    A_g\longmapsto
                 \sum_\alpha(\mathrm{pp}\,g)(h_\alpha).
\] Indeed the proof works with formal factors of that larger degree, mixed moments obtained by the negative and regular parts of each g, and application of the same negative-factor coefficient polynomials to their product and to U. The actual factor of U has all padded coefficients zero. Only the singleton and pair inputs of (M.7) survive modulo two, so no prescribed Laurent powers beyond H are needed. Each corresponding transferred \(Q_s\) for \(s\le j-2\) is even. Consequently \(2^s Q_s^{h_s}\) vanishes modulo \(2^{j-1}\), as \(s+h_s\ge j-1\). We have proved \[
                    \Lambda_{j,I}(W-1)=0\bmod 2^{j-1}
                \quad\text{for every } j,I.                      \tag{M.10}
\]

For clarity, take an individual augmented coefficient c of \(W-1\). By the \(j=2\) tests its class in \(S_2\) is zero, so \(c=2c_1+b_2\) with \(2^2 b_2=0\). If \(c=2^{j-2} c_{j-2}+b\) with \(4b=0\), then \(\Lambda_{j,I}(b)=0\bmod 2^{j-1}\) because the functional lifts to modulus \(2^{j+1}\). Equation (M.10) gives \([c_{j-2}]_j=0\) by completeness of these binary coefficient tests. Thus \(c_{j-2}=2c_{j-1}+b_j\) with \(2^j b_j=0\), and \(2^{j-2} b_j\) is again killed by four. After \(j=r\), one has \(c=2^{r-1} c_{r-1}+b'\) with \(4b'=0\). All \(c_i\) are augmented, so \(2^{r+1}c_{r-1}=0\). This proves (M.9). The argument commutes with the finite free unramified coefficient extension.

In \(S_1\) modulo augmentation square the negative factor simply keeps the principal parts of the \(f^2\). Consequently \[
  W-1\equiv
    \sum_{\substack{t\ge0\\p_0^{2^t}\in\mathcal B}}
       a_{1,p_0^{2^t}}\big(D(\Phi)\nu^{-1}\big)^{2^{t+1}}
                       \pmod{\mathfrak m_{S_1}^2}.               \tag{M.11}
\] In particular the leading pole orders of these coefficients are distinct and strictly increasing in t.

\subsection{Realization of all families on one curve}\label{proof-M-realization-of-all-families-on-one-curve}

Here are details and size choices for applying the geometric construction. Use \[
 d_0=2^e+1,\quad n_0=H+1,\quad n=n_0|\mathcal P|,\quad
 C_*=H n_0d_0,\quad J=2C_*+4H+1 .
\] Choose a power of two \(d>H\). Since H is even, \(n_0\) is odd. Take a closed point p of degree c divisible by \(\mathrm{ord}_{n_0}(2)\) on the protected original curve, away from all designated supports. Taking a point above an irreducible place of the u-line of sufficiently large degree with that divisibility gives such a point. Lift it to a finite étale horizontal point with parameter \(\nu\). All subsequent branch coefficient data belong to this unramified local extension.

For each \(p_0\in\mathcal P\) construct \(n_0\) arguments as follows. Put \(v_m=\nu^{md_0}P_m(\nu^{-1})\in\nu k[\nu]\) for \(1\le m\le H\). The definition in (M.5) gives \(v_{2m}=v_m^2\). Take the monic polynomial \[
 X^{n_0}+\sum_{m=1}^H c_m X^{n_0-m}+1,\qquad
 c_{2t}=0,\qquad c_m=v_m+\sum_{i=1}^{m-1}c_i v_{m-i}
                   \quad(m\text{ odd}).
\] Modulo \(\nu\) the polynomial is \(X^{n_0}+1\), which is split with simple roots over \(k(p)\). Hensel lifting gives unit roots \(x_\alpha(\nu)\) in \(k(p)[[\nu]]\). Newton's identities at odd m and the Frobenius identity at even m give their power sums \(v_m\) for all \(m\le H\). Lift the series coefficients arbitrarily to the unramified integer ring and take \(h_\alpha=\nu^{-d_0}\widehat x_\alpha\). This proves the required power-sum prescriptions. Only finite jets of the lifts are used.

For all n arguments together, use one succession of n degree-d covers \(v^d+v=f\) from Appendix D §4. On each preceding curve retain the designated branches of x, p, the rational transfer point b and y. Take a new étale simple pole \(B_j\) of f with degree \(b_j\) greater than every previous protected bound, the degrees of the excluded supports, and \[
                        2g+J+3+c(J+2d_0+1)+2
\] for the current genus g. Require \(f(y)=2,\ f(b)=0\) and prescribe \(v_0^d+v_0\) as its jets at x,p of lengths \(J+3,J+2d_0+1\), with \[
              v_0=z/(1+z),\qquad
              v_0=\nu^{d_0}/(\widehat x_\alpha+\nu^{d_0})
\] respectively. Riemann--Roch gives the jets, the first derivative at x forces the pole modulo two, and the branch \(v=1\) at y and \(v=0\) at the other marked points is unramified. The resulting \(t_\alpha=v^{-1}-1\) vanishes at y, agrees with \(z^{-1}\) through error \(O(z^J)\) at x and with \(h_\alpha\) through error \(O(\nu^J)\) at p.~The base ring remains R.

For completeness the degree-d hypersurface is smooth geometrically integral by the derivative-one chart away from the simple pole and the Eisenstein chart \(s(1+a^{d-1})=(sf)a^d\) there, \(a=1/v\). The projection module is \(\mathcal O\oplus\mathcal O(-B_j)^{d-1}\), by the hypersurface sequence and \(H^1(B_j)=0\). The additional summands twisted by protected bounds have negative special degree, so the split-injection cohomology argument preserves their spaces after every base change. Twisting the hypersurface sequence in the second factor by \(\mathcal O(H)\) gives kernel \(\mathcal O(-B_j)\boxtimes\mathcal O(H-d)\) with universally vanishing \(H^0,H^1\). Thus the sections in \(H(t_\alpha)_\infty\) have basis \(1,t_\alpha,\ldots,t_\alpha^H\) over every test ring.

For each argument take a private root \(V_\alpha\) with this bound. Require \(UV_\alpha\) regular at the chosen x and use the ordinary sum bound elsewhere. The negative-factor test gives uniquely \(V_\alpha=P(t_\alpha)\). Indeed \(J>2H\) permits replacement by the exact jet for all negative rows. On removal of the regular unit, the product of the two polynomials with constant term one is regular and hence one, and \(P^2=1\). As in Appendix D §2, necessity is checked first in the finite universal algebra of the proposed word presentation where the augmented coefficients are killed by a power of two, and sufficiency in A. Both identities then hold after arbitrary base change, including nonflat tests. For each family use the named ordinary product of its \(n_0\) private roots as W. Its local order at p is at most \(C_*\). The replacement of one argument by its Laurent jet has error of order at least \(J-C_*+d_0>0\) in the full family product. Hence (M.9) and (M.11) hold on all negative rows at the designated p, which is all that is required.

\subsection{The displacement and its complete pole test}\label{proof-M-the-displacement-and-its-complete-pole-test}

Put \(s_1=|G_1|\), \(H_*=(s_1+2)C_*\). Apply the trace inverse of Appendix D §5 in the arbitrary-degree form of Appendix J §7 once with cutoff \(C_*\). This adds one double cover with designated branches \(p_+,b_+\), protecting all previous sections. There is an effective divisor \(F_*\) disjoint from them and the base point, with \[
  \deg (F_*+C_*p_++b_+)=G,\qquad
 h^0(\overline{F_*+C_*p_++b_+})=1,\qquad
 h^1(\overline{F_*+C_*p_++b_+})=0
\] for the final genus G. The normalized sections with bound \(F_*+H_*p_++b_+\) have free coordinates the rows \(C_*+1,\ldots,H_*\) at \(p_+\), with c components per row. The inverse preserves largest pole order and reads a sole lowest-row coefficient a at \(b_+\) as \(\operatorname{Tr}_{k(p)/k}(\gamma a)\), with \(\operatorname{Tr}(\gamma)=1\). The prescribed coefficient of the auxiliary \(p_0\) in the double-cover lemma is \((\omega/d\nu)(p)/\gamma\), including the case of even c.~This assertion uses exactly the two-branch residue and nonspeciality argument of Appendix J §7, with \(C_*\) substituted for its D.

For a given \(f=p_0^{2^t}\in\mathcal B\), let \(R_t\) be the leading pole of its coefficient in (M.11), so \(1\le R_t\le C_*\). Use \(\delta=C_*+1-R_t\). Give a new root \(Y=1+\Delta\) the bound \(F_*+H_*p_++b_+\). At \(p_+\) require \(WY\) to have the horizontal bound with local equation \[
                    \nu^{C_*}-2\nu^{C_*-\delta}
                     =\nu^{C_*}(1-2\nu^{-\delta}).
\] The degree is \(cC_*\), and the local divisor algebraizes by the finite thickening and Nakayama argument of Appendix D §6. Use the ordinary sum bound elsewhere. All other changed bounds in this construction are obtained by retaining or deleting specified local summands over the henselian base.

Let \(\mathscr R\) take the selected rows \(C_*+1,\ldots,H_*\) at \(p_+\) and apply the normalized section inverse. Set \[
   V=\mathscr R\big(2\nu^{-\delta}(W-1)\big),\qquad
   \mathscr T(\Delta)=\mathscr R((W-1)\Delta).
\] Only negative rows of \(W-1\) enter V, since \(1\le\delta\le C_*\). They are killed by four, so V has coefficients in E. The selected linear equations for \(\Delta\) have invertible matrix over A, since it reduces to identity at the closed augmentation point. On E-valued increments \(2\Delta=0\) and \((1+\mathscr T)\Delta=V\) is the exact selected equation. Also each multiplication by \(W-1\) acts through the augmentation ideal of \(S_1\), since \(2E=A[2]E=0\). Thus the unique solution is \[
                    \Delta=\sum_{j=0}^{s_1}(-\mathscr T)^j V.
\] It has coefficients in E and verifies \(Y^2=1\) by \(2E=E^2=0\).

The initial order is at most \(\delta+C_*\). Each multiplication adds at most \(C_*\), and the inverse does not increase the selected pole order. A term with \(s_1+1\) multiplications vanishes before taking rows by augmentation nilpotence in \(S_1\). Therefore every nonzero term in the full product after the displacement has pole order at most \(\delta+(s_1+1)C_*\le H_*\). This proves all unselected higher rows. The argument uses only the one basic factor, regardless of the number of other independent copies.

Take the simple coefficient of Y at \(b_+\) as the output e in E. On first divided cotangents all terms with at least one multiplier drop out. By (M.11) only t and larger indices can contribute. The t-th contribution is exactly 1 in the first selected row and zero in all higher rows, so its weighted trace is 1. The possible higher-index contributions give an upper triangular binary matrix with diagonal one. Reading all t for the given \(p_0\), then taking finite sums by the original addition words, therefore isolates each desired coordinate. The transfer to the short output is by regularity of its product with Y at \(b_+\). The unit simple row determines the short coefficient and the double row vanishes by \(E^2=0\). These inverse matrices, word identities and transfers are universal on A, hence persist on every test algebra. Conversely the selected linear equations and the unique polynomial labels force those same solutions. This proves the asserted isomorphism on forgetting the private presentation.

\subsection{Resource summary}\label{proof-M-resource-summary}

The n polynomial labels and their n testing products, one W per primitive family and the four labels and testing products for each \(Y\) and its transfer use at most \(2n+|\mathcal P|+4|\mathcal B|\) new labels per basic copy before additions. The triangular solution uses at most \(|\mathcal B|(|\mathcal B|-1)/2\) binary additions, using the existing \cite{LLMulti} gates. With \(B_{\rm old}\) the maximum previous degree, one bound for all single labels and tested products before additions is \[
                2d^n B_{\rm old}
           +2H\sum_{j=1}^n b_jd^{n-j}
           +G+c(H_*-C_*).
\] This follows from \(\deg t_\alpha=b_j\) on its defining cover. The genus at each step changes by \(g'=dg+(d-1)(b_j-1)\), followed by the double-cover genus \(G=2g-1+\deg\mathcal B_{\rm branch}\) with the branch support chosen by the explicit finite sieve of Appendix D §5 and Appendix J §7. The additions, multiplications and switches use pullbacks of the protected \cite{LLMulti} types. The tower is fixed once r is fixed. The degree estimates via the adjugate and jet interpolation are deliberately coarse.

\section{The refined cone}\label{app:refine}

\subsection{The stronger lower bound}\label{proof-N-the-stronger-lower-bound}

Use the notation of Appendix M. Thus \(r\ge3,\ q=2^{r-1},\ M=q+1,\ L=2q,\ D_x=LM\). The original moving basic label has algebra \(A=R\oplus N\) with \(R=\mathbf Z_2\), \(S_j=J_j(A)\), and \(E=2N\cap A[2]\). Its first-layer root set is \[
 G_1=\{T^a\rho^i:a\ge1,\ i\ge0,\ a+2i\le q,\ Ma>4i\}.
\] The first divided cotangent of \(e=2z\in E\) is the class of \([z]_1\) modulo the square of the augmentation ideal in \(S_1\).

\textbf{Theorem.} Replace the positive set in Appendix M by the following set \(\mathcal B^+\). \[
\begin{array}{c|l}
 a & i\text{ for }T^a\rho^i\in\mathcal B^+\\ \hline
 1 & q/8<i\le q/4\\
 2 & q/4<i\le q/2-1\\
 3 & q/4\le i\le q/2-2 .
\end{array}                                                       \tag{N.1}
\] Every first divided cotangent \(a_{1,f}\) for \(f\in\mathcal B^+\) has a genuine output \(1+e_fG_1^{\rm short}\), with \(e_f\in E\), simultaneously on a single fixed tower, preserving the same basic and public spaces and giving unique private extensions over every test algebra. The same conclusion holds on each of any number of independent copies. The positive assertion allows the private special bounds to change. The original \(T\) readout adds one more independent direction.

For \(q\ge8\) the proved lower bound per basic index is \[
                1+|\mathcal B^+|=\frac{5q}{8}-1 .
\] The three row sizes are \(q/8,\ q/4-1,\ q/4-1\). For \(q=4\), (N.1) has just \(T\rho\). There the separate already-even readout of Appendix J gives the additional \(T^2\rho\), making the total three. At \(q\ge8\), relative to the upper bound \(q-1\) from Appendix L the remaining first divided cotangents are the \(3q/8\) entries \[
              T\rho^i\quad(1\le i\le q/8),\qquad
              T^2\rho^i\quad(1\le i\le q/4).
\] The present result leaves their attainability in the full category open.

\subsection{A smaller space containing the required moments}\label{proof-N-a-smaller-space-containing-the-required-moments}

Define a subspace of normalized functions regular away from \(x\) using unreduced monomials, \[
 \mathcal C^+
  =\operatorname{span}_k\left\{
 T^a\rho^i:
 1\le a\le 2q,\quad 0\le 8i\le qa,\quad
 12i<qa\text{ if }a=3,\ a=6\text{ or }a\ge12\right\}.           \tag{N.2}
\] Let \(\mathcal P^+\) consist of the elements of \(\mathcal B^+\) with \(a,i\) not both even. Every member of (N.1) is a unique iterated square of such a primitive member. Indeed only the second row can have both indices even, and halving then gives a member of the first row. All primitive members lie outside (N.2).

Fix \(2\le j\le r\) and one nonempty squarefree dual index set in \(G_j\). Use the lifts by integral injections in Appendix M §4. At stage \(s\) the correction polynomial is \(2^s Q_s^{h_s}\) with \(h_s=2^{j-s}\), and \(Q_s\) is a sum of injections. An injection uses several individual root monomials. A selected product means one individual monomial or the product of two distinct entries of that \textbf{same injection}.

\textbf{Claim.} Every selected product \(T^a\rho^i\) at \(0\le s\le j-2\) satisfies \[
 \boxed{\quad h_s i<qa/3\quad
       \text{if }a=3,\ a=6\text{ or }a\ge12 .\quad}               \tag{N.3}
\] In particular every primitive sum surviving in \(Q_s\bmod2\) has input in \(\mathcal C^+\).

We explain why two selected entries at stage \(s>0\) have a single common predecessor. The original digit correction chooses a squarefree monomial of slot indices, replaces one high coordinate by the corresponding row of \((1-2\rho^q)Z\), evaluates the old functional, divides by \(2^s\), and takes the binary digit. Use one integral injection on the resulting \(h_s\)-th roots of all these indices for each nonzero digit. A nonzero digit entails a nonzero contribution modulo \(2^{s+1}\) from one term \[
              2^t Q_t^{h_t},\qquad 0\le t<s,
\] evaluated in the formal slots, with either no shift or a single shift \(-2\rho^q\) at the designated slot. The sum of the \(T\)-degrees and \(\rho\)-degrees over the selected one or two slots is \(h_s a,h_s i\), respectively, after any shift. The shift may be outside those selected. The original construction of \cite{LLMulti} discards repeated index monomials and uses no polynomial reduction by the curve equation at this stage. Hence estimates on these formal slot exponents apply jointly to the selected entries.

We use two observations.

\begin{itemize}
\tightlist
\item
  At every positive stage each correcting root has even \(T\)-degree. For a shifted contribution, the coefficient of the underlying slot monomial in \(Q_t^{h_t}\) has valuation at most \(s-t-1\). Each of its \(T\)-exponents is divisible by \(2h_s\). Indeed for a polynomial \(F\) in an individual slot variable \(X\), the coefficients of \(X\partial_X(F^{h_t})\) are divisible by \(h_t\). This proves the exponent assertion after comparing coefficients of valuation at most \(s-t-1\). The shift changes no \(T\)-degree. An unshifted contribution from \(t=0\) cannot have an excess slot, since each actual initial injection puts at most one input of weight at most \(L/h_0\) in each slot, even integrally. For \(t\ge1\), induction on the stage makes each slot polynomial \(Q_t\) a polynomial in \(X=T_\nu^2\) for every slot \(\nu\). The same derivative argument with valuation at most \(s-t\) gives divisibility by \(h_s\) in \(X\), hence by \(2h_s\) in \(T_\nu\). This proves the evenness after taking the \(h_s\)-th roots.
\item
  The \cite{LLMulti} slope bound at stage \(t\) is \(i'/a'\le q/(2h_t)\) for each individual root. Products and powers preserve this inequality on the combined exponents of any chosen slots. For the selected product at stage \(s\) this gives \[
         h_s i\le \frac{q h_s a}{2h_t}+\epsilon q,\qquad
       \epsilon=\begin{cases}
       1&\text{if the shift occurs in a selected slot},\\
       0&\text{otherwise}.
       \end{cases}                                                \tag{N.4}
  \] There is at most one shift across the two slots.
\end{itemize}

We prove (N.3) by induction. At stage zero each individual initial root has \(h_0 i<q\), by \(h_0(a+2i)\le2q\) and \(a\ge1\). The sole initial root of \(T\)-degree one is \(T\). For total degree three a pair must have \(T\) as one member, giving \(h_0 i<q\). For total degree at least six either one or two members give \(h_0 i<2q\). This proves the starting estimate.

For \(s>0\) total degree three is impossible by evenness. Suppose \(a\ge6\). Without a shift in a selected slot, (N.4) gives \(h_s i\le qa/4<qa/3\). If a shift is present and \(t\le s-2\), then \(h_s i\le q(1+a/8)<qa/3\). For a shift with \(t=s-1\) the estimate \(q(1+a/4)\) is strictly below \(qa/3\) whenever \(a>12\).

The two remaining cases are \(a=6,12\) with a shift and \(t=s-1\). After removing the coefficient \(2^s\) only the mod-two slots of \(Q_{s-1}^{\,2h_s}\) enter. By Frobenius these are the assignments in a single preceding injection raised to \(2h_s\). The selected slots were already occupied because the shift changes no \(T\)-exponent. Their preceding total \(T\)-degree is \(a/2\), respectively three or six. By induction their total \(\rho\)-degree \(i'\) satisfies \(h_{s-1}i'<qa/6\). Therefore \[
              h_s i=q+h_{s-1}i'<q(1+a/6)\le qa/3 .
\] This also gives strictness at \(a=6\). The induction is complete.

The estimates in Appendix M (M.8) give \(a\le 2L/h_s\le q\) and \(i/a\le q/(2h_s)\le q/8\) for selected products in the required range. Since \(h_s\ge4\), (N.3) gives \(12i<qa\) at the indicated degrees. In the partition expression for an integral injection only singleton and pair blocks survive modulo two. Thus (N.2) contains every required primitive input, including the corrections from all intermediate digits used for the quotient by four-torsion.

\subsection{Stability under square roots and separation}\label{proof-N-stability-under-square-roots-and-separation}

\textbf{Lemma.} If \(g\in\mathcal C^++\operatorname{span}_k\mathcal P^+\) is a square in the function field, then all its \(\mathcal P^+\)-coefficients vanish and \(\sqrt g\in\mathcal C^+\).

As in Appendix M §2, \(\rho\) has degree \(2q+5\) and \(T\) satisfies \[
 T^{2q}(T^5+1)=\rho^M T^4+1.
\] Thus the displayed polynomials in \(T\) of degree at most \(2q\) are unique over \(k(\rho)\). Differentiating a square gives \(\rho^q g_T+T^{2q}g_\rho=0\). Divide \(g_\rho\) by \(T^5+1\) in \(T\). After substitution the terms of degrees \(2q,\ldots,2q+4\) come only from \(T^{2q}\) times the remainder, so the remainder vanishes. The quotient \(C_0\) satisfies \((\rho^M T^4+1)C_0=\rho^q g_T\). It is \(T\)-even and divisible by \(\rho^q\), and \(g_\rho=(T^5+1)C_0\) makes it \(\rho\)-even with zero constant term in \(T\). Thus \(C_0=\rho^q B^2\), with the \(T\)-degrees in \(B\) between \(1\) and \(q-3\). Integrating the two partials gives \[
 g=V^2+B^2\big(T+\rho^M(T^5+1)\big),\qquad
 T+\rho^M(T^5+1)=\big(T^{q+3}+T^{q-2}+T^{-2}\big)^2.             \tag{N.5}
\] The first identity holds in the polynomial ring and the second in the function field.

For a monomial \(T^b\rho^j\) of \(B\), the term \(T^{2b}\rho^{M+2j}\) occurs without cancellation. Its exponents have parity even-odd, distinct from the other three types in (N.5). Its \(\rho\)-exponent exceeds that of every primitive in (N.1). Hence it belongs to (N.2), giving \(8(M+2j)\le 2qb\), in particular \(b\ge5\).

If \(b\ge6\), the stronger restriction at \(2b\ge12\) gives \(12(M+2j)<2qb\). Hence \(j<q(b-6)/12\). All three terms of \[
 T^b\rho^j(T^{q+3}+T^{q-2}+T^{-2})
\] then have slope strictly below \(q/12\), with degrees between \(1\) and \(2q\). Every term from \(T^{2b}\rho^{2j}(T+\rho^M(T^5+1))\) also satisfies (N.2), since the highest slope among the three is that of \(T^{2b}\rho^{M+2j}\) and \(2b+5\le2q-1\).

If \(b=5\), then \(q\ge8\) by \(b\le q-3\). Here \(M+2j\le5q/4\) is strict because the left side is odd and the right side even. Thus \(j<q/8\). In the square root the least degree is \(3\), so all three terms satisfy even the strict \(q/12\) bound. In the polynomial the even-odd term already belongs to (N.2), the degree-\(11\) term has slope \(2j/11<q/8\), and the degree-\(15\) term has slope \((M+2j)/15<q/12\). This verifies the boundary case.

The even-even part \(V^2\) has all its monomials in (N.2), because no primitive member has both indices even. Halving the indices preserves the required bounds. Indeed a halved degree of \(3,6\) or at least \(12\) comes from a degree of \(6,12\) or at least \(24\). The proof of the lemma follows from (N.5).

All the functions are regular off \(x\) and vanish at \(y\). Hence taking principal parts at \(x\) is injective on their span and on the span of their iterated squares. Write \(\Phi\) for Frobenius. A \(k[\Phi]\)-relation of the primitive principal parts modulo the \(k[\Phi]\)-span of (N.2) gives an equality \[
 \sum_{j\ge0}\Big(c_j+\sum_{p\in\mathcal P^+}b_{jp}p\Big)^{2^j}=0
\] in the function field, with \(c_j\in\mathcal C^+\) and finite support. The lowest term is a square. The lemma removes its primitive coefficients and lets its square root be absorbed into the next \(c_j\). Iteration proves independence, also after extending scalars to \(k(\Phi)\) by clearing denominators.

\subsection{The genuine common source and resources}\label{proof-N-the-genuine-common-source-and-resources}

Apply Appendix M §§3--7 with the three sets \(\mathcal C^+,\mathcal P^+,\mathcal B^+\) in place of the old ones. The pole bound \[
 H=(r+1)D_x,\qquad B_0=\max(H,2qM+(2M-1)q^2/4)
\] still applies, since (N.2) is smaller and every new primitive lies in \(G_1\). The adjugate construction on the odd principal-part basis through \(B_0\) is valid by §3. It gives, for each primitive \(p_0\), an operator annihilating (N.2) and every other primitive, with value \(D(\Phi)\tau\ne0\) on \(p_0\). The bound \(e=\lceil B_0/2\rceil\lfloor\log_2 B_0\rfloor\) on its polynomial degrees is unchanged. Its first \(H\) moments are realized by \(n_0=H+1\) Laurent arguments of pole \(d_0=2^e+1\) over the specified unramified local coefficient ring.

For the product \(W\) of the corresponding negative factors, the original dual tests modulo \(2^{j-1}\) use just \(0\le s\le j-2\) of the chosen corrected injections. In each such summand all surviving primitive inputs after reduction modulo two are controlled by §2, and their poles are at most \(2(s+1)D_x/h_s\le H\). The principal-part transport of Appendix M §4 uses its same larger formal degree to handle the other, even, primitive blocks. Thus every transferred \(Q_s\) is even, and each \(2^s Q_s^{h_s}\) vanishes at the needed precision. The induction using the functional lifts to modulus \(2^{j+1}\) then gives \(4(W-1)=0\). In the actual geometric realization this holds on all negative rows at the chosen branch.

Modulo the augmentation square of \(S_1\) the nonconstant terms come from the principal parts of \(f^2\) for \(f\in G_1\). Every member of \(G_1\) outside (N.1) belongs to (N.2). For \(a=1,2,3\) this follows directly from the inequalities. For \(a\ge4\) one has \(i\le(q-a)/2<q/2\), which implies \(8i\le qa\) and also \(12i<qa\) when \(a\ge6\). Therefore the only contributions are \[
     \sum_{p_0^{2^t}\in\mathcal B^+}
          a_{1,p_0^{2^t}}\big(D(\Phi)\nu^{-1}\big)^{2^{t+1}} .
\] For a fixed primitive the leading orders are distinct. A scalar displacement per order and the trace-one weighted inverse give the upper triangular matrix with diagonal one. The original addition and short transfer words yield the separate outputs.

The number of primitive families is \(1\) at \(q=4\), and \(q/2-1\) for \(q\ge8\), since the second row has \(q/8\) odd indices in the latter case. Take \[
 n=n_0|\mathcal P^+|,\qquad
 C_*=H n_0 d_0,\qquad J=2C_*+4H+1,\qquad H_*=(|G_1|+2)C_* .
\] Use one succession of \(n\) covers as in Appendix M §5, followed by its single double cover with cutoff \(C_*\). Each product uses \(n_0\) factors and has the same local pole bound \(C_*\). At the chosen ordinary pole the testing equation forces each polynomial label to be the negative factor of that very same basic root. At the test point the prescribed jets recover all required negative rows. The weighted inverse, nilpotence of the augmentation ideal and all remaining pole tests of Appendix M §6 use only \(4(W-1)=0\) on those rows and the displayed \(C_*\). Thus all are unchanged. The finite universal quotient argument gives the required functor isomorphism on all test rings. This proves the geometric assertion of §1. The label count before triangular additions is bounded by \(2n+|\mathcal P^+|+4|\mathcal B^+|\). At most \(|\mathcal B^+|(|\mathcal B^+|-1)/2\) binary additions suffice. The sequential genus and degree formulas in Appendix M §7 apply with this \(n\), using the full tower for every family and every copy.

\section{The logarithmic paired-exponent bound}\label{app:logpair}

\subsection{A joint bound for two tagged slots}\label{proof-O-a-joint-bound-for-two-tagged-slots}

Fix \(j\ge2\) and write \(h_s=2^{j-s}\). Use the moment corrections of \cite[Appendix M.1.2, surviving squarefree moments]{LLMulti} with the integral polynomials \(Q_s\) of Appendix M (M.6)--(M.7). For each \(Q_s\), choose one term in its representation as a sum of injections. In that one injection select one or two distinct inputs. Let \(T^a\rho^i\) be their product, before any use of the curve equation.

\textbf{Lemma.} One has \[
             \frac{h_s i}{q}\le \lfloor\log_2 a\rfloor .       \tag{O.1}
\] Equality implies that \(a\) is a power of two.

At \(s=0\), every individual input \(T^b\rho^u\) satisfies \(h_0(b+2u)\le 2q\), so \(h_0u/q<1\). The only input with \(b=1\) is \(T\), of exponent \(u=0\). Thus for \(a=1\) the score is zero. For \(2\le a<4\) at most one input has degree at least two, giving strict inequality. For \(a\ge4\) the sum of at most two scores is strictly less than two.

Suppose now \(s>0\) and the assertion holds at every smaller stage. Each injection of \(Q_s\) comes from a nonzero squarefree dual monomial in the excess functional of \cite{LLMulti}. Take the slots of that monomial and distinguish the one or two slots corresponding to the selected inputs. The desired degrees in these slots add to \((h_s a,h_s i)\). The excess functional replaces exactly one high coefficient by the corresponding coefficient after multiplication by \(\psi=1-2\rho^q\). Its nonzero digit at level \(s\) therefore has a contributing term of the form \[
          \pm 2^{t+\epsilon} \rho_*^{\,q\epsilon}
             \mathcal M(Q_t)^{h_t},\qquad
           t<s,\quad\epsilon\in\{0,1\}.                          \tag{O.2}
\] The star denotes the one slot where the high coefficient was tested. It need not belong to the distinguished slots. Here \(\mathcal M(Q_t)\) denotes the integral injection sums on the chosen slot list. The coefficient tested in (O.2) is nonzero modulo \(2^{s+1}\). If no such summand contributed, the full digit would vanish.

Before substituting the monomials, write an independent variable \(X_{\lambda,g}\) for input \(g\) in slot \(\lambda\). The exact injection formula means that \(\mathcal M(Q_t)\) is now a sum of products with at most one input per slot, and with distinct assigned inputs within each product. The derivative of its \(h_t\)-th power with respect to any one variable is divisible by \(h_t\). Choose a contributing monomial of this power of coefficient \(c\), with frequencies \(n_{\lambda,g}\). One exists with \(v_2(c)\le s-t-\epsilon\), since the coefficient in (O.2) survives at the indicated precision. Coefficient comparison after differentiating gives \[
        h_t\mid c\, n_{\lambda,g},\qquad
        2^\epsilon h_s\mid n_{\lambda,g}.                       \tag{O.3}
\] This argument uses the raw injection polynomial before substitution. After substitution several variables may give the same total degree, but a visible coefficient then requires at least one visible contributing monomial as used above.

Select any expansion of this monomial into \(h_t\) individual copies of injection terms. In copy \(l\), let \((a_l,i_l)\) be the total exponents contributed in the distinguished slots, with \((0,0)\) for an empty contribution. The chosen input variables in this copy all occur with frequency at least \(2^\epsilon h_s\) in the full monomial. Since the total \(T\)-degree in the distinguished slots is \(h_s a\), and the displacement changes only the \(\rho\)-exponent, this gives \[
         a_l\le 2^{-\epsilon}a,\qquad
         \sum_l a_l=h_s a,\qquad
         \frac{h_s i}{q}
           =\eta+\frac{1}{h_t}\sum_{l=1}^{h_t}
                                      \frac{h_t i_l}{q}.        \tag{O.4}
\] Here \(\eta=\epsilon\) if the star is distinguished, and \(\eta=0\) otherwise. In particular \(\eta\le\epsilon\). If \(\epsilon=1\), at least one chosen slot contributes a positive \(T\)-degree, so \(a\ge2\).

Each nonempty copy in the distinguished slots is a singleton or pair from one earlier injection. By induction its score is at most \(\lfloor\log_2 a\rfloor-\epsilon\), and this bound also holds for an empty copy. Averaging (O.4) proves (O.1). For the equality assertion one only has to treat \(a\) not a power of two. In that case \(a\ge3\). If \(\lfloor\log_2 a\rfloor-\epsilon=0\), then \(\epsilon=1\) and \(a=3\), which is impossible because (O.3) forces \(a\) even. Otherwise the common upper bound is positive. Equality forces every copy to be nonempty and attain this bound. Induction then gives the same degree \(a_l=2^{\lfloor\log_2 a\rfloor-\epsilon}\) in every copy. Equation (O.4) implies \(a=(h_t/h_s)a_l\), a power of two. This contradiction proves strictness as claimed.

\subsection{A smaller space of functions that suffices for the integral tests}\label{proof-O-a-smaller-space-of-functions-that-suffices-for-the-integral-tests}

Use the space \(\mathcal C^+\) spanned by the raw monomials \[
 1\le a\le2q,\qquad 0\le8i\le qa,\qquad
 12i<qa\quad\text{if } a=3,\ a=6,\ \text{or }a\ge12.            \tag{O.5}
\] For \(s\le j-2\), one has \(h_s\ge4\). Every singleton and pair entering the binary evaluation of \(Q_s\) satisfies the first two bounds from Appendix M. For \(a=3,6\), strictness in (O.1) gives \(4i/q<a/3\). For \(a\ge12\), one has \(\lfloor\log_2 a\rfloor<a/3\), first on \(12\le a\le15\), then on every dyadic interval starting at \(16\) or higher. This proves the last bound in (O.5) for every required input. No bound on a product drawn from two unrelated injections is needed. In the binary reduction of (M.7) of Appendix M, the pairs are precisely within one injection.

Let \(\mathcal B^+\) be the complement inside \(G_1\) of the monomials in (O.5), and \(\mathcal P^+\) those elements of \(\mathcal B^+\) for which the two exponents are not both even. Explicitly \(\mathcal B^+\) has the following ranges.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
\(a\) & Indices \(i\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(1\) & \(q/8<i\le q/4\) \\
\(2\) & \(q/4<i\le q/2-1\) \\
\(3\) & \(q/4\le i\le q/2-2\) \\
\end{longtable}

Indeed for \(a\ge4\), \(i\le(q-a)/2\) implies \(8i\le qa\), and for \(a\ge6\) it gives \(12i<qa\). Every element of \(\mathcal B^+\) is an iterated square of an element of \(\mathcal P^+\) within \(\mathcal B^+\), by direct inspection of these three rows.

\subsection{Checking square-root saturation after the restriction}\label{proof-O-checking-square-root-saturation-after-the-restriction}

Use the derivative calculation of Appendix M §2 on \(g\in\mathcal C^++\operatorname{span}\mathcal P^+\) assumed square in the original function field. The same degree and normalization hypotheses hold, with the same field relation. Thus \[
 g=V^2+B^2\big(T+\rho^M(T^5+1)\big),\qquad
 \sqrt g=V+B(T^{q+3}+T^{q-2}+T^{-2})
\] for polynomials \(V,B\) over \(k\), with \(B\) supported in \(1\le b\le q-3\). Each term \(T^b\rho^j\) in \(B\) forces the unique monomial \(T^{2b}\rho^{M+2j}\) of \(g\) by parity. This lies in (O.5), since \(M\) exceeds all \(\rho\)-degrees in \(\mathcal P^+\). In particular \(8(M+2j)\le2qb\), forcing \(b\ge5\). The raw degrees occurring in the \(B^2\)-part have \(T\)-exponents among \(2b,2b+1,2b+5\). These exceed the \(T\)-exponents of every requested primitive, so no term of that part of \(g\) supplies a \(\mathcal P^+\)-coefficient. The even-even part \(V^2\) supplies none either.

The even-even monomials of (O.5) have their square roots in (O.5), since a strict condition at the half-exponent \(3,6\) or \(\ge12\) is imposed at the doubled exponent as well. Thus \(V\in\mathcal C^+\). For \(b=5\), the first slope gives \(8j\le q-4\), hence \(12j<3q=q(b-2)\). For \(b\ge6\), the exponent \(2b\ge12\) triggers the stronger bound \[
             12(M+2j)<2qb,\qquad
             12j< q(b-6)-6 < q(b-2).
\] Consequently all three shifted terms of \(T^b\rho^j(T^{q+3}+T^{q-2}+T^{-2})\) satisfy the strict bound, including the smallest exponent \(b-2\), and their largest \(T\)-exponent is at most \(2q\). This proves \(\sqrt g\in\mathcal C^+\) and the required square-root lemma.

\subsection{Geometric conclusion}\label{proof-O-geometric-conclusion}

The construction in Appendix M §§3--7 applies with \(\mathcal C^+,\mathcal B^+,\mathcal P^+\) in place of the three corresponding sets. Indeed the global square-root lemma proves independence of the new prescribed primitive principal parts over \(k[\Phi]\) modulo the new space. Its generators still satisfy the original polar-order bound \(B_0\). Equation (O.5) contains every singleton and within-injection pair needed for the integral tests modulo \(2^{j-1}\), and neither the Laurent padding nor the jet or displacement inequalities change. The adjugate construction and the prescribed Newton arguments are taken again for the new lists, with \(n=(H+1)|\mathcal P^+|\) arguments in all. The same cover and inverse construction therefore reads each new cotangent on one common tower with unique extensions over all test algebras.

For \(q\ge8\) the three counts are \(q/8,\ q/4-1,\ q/4-1\). Including the old \(T\) trace, this yields \(5q/8-1\) simultaneous first divided cotangents in each basic label. Together with Appendix L this gives, for \(m\) independent labels and \(q\ge8\), \[
       m(5q/8-1)\ \le\ \dim_k\operatorname{im}(\mathrm{ct})
                 \ \le\ m(q-1).
\] The directions permitted by that upper bound which are still unaccounted for by these constructions are \(T\rho^i\) for \(1\le i\le q/8\) and \(T^2\rho^i\) for \(1\le i\le q/4\), a total of \(3q/8\) per block. For \(q=4\) the third range is empty and the separate exact three-layer theorem is stronger. These statements concern the cotangent image. The higher elementary layers and full nonlinear readability at \(q\ge8\) are not classified here.

\section{The arbitrary-root high-row criterion}\label{app:high}

\subsection{Definitions and result}\label{proof-P-definitions-and-result}

Use the original moving source of height \(r\ge3,\ q=2^{r-1},\ M=q+1,\ D_x=2qM\), with \(n\) independent basic labels on a common protected curve and integral algebra \(A_n=R\oplus N\), \(R=\mathbf Z_2\). Use \(S_j=J_j(A_n)\), \(E=2N\cap A_n[2]\), \(k=\mathbf F_2\) and the exact root sets \[
 \begin{aligned}
 G_1&=\{T^a\rho^i:a\ge1,\ i\ge0,\ a+2i\le q,\ Ma>4i\},\\
 G_2&=\{T\}\cup\{T^a\rho^i:a\ge2,\ i\ge0,\ a+2i\le q/2\}.
 \end{aligned}
\] For an augmented coefficient \(x\) write \(\mathrm{lin}(x)\) for its ordinary image in \(\mathfrak m_{S_1}/\mathfrak m_{S_1}^2\). If \(4x=0\) this equals the first \textbf{divided} cotangent of \(2x\in E\). Each coordinate name \(a_{j,f}\) in this appendix has j the basic label index, and f the first-layer monomial.

Take any normalized root W occurring in any finite auxiliary presentation with arbitrary effective horizontal bounds and coupled word equations, assuming the forgetful map is an isomorphism on all test algebras. A named product with the sum bound is allowed. At a smooth closed special point use an unramified coefficient lift and a parameter \(\nu\). The negative rows of the augmented universal increment form a finite Laurent tail, since the increment coefficients are killed by a power of two. For an integer \(R_0\ge1\) assume \[
   x_m=[\nu^{-m}](W-1),\qquad 4x_m=0\quad\text{for all }m\ge R_0 .
                                                                  \tag{P.1}
\] If needed, take any k-linear coefficient component in the residue field.

\textbf{Theorem.} Every \(\mathrm{lin}(x_m)\) in (P.1) for \(m\ge R_0\) is supported in the following explicit coordinate set in each basic factor, \[
 \begin{array}{c|c}
 f=T^a\rho^i&\text{admissible }i\\ \hline
 a=1&q/8<i\le q/4\\
 a=2&q/4<i\le q/2-1\\
 a=3&q/4\le i\le q/2-2 .
 \end{array}                                                       \tag{P.2}
\] The span is exact. One fixed protected tower attains the entire space simultaneously by actual auxiliary products and scalar displacements. Its k-dimension for n basic factors is n for \(q=4\) and \[
                         n(5q/8-2)\qquad(q\ge8).                 \tag{P.3}
\] Adding the original \(T\) reading, the unrestricted elementary-output cotangent dimension for \(q\ge8\) is therefore at least \(n(5q/8-1)\). Structure 05 gives the upper bound \(n(q-1)\). This leaves a difference \(3nq/8\) at these heights.

The equality in (P.2) concerns the ordinary first cotangents of upper rows killed by four. It also applies to the divided answer of the scalar displacement in §4. For a general elementary reading \(e=2x\), one cannot assume that the halves x form such rows of a uniquely solved root. At \(q=4\) the already-even operation of Appendix J in fact exceeds this scalar capacity.

\subsection{Three true tests for an arbitrary W}\label{proof-P-three-true-tests-for-an-arbitrary-w}

Specialize all basic labels except the one under inspection to the constant point. Condition (P.1) persists. For a normalized f in the original special section space write \(f_W\) for the special tangent of W at basic input \(1+\epsilon f\). Use \(\mu_W\) and \(A_f\) as in structure 03. For \(f\in G_1\) the bound at x is at most \(D_x/2\). The primitive paired-square identity therefore yields \[
               \mu_W(A_f^2)=f_W^2=(f^2)_W\pmod2 .                 \tag{P.4}
\] The last equality follows from \(A_f^2=A_{f^2}\) on binary slots. The coefficient of \(a_{j,f}\) in \(\mathrm{lin}(x_m)\) is the corresponding row of (P.4), since the original first-layer label is \(1+\sum_f a_{j,f} f^2\).

For \(g,h\in G_2\), with \(g\ne h\) in the pair formula, Appendix L §§3--4 gives \[
 \begin{aligned}
 \mu_W(A_g^4)&=g_W^4\pmod2,\\
 \mu_W\big((A_g A_h-A_{gh})^4\big)
                &=\big(g_W h_W+(gh)_W\big)^4\pmod2 .
 \end{aligned}                                                    \tag{P.5}
\] Both left sides are evaluations of binary functionals factoring through \(S_2\), by the \cite{LLMulti} squarefree moments. Hence they vanish in all rows \(m\ge R_0\) by (P.1).

There is one more test at exactly the required precision. Put \[
                  B=T^2,\qquad Z=T^2\rho^{q/4}.
\] The \cite{LLMulti} moment \(\Lambda_{3,\{T\}}\) to \(R/16\) has the following two-digit expression, \[
     \Lambda_{3,\{T\}}\equiv A_T^8+2A_Z^4
                    \equiv A_B^4+2A_Z^4 \pmod4 .                 \tag{P.6}
\] To verify the first equality choose the \cite{LLMulti} single-input correction. In a tagged slot the eighth power of its T-sum is bounded by eight in formal weight, at most \(2q\). With the displacement \(\psi\) the only excess modulo four is \(-2\rho^q T^8\), since all mixed terms of the eighth power are even and the tagged-constant term times \(\rho^q\) fits weight \(2q\). The correction \(2A_Z^4\) supplies precisely \(2\rho^q T^8\). Further corrections and the final lift in \cite{LLMulti} do not change this expression modulo four. The second equality follows on each integral slot list by \(A_T^2-A_B\in2R[\text{slot functions}]\) and taking fourth powers. Slot equality gives equality of functionals because products of the section coefficients generate the original algebra as an R-module.

Now \(B\in G_2\), \(\zeta_B=Z\). The true corrected singleton fourth moment of Appendix L §4 applied to B evaluates (P.6) on W as \[
                  \widehat{B_W}^{\,4}+2 Z_W^4 \pmod4 .          \tag{P.7}
\] A hat denotes any lift at the given point. Its fourth power is independent of the choice modulo four. The key point is that (P.6) lifts to modulus sixteen, so this expression vanishes in all rows \(m\ge R_0\) modulo four. Indeed a functional to \(R/16\) sends elements killed by four into \(4R/16\). The usual corrected fourth lift to modulus eight on its own would establish only the binary part.

\subsection{The exact restriction}\label{proof-P-the-exact-restriction}

Let \(\operatorname{pole}\) be the nonnegative pole order at the chosen point, zero on regular functions. From (P.5), \[
 \operatorname{pole}(g_W)<R_0/4,\qquad
 \operatorname{pole}\big(g_W h_W+(gh)_W\big)<R_0/4 .
\] Since \(\operatorname{pole}(g_Wh_W)<R_0/2\), this gives \(\operatorname{pole}((gh)_W)<R_0/2\). For \(g=h\) use (P.4), which gives the same inequality. Thus all products from \(G_2G_2\) have zero coefficient in (P.4) on the high rows. Also every member of \(G_2\) itself has zero coefficient.

Choose the local lift \(\widehat{B_W}\) with the same pole order as \(B_W\), strictly below \(R_0/4\) by (P.5). Its fourth power has no high rows. Consequently (P.7) implies \(\operatorname{pole}(Z_W)<R_0/4\) as well. This excludes Z. If \(f^2\in G_2\cup\{Z\}\), equation (P.4) also excludes f since \(f_W^2=(f^2)_W\) has pole order below \(R_0/4\).

The complement of \(G_2G_2\) consists of the three ranges in Appendix L (L.13). From \(a=1\), the square \(T^2\rho^{2i}\) belongs to \(G_2\cup\{Z\}\) whenever \(i\le q/8\). From \(a=2\), all \(i\le q/4\) give a member of \(G_2\cup\{Z\}\). This leaves exactly (P.2). Its three row lengths for \(q\ge8\) are \(q/8,\ q/4-1,\ q/4-1\). The count for \(q=4\) follows directly. These deductions apply to each active factor separately and therefore to n independent labels.

For attainment take Appendix M with the stricter cone of Appendix N. Each family W has its entire negative tail killed by four. The leading rows in Appendix M (M.11) give a triangular system with diagonal one on the iterated squares of each primitive member of (P.2). Their k-span is therefore precisely the asserted space, realized on a single tower. The same bound holds on every residue component. The weighted trace in the final geometric inverse takes 1 to 1, giving actual elementary outputs for each coordinate.

For any prescribed finite threshold \(R_0\), make this choice before fixing the tower. Replace every formal Laurent argument \(h_\alpha(\nu)\) by \(h_\alpha(\nu^l)\) with one integer \(l\ge R_0\). The substitution multiplies the exponents in the negative tail by l, preserves annihilation by four there, and puts every leading order of the triangular system above or at \(R_0\). Use \(ld_0\) in place of the individual pole bound \(d_0\) and recompute \(C_*,J,H_*\), the jet lengths and subsequent protective degrees by Appendix M. Thus the same sharp span holds for each fixed threshold, on a tower chosen for that threshold.

\subsection{Consequence for a scalar moving bound}\label{proof-P-consequence-for-a-scalar-moving-bound}

Assume W has local pole at most D in the original chart. Suppose a normalized private root \(Y=1+\Delta\) has coefficients of its increment in E in a free section basis, whose selected free coordinates are precisely the principal rows \(D+1,\ldots,H'\) at the chosen point. Suppose the word WY is required to have local equation of its horizontal bound \[
       \nu^D(1-2B_0(\nu)),\qquad
       B_0(\nu)=\nu^{-\delta}u_0(\nu),\quad
       1\le\delta\le D,\qquad u_0\in R_p[[\nu]]^\times,
\] where \(R_p\) is the unramified coefficient ring. No assumption on how W was obtained is necessary beyond the original uniqueness and bound hypotheses.

On orders strictly above D, the word equation reduces to \[
                           W\Delta=2 B_0 W .
\] Indeed \(2\Delta=0\) and W itself has no such rows. Multiplication by two shows that \(4B_0 W\) has pole at most D. Inverting the ordinary unit \(u_0\) gives (P.1) with \(R_0=D+1-\delta\). On each selected row, take the divided first cotangent. The term \((W-1)\Delta\) vanishes after this projection, since its divided initial is a product of two augmentation elements. Thus the divided cotangent of that row of \(\Delta\) is a binary linear combination of the ordinary first cotangents of the \(x_m\) with \(m\ge R_0\), after projecting coefficient components. The same holds for every integral linear reading through the section inverse, including the final transfer at b.

This proves exactness of (P.2) for such scalar operations, as Appendix M uses \(u_0=1\) and the stated free coordinates. The criterion allows arbitrary private special bounds and couplings in the uniquely solved root W. It does require the E-valued inverse or, for the direct upper-row statement, condition (P.1). It places no restriction of type (P.2) on a separate operation which first extracts rows of W already in E and then divides them by two.

\section{Simultaneous capacities in all positive layers}\label{app:layers}

\subsection{Statement}\label{proof-Q-statement}

Fix \(r\ge3,\ q=2^{r-1},\ L=2q,\ M=q+1,\ D_x=LM\). Use the original curve and label \[
 w^M=u^{2M+4}+u^6+u,\qquad T=u^{-1},\quad \rho=w/u^2,\qquad
                 \mathcal D=(u^L-2w^q)_x+\ell .
\] Let \(A_n=R\oplus N\) be the integral algebra of n independent original labels on one protected curve, \(R=\mathbf Z_2\), \(S_j=J_j(A_n)\) with augmentation ideal \(\mathfrak m_j\). For \(1\le j\le r\) set \[
    E_j=2^j N\cap A_n[2],\qquad
    \mathrm{lin}_j(x)=[x]_j\bmod\mathfrak m_j^2,\qquad
    \mathrm{ct}_j(2^jx)=\mathrm{lin}_j(x).
\] The last expression is well-defined on \(E_j\). Its action factors through \(S_j\), since \(2E_j=0\) and \(A_n[2^j]E_j=0\). In particular \(E_j\subseteq E_1\) and \(E_j^2=0\). Write \(a_{j,f}\) for the coefficient name in a given basic factor, with the factor index left implicit.

At any closed special point choose a parameter \(\nu\) and its unramified coefficient lift. Let W be a normalized root in a uniquely solved auxiliary presentation with arbitrary horizontal bounds and couplings, including any named product. A tail for layer j means \[
             x_m=[\nu^{-m}](W-1),\qquad
             2^{j+1}x_m=0\quad\text{for all }m\ge R_0             \tag{Q.1}
\] for some \(R_0\ge1\). Work with all k-linear coefficient components, \(k=\mathbf F_2\).

\textbf{Theorem.} Across all such roots and upper rows, the exact span of \(\mathrm{lin}_j(x_m)\) in a fixed basic factor is the coordinate space on \(\mathcal R_j\) below. Put \(Q=2^{r-j}=q/2^{j-1}\). \[
\begin{array}{c|l}
j & \mathcal R_j\\ \hline
1 & \{T\rho^i:Q/8<i\le Q/4\}\ \cup\ \mathcal A(Q)\\
2\le j\le r-2 & \mathcal A(Q)\\
r-1 & \varnothing\\
r & \{T\}
\end{array}
\quad
\begin{aligned}
 \mathcal A(Q)={}&\{T^2\rho^i:Q/4<i\le Q/2-1\}\\
                &{}\cup\{T^3\rho^i:Q/4\le i\le Q/2-2\}.
\end{aligned}                                                      \tag{Q.2}
\] Empty integer intervals contribute no elements. In particular \(\mathcal A(4)=\varnothing\). For n independent factors the capacity is the direct sum of these n coordinate spaces. A common tower attains all these spaces at once. Any finite prescribed lower cutoff \(R_0\) can also be met by scaling the jets.

The same spaces are exact for the layer-j scalar operation of §5. In particular for each \(f\in\mathcal R_j\) there is a genuine short output \(1+e_{j,f}G_1^{\rm short}\) with \(e_{j,f}\in E_j\) and \(\mathrm{ct}_j(e_{j,f})=a_{j,f}\). These outputs are simultaneous, each with the original full integral functor on all test rings. This is an exact criterion for the specified tail and scalar operations at all heights. An arbitrary elementary output need not have a half or a \(2^j\)-th part represented by such a tail. Construction 01 at \(r=3\) already shows this distinction.

For \(r\ge4\) the sum of the dimensions per basic factor across the indicated positive layers is \[
 \Big(\frac{5q}{8}-2\Big)
      +\sum_{j=2}^{r-2}\Big(\frac{q}{2^j}-2\Big)+1
             =\frac{9q}{8}+3-2r .
\] For \(r=3\) it is two, from the first and top layers. These counts refer to separately projected cotangent spaces. They are not dimensions of the entire elementary module.

\subsection{Necessity for arbitrary roots}\label{proof-Q-necessity-for-arbitrary-roots}

The first layer is Appendix P. Fix \(2\le j\le r-2\), hence \(Q\ge4\). Set \(d=2^{j-1}\), so \(q=dQ\). The original root sets are \[
 \begin{aligned}
 G_j&=\{T\}\cup\{T^a\rho^i:a\ge2,\ i\ge0,\ a+2i\le Q\},\\
 G_{j+1}&=\{T\}\cup\{T^a\rho^i:a\ge2,\ i\ge0,\ a+2i\le Q/2\}.
 \end{aligned}
\] For a normalized special input h of one active factor use \(h_W\) for its special tangent on W. Set all other basic labels constant. This preserves (Q.1). The binary square identity in Appendix P (P.4) applies whenever h has pole at most \(D_x/2\) and its square belongs to the original normalized space. Thus \[
             (h^{2^t})_W=h_W^{2^t}
\] as long as the indicated normalized powers through \(2^t\) all fit the original bound. This follows stepwise by the primitive paired-square rule at each halved pole bound. In particular the coefficient of \(a_{j,f}\) on a row of \(\mathrm{lin}_j(W-1)\) is the corresponding row of \(f_W^{2^j}\).

For \(g,h\in G_{j+1}\), the powers \(g^d,h^d\) belong to \(G_2\) on the original curve. Their total degrees \(a+2i\) are at most \(dQ/2=q/2\), and any T-degree one has become at least two. By binary Frobenius on the slot sums, \[
 \begin{aligned}
 A_g^{2^{j+1}}&=A_{g^d}^4,\\
 (A_g A_h-A_{gh})^{2^{j+1}}
        &=(A_{g^d}A_{h^d}-A_{g^dh^d})^4
 \end{aligned}
                     \quad\bmod2 .
\] The left sides for a singleton and for a distinct pair are the binary reductions of the complete \(S_{j+1}\) dual moments. These have zero high rows by (Q.1). The right sides are evaluated on arbitrary W by the corrected fourth comparison in Appendix L. Using the repeated tangent relation gives, at the chosen point, \[
 \operatorname{pole}(g_W)<R_0/2^{j+1},\qquad
 \operatorname{pole}\big(g_W h_W+(gh)_W\big)<R_0/2^{j+1}
                   \quad(g\ne h).
\] Here the nonnegative pole of a regular function is zero. Thus \(\operatorname{pole}((gh)_W)<R_0/2^j\), also for \(g=h\) by squaring. The coefficients of \(a_{j,f}\) for all \(f\in G_{j+1}\cup G_{j+1}G_{j+1}\) vanish on the required rows. The products have no relation wrap, and all used powers fit the bounds because \(dQ=q\) and \(2^j Q=2q\).

There is one additional endpoint, \(Z=T^2\rho^{Q/4}\). Use the single T moment for layer \(j+2\). Its linear functional lifts to modulus \(2^{j+3}\), so it annihilates elements killed by \(2^{j+1}\) after reduction modulo four. The first correction of \cite{LLMulti} gives \[
 \Lambda_{j+2,\{T\}}
       \equiv A_T^{2^{j+2}}+2 A_Z^{2^{j+1}}
       \equiv A_{B}^4+2 A_{Z^d}^4
             \pmod4,\qquad B=T^{2^j}.
                                                                 \tag{Q.3}
\]

For the first congruence, \(2^{j+2}\le2^r=L\), so the initial pure and mixed terms have the ordinary prescribed weight. After multiplying by \(1-2\rho^q\), only the pure nonconstant term can produce an excess modulo four, since all mixed coefficients are even. The identity \(Z^{2^{j+1}}=\rho^q T^{2^{j+2}}\) gives exactly the indicated correction. This is the actual first digit of the original construction of \cite{LLMulti}, and all later corrections and the lift preserve it. The second congruence follows because \(A_T^{2^j}\equiv A_B\bmod2\) and \(A_Z^d\equiv A_{Z^d}\bmod2\) on every slot list. Fourth powers preserve these equalities modulo four. The actual coefficient products generate the source algebra, so equalities of slot moments determine the functionals.

Now \(B=(T^2)^d\in G_2\), and \(Z^d=\rho^{q/4}B\). The arbitrary-root fourth comparison evaluates the right side of (Q.3) on W as \[
               \widehat{B_W}^{\,4}+2(Z^d)_W^4
                          =\widehat{B_W}^{\,4}+2Z_W^{2^{j+1}}
                               \pmod4 .
\] The preceding singleton estimate with \(g=T^2\in G_{j+1}\) gives \(\operatorname{pole}(B_W)<R_0/4\). Choose a lift with that same bound. Its fourth power has no high rows, so (Q.3) and (Q.1) give \(\operatorname{pole}(Z_W)<R_0/2^{j+1}\). This excludes the endpoint.

For \(a\ge4\), every \(T^a\rho^i\in G_j\) is a product from \(G_{j+1}\) by the even-exponent splitting of Appendix L §6 with Q in the capacity bounds. At \(a=3\) these products cover precisely \(i<Q/4\), and at \(a=2\) the singleton and endpoint tests cover \(i\le Q/4\). The sole \(a=1\) input is T and already covered. This proves the asserted upper bound for every \(2\le j\le r-2\).

\textbf{Last two layers.} At \(j=r-1\), \(G_j=\{T,T^2\}\) and \(G_r=\{T\}\). The single binary moment \(A_T^{2^r}\) factors through \(S_r\), and its value on W is \(T_W^{2^r}\) by repeated binary square comparison. By (Q.1) its pole is below \(R_0\). So both \(T_W^{2^{r-1}}\) and \((T^2)_W^{2^{r-1}}=T_W^{2^r}\) have no high rows. This gives capacity zero. In particular at \(r=3,\ j=2\) the scalar operation studied here cannot give a nonzero divided cotangent. The original construction of \cite{LLMulti} of \(4X_2\) uses the original nonlinear arithmetic and remains valid. This illustrates why the zero conclusion is confined to (Q.1) and the scalar operation.

At \(j=r\), the full augmentation is killed by \(2^{r+1}\) and the only coordinate is T. Its power \(T^{2^r}\) has pole \(D_x\) at the original x. A single transported polynomial factor, detailed below, attains this coordinate at a test branch. No upper restriction remains.

\subsection{Constructing the simultaneous lower bounds}\label{proof-Q-constructing-the-simultaneous-lower-bounds}

Retain the actual curve with parameter q throughout this section. For \(1\le j\le r-2\), put \(Q=2^{r-j}\) and define \[
 \begin{aligned}
 \mathcal C(Q)=\operatorname{span}_k\{T^a\rho^i:\ 
   &1\le a\le2q,\quad 0\le8i\le Qa,\\
   &12i<Qa\quad\text{if }a\in\{3,6\}\text{ or }a\ge12\},\\
 \mathcal B(Q)&=\{T\rho^i:Q/8<i\le Q/4\}\cup\mathcal A(Q).
 \end{aligned}
\] Here the x-pole geometry and the upper T-degree \(2q\) use the original q. Only the inequalities on the \(\rho\)-exponents have been narrowed. For \(j\ge2\) the first row of \(\mathcal B(Q)\) is used as a list of auxiliary functions, since an even-even member of \(\mathcal A(Q)\) can have a square root in this row. Those auxiliary functions are not additional coordinates in \(G_j\).

Let \(\mathcal P(Q)\) consist of the primitive members of \(\mathcal B(Q)\), those for which the exponents are not both even. The lemma of Appendix N §3 holds with \(\mathcal C(Q),\mathcal P(Q)\). For \(j=1\) that is the original lemma. For \(j\ge2\), every function in these lists is normalized, and \(Q\le q/2\). In the unique raw T-polynomial representation a square \(g\in\mathcal C(Q)+\operatorname{span}_k\mathcal P(Q)\) has the decomposition of Appendix M §2, \[
 g=V^2+B_1^2\big(T+\rho^M(T^5+1)\big),\qquad
 T+\rho^M(T^5+1)=(T^{q+3}+T^{q-2}+T^{-2})^2 .
\] Each monomial \(T^b\rho^t\) of \(B_1\) has \(1\le b\le q-3\). Its term \(T^{2b}\rho^{M+2t}\) survives without cancellation and cannot be an auxiliary primitive. Thus \(8(M+2t)\le2Qb\), implying \(b>8\). In particular the strict inequality \(12(M+2t)<2Qb\) applies. It gives \(t<Qb/12-M/2<Q(b-2)/12\). Therefore all three terms contributed to the square root lie in the cone, since the least T-degree is \(b-2\) and the greatest is \(b+q+3\le2q\). The three terms contributed to g also lie in the cone, by their degrees and the original strict inequality. The even-even part \(V^2\) comes only from the cone, and halving preserves the conditions since \(3,6,\ge12\) double to \(6,12,\ge24\). Hence every primitive coefficient is zero and the square root is in \(\mathcal C(Q)\).

Exactly as in Appendix M §3, the primitive principal parts are therefore independent over \(k[\Phi]\) modulo the span over \(k[\Phi]\) of the cone principal parts. Vanishing of the entire principal part implies a genuine normalized functional identity. Successive square roots then prove independence. The adjugate argument constructs an operator \(\mathscr L\) selecting a single primitive \(p_0\) up to a nonzero factor \(D(\Phi)\), annihilating the other primitives and the cone. Its degree estimate is unchanged, since the new lists have pole orders bounded by the same \(B_0\). The finite Newton and Hensel procedure gives actual Laurent arguments and their required binary power sums through \(H=(r+1)D_x\).

\subsection{\texorpdfstring{Testing the true annihilator \(A_n[2^{j+1}]\)}{Testing the true annihilator A\_n{[}2\^{}\{j+1\}{]}}}\label{proof-Q-testing-the-true-annihilator-a_n2j1}

Use a single original label in this verification. For each \(j+1\le l\le r\) use all the original layer-l linear duals lifting to modulus \(2^{l+1}\). We require their values on the local negative-factor product \(W-1\) modulo \(2^{l-j}\). In the integral injection form of Appendix M §4 the relevant terms are exactly \[
                    2^s Q_s^{h_s},\qquad
          0\le s\le l-j-1,\qquad h_s=2^{l-s}\ge2^{j+1}.
\] Every surviving binary input in \(Q_s\) is an individual root or the product of two entries of the same injection. From Appendix M (M.8) and Appendix N (N.3) their unreduced exponents obey \[
 1\le a\le \frac{2L}{h_s}\le Q,\qquad
 \frac{i}{a}\le\frac{q}{2h_s}\le\frac Q8,\qquad
 h_s i<qa/3\quad\text{if }a=3,6\text{ or }a\ge12 .
\] The last inequality implies \(12i<Qa\) in the indicated cases. These estimates are on the actual original corrections of height r. In particular each moving shift uses the original power \(\rho^q\). Replacing q by Q in that shift would change the model.

The padded negative-factor transport of Appendix M §4 therefore applies unchanged. Its binary inputs have x-poles at most H and belong to \(\mathcal C(Q)\). Each transferred \(Q_s\) is even, so \(2^s Q_s^{h_s}=0\bmod2^{l-j}\), using \(s+h_s\ge l-j\). For each augmented coefficient c of the local product minus one this gives \[
                   \Lambda_{l,I}(c)=0\bmod 2^{l-j}
                   \qquad(l\ge j+1,\ I\ne\varnothing).           \tag{Q.4}
\]

To see the required annihilation, start with \(c=2^{l-j-1}c'+b'\) at \(l=j+1\), taking \(b'=0\). At every step assume \(2^{j+1}b'=0\). Then \(\Lambda_{l,I}(b')=0\bmod2^{l-j}\) because the functional lifts to modulus \(2^{l+1}\). Equation (Q.4) and binary completeness imply \([c']_l=0\), so \(c'=2c''+b_l\) with \(2^l b_l=0\). Absorb \(2^{l-j-1}b_l\) into \(b'\). It too is killed by \(2^{j+1}\). Iterating through \(l=r\) leaves \(2^{r-j}\) times an augmented element, which is killed by \(2^{j+1}\) since \(2^{r+1}N=0\). This proves (Q.1), in fact for the entire negative tail.

Every member of \(G_j\) outside \(\mathcal R_j\) lies in \(\mathcal C(Q)\). For \(a\ge4\) use \(i\le(Q-a)/2\), giving \(8i\le Qa\), and \(12i<Qa\) for \(a\ge6\). For \(a\le3\) the claim follows from (Q.2) and the absence of \(T\rho^i\) with \(i>0\) in \(G_j\) for \(j\ge2\). Therefore modulo the augmentation square of the actual \(S_j\) the only terms of W other than the constant are \[
          \sum_{p_0^{2^t}\in\mathcal R_j}
             a_{j,p_0^{2^t}}\,
                      (D(\Phi)\nu^{-1})^{2^{j+t}} .              \tag{Q.5}
\] This follows by taking the negative part of \(U-1\) modulo the augmentation square and using Frobenius on principal parts. The necessary orders do not exceed H before substitution because \(2^j(a+2i)\le L\). The leading orders in (Q.5) are distinct, giving the same triangular separation as at the first layer.

At the top layer \(j=r\), use one argument \(h=\nu^{-1}\), so the transported factor has the sole cotangent term \(a_{r,T}\nu^{-D_x}\). Here (Q.1) holds automatically. The empty capacities require no auxiliary arguments. To attain a common prescribed threshold \(R_0\), scale every argument, including the top one, by substituting \(\nu\mapsto\nu^l\) for any fixed \(l\ge R_0\). All leading orders are multiplied by l, with the same annihilation on negative rows. Fix this choice before constructing the tower.

\subsection{One simultaneous tower and the scalar operation}\label{proof-Q-one-simultaneous-tower-and-the-scalar-operation}

Use exactly the geometric choices of Appendix M §§5--7 for all layers together, with the following explicit common bounds. Write \[
 \begin{aligned}
 H&=(r+1)D_x,\quad
 B_0=\max\{H,2qM+(2M-1)q^2/4\},\\
 e&=\lceil B_0/2\rceil\lfloor\log_2 B_0\rfloor,\quad
 d_0=l(2^e+1),\quad n_0=H+1,\\
 C_*&=H n_0 d_0,\qquad J=2C_*+4H+1,\qquad
 H_*=(|G_1|+2)C_* .
 \end{aligned}
\] Here l is the common jet scaling, equal to one without a threshold prescription. Let F be the total number of primitive families chosen for the nonempty capacities with \(j<r\). One may use all \(\mathcal P(Q)\) in those layers, so \(F\le\sum_{j=1}^{r-2} |\mathcal P(2^{r-j})|\). Take \(n_{\rm cov}=n_0 F+1\) arguments including the top one. At the chosen test point the top argument has pole l, and the other arguments have pole \(d_0\). Each family W has pole at most \(C_*\), including the top family. A degree c divisible by \(\operatorname{ord}_{n_0}(2)\) suffices for the common residue extension.

Use a degree-\(d_{\rm cov}\) cover per argument, \(d_{\rm cov}>H\) a power of two. At each step of Appendix M §5 use jet lengths \(J+3\) at x and \(J+2d_0+1\) at the chosen test point, also for the top argument. Use the actual individual pole in the prescribed jet \(v_0=1/(1+h_\alpha)\). The covers protect all previous bound types. The normalized polynomial labels have basis \(1,t_\alpha,\ldots,t_\alpha^H\) after every base change. Regularity of \(UV_\alpha\) at x forces \(V_\alpha=P(t_\alpha)\) by the same finite universal quotient argument. Replacing one argument by its prescribed jet in its family has positive-order error, so all required negative rows have (Q.1) on the common branch. Each argument is tested against the very same basic label in its own factor. The entire collection may be repeated for independent factors on this one tower.

The single final degree-two cover of Appendix M §6 gives a free normalized inverse \(\mathscr R\) at the branch \(p_+\) for rows \(C_*+1,\ldots,H_*\) of sections in \(F_*+H_*p_++b_+\), retaining the trace-one weight at the transfer branch. Its degree and genus are chosen by that same finite sieve with the new \(C_*,H_*\). For a selected term of (Q.5) or the top term, let \(R_t\) be its leading order after scaling. Use \(\delta=C_*+1-R_t\). The named product WY with a new normalized root \(Y=1+\Delta\) in this section space is required to have local horizontal bound \[
                \nu^{C_*}(1-2^j\nu^{-\delta})
\] at \(p_+\), with the ordinary sum bound elsewhere. Here \(1\le\delta\le C_*\), and the local equation is monic with reduction \(\nu^{C_*}\). The finite free thickening and Nakayama argument of Appendix D §6 algebraizes it unchanged for the scalar \(2^j\).

For the selected free rows set \[
 V=\mathscr R(2^j\nu^{-\delta}(W-1)),\qquad
 \mathscr T(\Delta)=\mathscr R((W-1)\Delta).
\] Only negative rows killed by \(2^{j+1}\) enter V, so \(V\) has coefficients in \(E_j\). On increments with such coefficients, \(2^j\Delta=0\) and the selected equation is \((1+\mathscr T)\Delta=V\). With \(s_j=|G_j|\), its solution is \[
                    \Delta=\sum_{a=0}^{s_j}(-\mathscr T)^a V .
\] Indeed the action factors through \(S_j\), and each multiplication inserts a factor in the augmentation ideal of the chosen basic block. Its \((s_j+1)\)-st power is zero. The selected linear equations on all increments have matrix reducing to the identity at the closed augmentation point. Thus this is the unique solution without imposing the \(E_j\)-condition in the presentation. Since \(2E_j=E_j^2=0\), it satisfies the root equation. The term with \(s_j+1\) multipliers vanishes before taking rows, and the others have pole at most \(\delta+(s_j+1)C_*\le H_*\). All higher omitted rows vanish.

The divided j-th cotangent at the simple transfer row kills every term with a multiplier. The first selected term of the indicated coordinate contributes its unit coefficient on the lowest row. Lower leading orders do not enter. The trace-one residue functional and the upper triangular system thus give every \(a_{j,f}\) in (Q.2), using binary addition in the original public short space. Both the short transfer and these additions apply because \(E_j\subseteq E_1\). The polynomial labels, the selected inverse, and the transfer are uniquely determined by the original universal point, and all remaining rows and word equalities have been checked on it. The same solution persists under every base change. Conversely the universal quotient argument and the unit equations force this solution on every test algebra. No separate curves are used for different layers.

Let \(c_{\rm tot}=\sum_j|\mathcal R_j|\). Before triangular additions the number of new labels per basic factor is at most \(2n_{\rm cov}+F+1+4c_{\rm tot}\). At most \(c_{\rm tot}(c_{\rm tot}-1)/2\) binary additions suffice. For the sequential tower the degree bound for any tested label before these additions is \[
   2d_{\rm cov}^{n_{\rm cov}}B_{\rm old}
       +2H\sum_{i=1}^{n_{\rm cov}} b_i d_{\rm cov}^{n_{\rm cov}-i}
       +G+c(H_*-C_*),
\] with \(b_i\) chosen by the finite interpolation inequalities of Appendix M §5 and G the final genus. In particular the preceding genus changes by \(g'=d_{\rm cov}g+(d_{\rm cov}-1)(b_i-1)\) at each polynomial step. Addition and transfer words retain the previously protected \cite{LLMulti} bounds.

\textbf{Reverse implication for the scalar scope.} Suppose an arbitrary W with ordinary local pole at most D is used in an inverse of the same form, with free selected coordinates the rows \(D+1,\ldots,H'\), increment coefficients in \(E_j\), and local word multiplier \[
             1-2^j \nu^{-\delta}u_0(\nu),\qquad
      1\le\delta\le D,\quad u_0(\nu)\in R_p[[\nu]]^\times .
\] Above D the equation reads \(W\Delta=2^j\nu^{-\delta}u_0W\). Multiplying by two and inverting the ordinary unit implies (Q.1) with \(R_0=D+1-\delta\). On taking the divided j-th cotangent, the term \((W-1)\Delta\) drops out by the augmentation square. All selected rows and all integral linear readings from their inverse consequently have support in (Q.2). This proves the scalar optimality for exactly this operation at each layer. No inference to unrestricted elementary readouts or to exactness of the entire module in higher layers follows.

\end{document}